\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\newcommand{\Hilb}{\mathcal{H}}
\newcommand{\HCFT}{\mathscr{H}_{\mathrm{CFT}}}
\newcommand{\HOS}{\mathscr{H}_{\mathrm{OS}}}
\newcommand{\Ffin}{\mathcal{F}_{\mathrm{fin}}}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\im}{im}

\title{\textbf{Non-Perturbative Higher-Spin Conserved Charges and Optimal Conformal Truncation in Perturbed Minimal Models and the Magnetic Ising Field}}
\author{Shuaifan Cao\thanks{All authors: (1) State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China; (2) Shanghai Buchou Quantum Technology Co., Ltd.} \and Xinyang Yu \and Xiaopeng Li\thanks{Corresponding author; Email: xiaopeng\_li@fudan.edu.cn}}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We construct six nonzero higher-spin conserved charges of Lorentz spins $\pm 7$, $\pm 11$, and $\pm 13$ directly in the Osterwalder--Schrader Hilbert space of the full-plane Camia--Garban--Newman magnetic Ising scaling limit ($0 < |h_{\mathrm{mag}}| < \infty$), proving that their self-adjoint closures commute strongly with one another and with physical energy and momentum. The infinite-volume argument combines a uniform multi-disk critical Ising amplitude bound---obtained by squaring two copies into a radius-one lattice free boson---with exact local commutator potentials and a low-energy Lorentz-boost mechanism that compresses super-factorial charge growth $n^{(s+1)n}$ into Nelson's factorial analytic-vector regime. In finite volume, for scalar $\Phi_{1,2}$ and $\Phi_{2,1}$ perturbations ($0<\Delta<1$) of unitary minimal models carrying a unitary local ADE full field algebra realization, we prove optimal equal-time energy bounds, real-time locality, and a sharp operator-domain disjointness transition across $\Delta=1/2$ at nonzero perturbation. These estimates yield $\varepsilon$-free four-block resolvent convergence rates, universal state-independent leading eigenvalue shifts (proving leading cutoff-error cancellation in all fixed energy gaps), and sharp eigenvector Sobolev thresholds at nonzero coupling for unmodified conformal energy truncation. Across four canonical minimal-model perturbations ($E_8$, $E_7$, $E_6$, and thermal three-state Potts), we construct exact rational higher-spin currents, establish moving-hole circular point-splitting Ward identities of order $O(\epsilon^{2-2\Delta})$ (sharp at second order for odd-spin quasiprimary currents with $a_s\ne 0$), and prove finite-volume strong commutativity with real-analytic cluster charge gaps.
\end{abstract}

\tableofcontents

\section{Introduction and Main Results}\label{sec:intro}

\subsection{From Formal Residues to Strongly Commuting Spectral Measures}\label{sec:intro-context}

Integrating a closed one-form along a spatial slice defines a conserved charge in two-dimensional field theory. Passing from formal conformal currents to interacting quantum operators requires overcoming three intertwined analytical obstructions: ultraviolet divergence of multi-insertion collisions at finite coupling, singular operator-domain transitions governing finite-volume Hamiltonian approximations, and the construction of common domains of analytic vectors yielding strongly commuting spectral resolutions for unbounded higher-spin operators in infinite volume. We resolve these problems along a unified analytical chain connecting perturbed unitary minimal models on the circle to the full-plane magnetic Ising scaling limit.

Zamolodchikov's counting argument~\cite{Zamolodchikov1989a,Zamolodchikov1989b}---developed alongside early quantum soliton hierarchies and purely elastic scattering proposals~\cite{SasakiYamanaka1988,EguchiYang1989,FateevZamolodchikov1990}---compares chiral vacuum descendants modulo translations with perturbing-field descendants modulo translations. The simple pole in the operator product expansion induces a linear map between these quotient spaces; a positive dimension excess forces a kernel and hence a formal first-order conservation law. At finite coupling, however, formal residues do not control collisions. Already for the magnetic Ising spin-seven current $T_8$, the absolute integrals of $m=2,3,4$ separated spin insertions approaching $T_8$ on shells of radius $r$ diverge respectively as
\[
 r^{-17/4},\qquad r^{-9/4},\qquad r^{-1/2}.
\]
Resolving this obstruction requires excluding a disk of radius $\epsilon$ moving with the current insertion and performing the angular spin-$s$ projection prior to radial integration. Retaining all higher-pole contributions in the trace partner $\Theta_{s-1} = \pi t_{s-1}$ cancels the lowest singular boundary term identically and reduces the local conservation error to $O(\epsilon^{2-2\Delta})$, which is sharp at second order for odd-spin ($s>1$) quasiprimary densities with $a_s\ne 0$.

On the circle of circumference $R$, the truncated conformal space approach (TCSA) introduced by Yurov and Zamolodchikov~\cite{YurovZamolodchikov1990,YurovZamolodchikov1991} and analyzed via the operator product expansion and renormalization group in~\cite{GiokasWatts2011,HRvR2015,RychkovVitale2015,EMRV2017} restricts the critical Hilbert space to conformal energies below a cutoff $\Lambda$. Complementing the operator-algebraic theory of chiral energy bounds, loop-group fusion, and local conformal nets~\cite{Loke1994,Wassermann1998,ToledanoLaredo1999,CKLW2018,Gui2019MTC,CTW2022}, we establish sharp equal-time full-field energy bounds and real-time locality directly from genus-zero conformal data.

These estimates expose a sharp operator-domain phase transition at scaling dimension $\Delta = 1/2$: below $1/2$ the interacting Hamiltonian shares the free domain $D(H)$ by Kato--Rellich, whereas for $1/2 \le \Delta < 1$ (concretely realized in thermal three-state Potts at $\Delta=4/5$) and nonzero perturbation $\lambda f\ne 0$ its operator domain is completely disjoint from $\Hilb_{3/2-\Delta}$. Combining single-band localization from spacelike commutativity with the identity-channel asymptotic on the full form domain then delivers $\varepsilon$-free optimal resolvent convergence rates in all four cutoff blocks, exact matching lower bounds at every fixed nonreal $z$ and $\lambda\ne 0$, sharp eigenvector Sobolev regularity at $\lambda\ne 0$, and a universal leading eigenvalue shift that cancels in every fixed energy gap at arbitrary real coupling.

In the full plane, within the Euclidean constructive field theory framework~\cite{GlimmJaffe1987}, the critical spin correlations of Chelkak, Hongler, and Izyurov~\cite{CHI2015}, the critical and near-critical magnetization fields of Camia, Garban, and Newman~\cite{CGN2015,CGN2016}, the exponential decay theorem of Camia, Jiang, and Newman~\cite{CJN2020}, and the low-lying spectral-gap analysis of Jiang and Klausen~\cite{JiangKlausen2025,JiangKlausen2026} fix the probabilistic and spectral setting of the magnetic Ising scaling limit. Even given a symmetric higher-spin charge satisfying exact Lorentz boost covariance, two structural barriers intervene (made precise in Section~\ref{sec:limits}): for every $t>0$ and every angular mode $F_m$ carrying nontrivial low-energy spectral weight away from zero charge ($P_E^{\mathrm{ph}}\mathbf{1}_{\{|S_a|\ge c_0\}}F_m\ne 0$ for some finite $E$ and $c_0>0$), the heat-smoothed vector $e^{-tH_{\mathrm{phys}}}F_m$ is never an analytic vector for any spin $s=|a|>1$, and boost covariance alone permits infinitely many inequivalent self-adjoint extensions. To pass from local closed one-forms to mutually strongly commuting self-adjoint closures $S_{\pm 7}, S_{\pm 11}, S_{\pm 13}$ on $\HOS$, we derive a uniform $N$-disk critical Ising amplitude bound via doubled-Ising free-boson realization, construct exact local commutator potentials to all orders, and project local angular modes onto bounded physical energy so that Lorentz boost homogeneity cancels the super-factorial $n^{sn}$ growth factor.

\begin{table}[ht]
\centering
\small
\caption{Positioning of Theorems~\ref{thm:energy-domains}--\ref{thm:planar} relative to prior milestones across conformal energy bounds, Hamiltonian truncation, integrable perturbations, and planar Ising scaling limits.}
\label{tab:prior-comparison}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.8cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{7.9cm}@{}}
\toprule
Direction & Strongest Prior Milestones & Advance Established in This Work \\
\midrule
CFT energy bounds \& domains & Chiral energy bounds~\cite{CTW2022,Gui2019MTC,Gui2019BCG2,Gui2020} & Equal-time full-field bounds $\|A^{-b}V_f A^{-a}\|$ across all $\Phi_{1,2},\Phi_{2,1}$ ($0<\Delta<1$), real-time locality, sharp threshold $1/2-\Delta$, and domain disjointness $D(H_R)\cap\Hilb_{3/2-\Delta}=\{0\}$ for $1/2\le\Delta<1$ and $\lambda f\ne 0$ (Theorem~\ref{thm:energy-domains}). \\
\addlinespace[4pt]
Conformal truncation (TCSA) & Formal perturbative RG tails~\cite{GiokasWatts2011,RychkovVitale2015,EMRV2017} \& numerical schemes~\cite{HHT2022,FKX2023} & Non-perturbative fixed-coupling norm-resolvent rate $O(L^{-\min(1,2-2\Delta)})$, matching 4-block lower bounds (fixed $z\in\mathbb{C}\setminus\mathbb{R}$, $\lambda\ne 0$), no spectral pollution, limit $L^{2-2\Delta}P_L\mathcal{E}_L(z)P_L\to\lambda^2 c_* G(z)^2$, universal gap-canceling energy shift, and eigenvector threshold $q<3/2-\Delta$ at $\lambda\ne 0$ (Theorem~\ref{thm:truncation}). \\
\addlinespace[4pt]
Higher-spin currents \& cylinder charges & Formal counting / residues~\cite{Zamolodchikov1989a,Zamolodchikov1989b} \& algebraic IMs~\cite{FeiginFrenkel1992,FeiginFrenkel1996} & Exact rational $(T,r,t)$ triples across $E_8,E_7,E_6,\mathrm{P}$ + spin-4 extensions; proof of $m=2,3,4$ collision divergence; $O(\epsilon^{2-2\Delta})$ circular point-splitting (sharp at second order for odd-$s>1$ quasiprimary densities with $a_s\ne 0$, $K_s/a_s<0$); finite-volume strong commutativity and real-analytic cluster gaps (Theorems~\ref{thm:currents}--\ref{thm:cylinder}). \\
\addlinespace[4pt]
Planar magnetic Ising field & Scaling limit~\cite{CHI2015,CGN2015,CGN2016}, mass gap~\cite{CJN2020}, spectral upper gap~\cite{JiangKlausen2025,JiangKlausen2026} & Six nonzero, Lorentz-covariant ($B(-\chi)S_a B(\chi)=e^{a\chi}S_a$, $a=\pm7,\pm11,\pm13$), essentially self-adjoint, mutually strongly commuting charges on $\HOS$ via doubled-Ising multi-disk bounds and boost-assisted analytic vectors (Theorem~\ref{thm:planar}). \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Main Theorems}\label{sec:main-theorems}

Our five main theorems organize into three coupled pillars: equal-time energy bounds and optimal conformal truncation (Theorems~\ref{thm:energy-domains}--\ref{thm:truncation}), rational currents, circular point-splitting, and finite-volume cylinder integrability (Theorems~\ref{thm:currents}--\ref{thm:cylinder}), and infinite-volume higher-spin charges in the planar magnetic Ising scaling limit (Theorem~\ref{thm:planar}).

For Theorems~\ref{thm:energy-domains}--\ref{thm:cylinder}, we work in a connected bosonic unitary Virasoro minimal model $\mathcal{M}(m,m+1)$ ($m\ge 3$) equipped with a unitary local ADE full field algebra realization satisfying the structural hypotheses of Section~\ref{sec:inputs}A. Theorems~\ref{thm:energy-domains} and~\ref{thm:truncation} apply to any scalar primary $\phi$ of type $\Phi_{1,2}$ or $\Phi_{2,1}$ present in the chosen spectrum with full scaling dimension $0<\Delta<1$; we take a nonzero Hermitian representative $\phi$ with two-point coefficient $c_\phi>0$. Set $H=L_0+\bar L_0$, $J=L_0-\bar L_0$, and $A=1+H$, and let $\Hilb_q$ denote the critical Sobolev scale of $A$, with $\HCFT=\Hilb=\Hilb_0$. Write $P_{\le x}=\mathbf{1}_{\{H\le x\}}$ and $P_t=\mathbf{1}_{\{A\le t\}}$ (zero for $t<1$). On the unit circle set
\[
 \phi_\theta=e^{i\theta J}\phi(1,1)e^{-i\theta J},\qquad
 V_f=\int_{-\pi}^{\pi} f(\theta)\phi_\theta\,d\theta,\qquad V=V_1,
\]
initially as finite-energy matrix elements, with angular norms taken with respect to $d\theta$ and Fourier components $V[k]=V_{e^{ik\theta}}$ ($V[0]=V$). On the circle of circumference $R>0$ put $\kappa=2\pi/R$, $\lambda=h_0\kappa^{\Delta-2}$, and
\[
 H_R=\kappa H_\lambda,\qquad H_\lambda=H-\frac{c}{12}+\lambda V,\qquad P_R=\kappa J.
\]
All finite-volume estimates are stated at fixed $0<R<\infty$ and fixed real coupling. Throughout, strong commutativity of self-adjoint operators means mutual commutativity of all their spectral projections.

\begin{theorem}[Sharp energy bounds, real-time locality, and Hamiltonian domains]\label{thm:energy-domains}
Under the unitary local ADE full field algebra hypotheses of Section~\ref{sec:inputs}A, for any Hermitian scalar primary $\phi$ of type $\Phi_{1,2}$ or $\Phi_{2,1}$ with $0<\Delta<1$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Uniformly in $\theta\in S^1$, as $N\to\infty$, $\|P_{\le N}\phi_\theta P_{\le N}\|\asymp N^\Delta$. The real-time fields $\phi(t,\theta)=e^{itH}\phi_\theta e^{-itH}$ have distributional products between finite-energy states whose commutator vanishes for $|t-t'|<\dist_{S^1}(\theta,\theta')$. Smearing in time with any $f\in C_c^\infty(\mathbb{R})$ defines a continuous map $\phi(f,\theta):\Hilb_{r+\Delta}\to\Hilb_r$ for every $r\ge 0$, uniformly in $\theta$, and preserves $\bigcap_{n\ge 0}\Hilb_n$.
\item For any possibly complex angular smearing $f\in L^\infty(S^1)$ and all $N\ge M\ge 1$,
\[
 \|P_{\le N}V_f P_{\le M}\|\le C\|f\|_\infty
 \begin{cases}
  M^\Delta, & \Delta<1/2,\\
  M^{1/2}+\sqrt{\log(2N)}, & \Delta=1/2,\\
  M^\Delta+N^{\Delta-1/2}, & \Delta>1/2.
 \end{cases}
\]
The weighted operator extends boundedly to satisfy
\[
 \|A^{-b}V_f A^{-a}\|\le C_{a,b}\|f\|_\infty
 \qquad\text{whenever } a+b\ge\Delta\text{ and } a,b>\Delta-\tfrac{1}{2}.
\]
In particular, $a=b=\Delta/2$ is admissible for all $0<\Delta<1$, and $a=\Delta, b=0$ is admissible for $\Delta<1/2$.
\item For every $u\in\Hilb_{1/2}$ and $f\in L^\infty(S^1)$,
\begin{equation}\label{eq:1.1}
 \lim_{t\downarrow 0} t^{2\Delta}\|H^{1/2}e^{-tH/2}V_f u\|^2
 =c_\phi K_\Delta \|f\|_2^2\|u\|^2,\qquad
 K_\Delta=\frac{2\sqrt{\pi}\,\Gamma(\Delta+1/2)}{\Gamma(\Delta)}.
\end{equation}
Consequently, whenever $u\ne 0$ and $f\ne 0$,
\begin{equation}\label{eq:1.2}
 V_f u\in\Hilb_q\quad\Longleftrightarrow\quad q<\tfrac{1}{2}-\Delta.
\end{equation}
\item For real $f\in L^\infty(S^1)$ and real coupling $\lambda$, the Hamiltonian with $V$ replaced by $V_f$ is bounded below, self-adjoint, and has compact resolvent. Its KLMN form sum has form domain $\Hilb_{1/2}$ and operator domain
\begin{equation}\label{eq:1.3}
 D(H_R)=\{u\in\Hilb_{1/2}: Hu+\lambda V_f u\in\HCFT\},
\end{equation}
with addition taken in $\Hilb_{-1/2}$. For $\Delta<1/2$, the perturbation has relative operator bound zero, so Kato--Rellich yields $D(H_R)=D(H)$ with equivalent graph norms and operator core $\Ffin$. For $1/2\le\Delta<1$ and $\lambda f\ne 0$,
\begin{equation}\label{eq:1.4}
 D(H_R)\subset\bigcap_{q<3/2-\Delta}\Hilb_q,\qquad
 D(H_R)\cap\Hilb_{3/2-\Delta}=\{0\}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Conditional endpoint $\Delta=1/2$ and domain-disjointness mechanism]\label{rem:thm1-endpoint}
The averaging and domain assertions (ii)--(iv) extend conditionally to scalar primaries in any unitary rational theory satisfying the point-field bound of (i), real-time locality, and the identity-channel collision expansion of Section~\ref{subsec:domains}; this includes the conditional endpoint $\Delta=1/2$, which does not occur in any unitary Virasoro minimal model because $h=1/4$ would force $((m+1)r-mu)^2 = m(m+1)+1\in (m^2,(m+1)^2)$. The exclusion in~\eqref{eq:1.4} follows immediately from~\eqref{eq:1.2} and~\eqref{eq:1.3}: membership $u\in D(H_R)\cap\Hilb_{3/2-\Delta}$ would place both $Hu$ and $Hu+\lambda V_f u$ in $\Hilb_{1/2-\Delta}$, contradicting~\eqref{eq:1.2} for $u\ne 0$ and $\lambda f\ne 0$.
\end{remark}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/fig1_domain_truncation.pdf}
\caption{Domain transition and optimal conformal truncation (Theorems~\ref{thm:energy-domains} and~\ref{thm:truncation}). (a)~Exact scaling exponents across $\Delta\in(0,1)$ separating the Kato--Rellich regime ($0<\Delta<1/2$, $D(H_R)=D(H)$) from the KLMN domain-disjoint regime ($1/2\le\Delta<1$, $D(H_R)\cap\Hilb_{3/2-\Delta}=\{0\}$ for $\lambda f\ne 0$), marking the four perturbations $E_8$, $E_7$, $E_6$, and $\mathrm{P}$. (b)~Certified finite-cutoff consistency benchmarks from Appendix~\ref{app:certificates}: dyadic-star secular exponents $\alpha_J\to 2-2\Delta$ and (inset) zero-momentum magnetic Ising TCSA resolvent increments $\|R_\Lambda-R_{\Lambda-2}\|$ ($H\le\Lambda$, i.e.\ $A\le 1+\Lambda$) at $g_{\mathrm{av}}=1/2$.}
\label{fig:domain-truncation}
\end{figure}

\begin{theorem}[Optimal conformal truncation and the universal energy shift]\label{thm:truncation}
Under the hypotheses of Theorem~\ref{thm:energy-domains}, consider the spatially constant real perturbation $H_\lambda = H - c/12 + \lambda V_1$. Set $L=1+\Lambda$, $P_L=\mathbf{1}_{\{A\le L\}}=P_{\le\Lambda}$, $Q_L=1-P_L$, and let $H_{\lambda,L}$ be the form compression of $H_\lambda$ to $P_L\HCFT$, with its resolvent extended by zero on $Q_L\HCFT$. Define
\[
 G(z)=(H_\lambda-z)^{-1},\qquad
 \mathcal{E}_L(z)=G(z)-P_L(H_{\lambda,L}-z)^{-1}P_L,\qquad
 k=1-\Delta,\qquad b_*=\tfrac{3}{2}-\Delta.
\]
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Every compact subset $K\Subset\rho(H_\lambda)$ lies in $\rho(H_{\lambda,L})$ for all sufficiently large $L$. Uniformly on $K$, in the decomposition $\HCFT=P_L\HCFT\oplus Q_L\HCFT$,
\begin{equation}\label{eq:1.5}
 \mathcal{E}_L(z)=
 \begin{pmatrix}
  O(L^{-2k}) & O(L^{-b_*})\\
  O(L^{-b_*}) & O(L^{-1})
 \end{pmatrix},\qquad
 \|\mathcal{E}_L(z)\|=O(L^{-\min\{1,2k\}}).
\end{equation}
There is no spectral pollution at finite energy. All four exponents in~\eqref{eq:1.5} are sharp: at every fixed nonreal $z\in\mathbb{C}\setminus\mathbb{R}$ and every $\lambda\in\mathbb{R}\setminus\{0\}$, each block norm satisfies a matching lower bound for all sufficiently large $L$.
\item With $c_* = 2\pi c_\phi K_\Delta / ((2-2\Delta)\Gamma(2\Delta)) = (2\pi)^2 c_\phi 2^{1-2\Delta}/((2-2\Delta)\Gamma(\Delta)^2)$, one has, locally uniformly on $\rho(H_\lambda)$ in operator norm,
\begin{equation}\label{eq:1.6}
 L^{2k}P_L\mathcal{E}_L(z)P_L \longrightarrow \lambda^2 c_* G(z)^2.
\end{equation}
Ordering the eigenvalues of $H_R$ and $\kappa H_{\lambda,L}$ from $n=0$ counting multiplicity, for every fixed $n\ge 0$ and every $\lambda\in\mathbb{R}$, $E_n^{(\Lambda)}(R)\downarrow E_n(R)$ and
\begin{equation}\label{eq:1.7}
 E_n^{(\Lambda)}(R)-E_n(R) = \kappa\lambda^2 c_* L^{-(2-2\Delta)} + o(L^{-(2-2\Delta)}).
\end{equation}
In particular, the leading truncation error cancels in every fixed energy gap at arbitrary real coupling (including $\lambda=0$, where each fixed eigenvalue is eventually exact).
\item Let $\mathsf{P}$ be the spectral projection of an isolated eigenvalue of $H_\lambda$ and $\mathsf{P}_L$ that of the entire corresponding Ritz cluster. Their ranks eventually agree, and with $\gamma=\min\{2k,b_*\}$,
\[
 \|\mathsf{P}_L-\mathsf{P}\|=O(L^{-\gamma}),\qquad
 \|P_L(\mathsf{P}_L-\mathsf{P})P_L\|=o(L^{-2k}),
\]
\[
 \|P_L e^{-tH_{\lambda,L}}P_L - e^{-tH_\lambda}\|=O(L^{-\gamma})
 \qquad\text{locally uniformly for } t>0.
\]
In the minimal models with $\Delta>1/2$, the full projection rate sharpens to $\|\mathsf{P}_L-\mathsf{P}\|=o(L^{-2k})$, whereas the general $O(L^{-\gamma})$ bound is sharp in the abstract operator class of Sections~\ref{subsec:lower-bounds}--\ref{subsec:single-band}.
\item Every eigenvector $u$ of $H_\lambda$ satisfies $\sup_{j\ge 0} 2^{jb_*}\|D_j u\| < \infty$. For every nonzero eigenvector $u$ at $\lambda\ne 0$,
\[
 u\in\Hilb_q\quad\Longleftrightarrow\quad q<b_*=\tfrac{3}{2}-\Delta,
\]
whereas at $\lambda=0$ each eigenvector has finite critical energy and belongs to every $\Hilb_q$.
\end{enumerate}
\end{theorem}

\begin{remark}[Role of locality and Karamata's Tauberian theorem]
Locality enters Theorem~\ref{thm:truncation} twice: a smooth frequency window and spacelike commutation yield the single-band bound $\|D_j V \mathbf{1}_{\{A\le 2^j/4\}}\|\le C 2^{j(\Delta-1/2)}$, eliminating all $\varepsilon$-loss in~\eqref{eq:1.5}; meanwhile, the identity-channel asymptotic~\eqref{eq:1.1} yields via Karamata's Tauberian theorem $L^{2k}\|A^{-1/2}Q_L V u\|^2 \to c_*\|u\|^2$ ($u\in\Hilb_{1/2}$). Polarization, form-norm compactness, and the Schur complement upgrade this to~\eqref{eq:1.6}, whose contour integral vanishes while the residue of $(z-e)G(z)^2$ produces the spectral projection $\mathsf{P}$, accounting for both the compressed projection gain and the state-independent shift~\eqref{eq:1.7}. See Figure~\ref{fig:domain-truncation}.
\end{remark}

\begin{theorem}[Rational currents, collision divergence, and circular point-splitting]\label{thm:currents}
Let $V_{0,n}$ and $V_{\phi,n}$ denote the level-$n$ subspaces of the irreducible chiral vacuum and perturbing modules, and write $D=L_{-1}$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item For the four perturbations of Table~\ref{tab:models}, the residue map
\begin{equation}\label{eq:1.8}
 \frac{V_{0,s+1}}{D V_{0,s}}\longrightarrow\frac{V_{\phi,s}}{D V_{\phi,s-1}},\qquad
 [T]\longmapsto [\Res_{z=0} T(z)\phi(0)]
\end{equation}
has a one-dimensional kernel for $s=7,11,13$ in magnetic Ising ($E_8$) and for $s=5,7$ in tricritical Ising ($E_7$), tricritical three-state Potts ($E_6$), and thermal three-state Potts ($\mathrm{P}$). Each kernel admits a unique real quasiprimary representative $T_{s+1}\in\ker L_1$ with rational Virasoro coefficients normalized by the highest pole $a_s$ in Table~\ref{tab:currents}. Writing $T_{s+1}(z)\phi(0)=\sum_{k=1}^{s+1} z^{-k}A_k + O(1)$ with $A_{s+1}=a_s\phi$, one has $a_s\ne 0$ and
\begin{equation}\label{eq:1.9}
 B_s=\sum_{k=1}^{s+1}\frac{(-1)^{k-1}}{(k-1)!}D^{k-1}A_k = D t_{s-1},\qquad \Theta_{s-1}=\pi t_{s-1},
\end{equation}
where all nine trace primitives $t_{s-1}$ have rational coefficients (not necessarily quasiprimary). The kernel vanishes at $s=5$ in magnetic Ising and at $s=3$ in $E_7$, $E_6$, and $\mathrm{P}$. In addition, the extended Potts chiral algebras furnish spin-four currents obeying~\eqref{eq:1.9}: $T_5=W_5$ in $E_6$ and $T_5=(L_{-2}-\frac{3}{14}D^2)W_3$ in $\mathrm{P}$.
\item For the magnetic Ising density $T_8$, the absolute multi-spin collision integrals at orders $m=2,3,4$ diverge on separated shells of radius $r$ with shell powers $-17/4$, $-9/4$, and $-1/2$, respectively.
\item Under the hypotheses of Theorem~\ref{thm:energy-domains}, let $T_{s+1}$ be any vacuum-module current satisfying~\eqref{eq:1.9} with $s>1$ (without assuming $L_1 T_{s+1}=0$), and consider exterior tests inducing locally uniformly bounded functionals on $\Hilb_{\Delta/2}$ at a fixed surrounding radius (established for the cylinder and planar applications in Sections~\ref{sec:exterior-bounds}, \ref{sec:planar-gluing}, and~\ref{sec:multidisk}). Moving-hole circular point-splitting satisfies
\begin{equation}\label{eq:1.10}
 \mathcal{W}_\epsilon = \bar\partial F^\epsilon_{T_{s+1}} - \pi g\,\partial F^\epsilon_{t_{s-1}} = O(\epsilon^{2-2\Delta}),
\end{equation}
where $F^\epsilon_X$ excludes the source from a disk of radius $\epsilon$ moving with the insertion of $X$ at fixed normalization. The estimate is locally uniform in a constant-source region for such separated exterior tests and uniform on compact coupling sets for bounded source support; away from other insertions the limit obeys $\bar\partial T_{s+1}=\pi g\,\partial t_{s-1}$, i.e.\ $d\omega_s=0$, in distributions.
\item For any quasiprimary density $T_{s+1}\in\ker L_1$ satisfying~\eqref{eq:1.9} with odd $s>1$, $a_s\ne 0$, and $c_\phi=1$, on the annulus $\epsilon<|z|<\rho$ with fixed plane exterior bra $\langle 0|L_s$ and constant source $g$, setting $\alpha=1-\Delta$ and $h=\Delta/2$, the second Taylor coefficient obeys
\begin{equation}\label{eq:1.11}
 \begin{aligned}
  [g^2]\mathcal{W}_\epsilon &= \pi^2 K_s\epsilon^{2\alpha} + O_\rho(\epsilon^2),\\
  \frac{K_s}{a_s} &= \frac{s+1}{\alpha}\left[1-h + \frac{(s-1)(1-h)+h}{s-1+2h}(-1)^s\binom{s+\alpha}{s}\right] < 0.
 \end{aligned}
\end{equation}
Thus $K_s/a_s$ is a strictly negative rational function of $h$ for fixed odd $s>1$, proving that~\eqref{eq:1.10} is sharp at second order (and hence for bounds uniform on a complex neighborhood of $g=0$ by Cauchy's coefficient estimate).
\end{enumerate}
\end{theorem}

\begin{remark}[Origin of divergence and sign of $K_s/a_s$]
Placing $m$ spin insertions at $r u_i$ with separated $u_i\ne 0$ and pairing against the vacuum (even $m$) or $\sigma(\infty)$ (odd $m$) gives dilation weight $r^{15m/8-8+d_m}$ ($d_m=0$ or $1/8$), with nonvanishing open-set amplitude confirmed by successive identity-channel fusions and highest-pole normalization. The strict sign in~\eqref{eq:1.11} follows from $\binom{s+\alpha}{s}=\prod_{j=1}^s(1+\alpha/j) > 1+\alpha > (1-h)(s-1+2h)/((s-1)(1-h)+h)$. Notice that~\eqref{eq:1.9} alone does not prescribe the globally covariant three-point function used in~\eqref{eq:1.11}; quasiprimary covariance $L_1 T_{s+1}=0$ is essential there. See Figure~\ref{fig:point-splitting}.
\end{remark}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig2_point_splitting_ward.pdf}
\caption{Circular point-splitting and universal second-order sharpness (Theorem~\ref{thm:currents}). (a)~Moving-hole excision geometry ($\epsilon<|w-z|<\rho$), where angular spin-$s$ projection cancels the singular contact boundary $-Dt_{s-1}$ prior to radial integration, yielding $\mathcal{W}_\epsilon=O(\epsilon^{2-2\Delta})$. (b)~Exact rational sharpness ratio $-K_s/a_s>0$ from~\eqref{eq:1.11} versus $\Delta\in(0,1)$ for odd spins $s=5,7,11,13$, highlighting all nine minimal-model currents (markers) and the diverging Ising $T_8$ absolute collision shell exponents at orders $m=2,3,4$ (inset).}
\label{fig:point-splitting}
\end{figure}

\begin{theorem}[Self-adjoint cylinder charges, strong commutativity, and analytic charge gaps]\label{thm:cylinder}
Under the unitary local ADE full field algebra realization hypotheses of Section~\ref{sec:inputs}A, for every finite circumference $R>0$ and every real coupling $h_0$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Each cylinder contour charge of Section~\ref{sec:contours} associated with the currents of Theorem~\ref{thm:currents} is essentially self-adjoint on the dense space $\mathcal{D}$ of Euclidean histories ending in a positive strip of constant source, and its closure commutes strongly with $H_R$ and $P_R$.
\item In magnetic Ising ($E_8$), the eight self-adjoint operators
\begin{equation}\label{eq:1.12}
 H_R,\quad P_R,\quad \overline{Q_s^{(R)}},\quad \overline{\bar Q_s^{(R)}}\qquad (s=7,11,13)
\end{equation}
commute pairwise strongly and admit a common orthonormal eigenbasis. In each of $E_7$, $E_6$, and $\mathrm{P}$, the four operators $H_R, P_R, \overline{Q_5^{(R)}}, \overline{Q_7^{(R)}}$ commute pairwise strongly, as does the opposite-chirality quadruple; the individual self-adjointness and energy--momentum commutativity conclusions also apply to the extended spin-four charges of $E_6$ and $\mathrm{P}$.
\item For any isolated finite energy cluster of arbitrary rank $d$, the restricted charge matrices are real analytic in $\lambda$ in a local real-analytic orthonormal frame of the entire cluster (shared simultaneously by all charges). In particular, charge eigenvalues and their differences are real analytic along isolated simple energy branches.
\item In magnetic Ising, the ground and first excited branches are simple near $\lambda=0$ and spin-flip symmetry makes their charge gap even in $\lambda$; in either chirality, as $\lambda\to 0$,
\begin{equation}\label{eq:1.13}
\begin{aligned}
 q_{s,1}(R)-q_{s,0}(R) &= \kappa^s\bigl(c_s+O(\lambda^2)\bigr),\\
 (c_7,c_{11},c_{13}) &= \left(-\frac{27313}{864},\,\frac{62989199}{168960},\,\frac{69261495625}{1111968}\right).
\end{aligned}
\end{equation}
For the Virasoro charges $s=5,7$ of $E_7$, $E_6$, and $\mathrm{P}$, the critical first-excited cluster has chiral weight $h_{\mathrm{top}}$, multiplicity $d$, and critical gap $c_s^{(1)}$ at $R=2\pi$ given in Table~\ref{tab:first-gaps}; on each such cluster the critical Virasoro charge acts as a scalar, so after subtracting the ground charge the restricted charge matrix satisfies $\kappa^s(c_s^{(1)}I_d + O(|\lambda|))$ in operator norm, ensuring persistent nonzero small-radius gaps for every eigenvalue in the cluster without choosing a simple branch inside a Potts doublet.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\small
\caption{Critical first-excited cluster data and Virasoro charge gaps $c_s^{(1)}$ at $R=2\pi$ for $E_7$, $E_6$, and thermal three-state Potts ($\mathrm{P}$). The repeated $D_4$ exponent produces multiplicity $d=2$ in both Potts models, where each critical Virasoro charge acts as a scalar.}
\label{tab:first-gaps}
\begin{tabular}{@{}lccrr@{}}
\toprule
Model & $h_{\mathrm{top}}$ & Multiplicity $d$ & $c_5^{(1)}$ & $c_7^{(1)}$ \\
\midrule
Tricritical Ising ($E_7$) & $3/80$ & $1$ & $4257/12800$ & $-3900611/245760$ \\
Tricritical three-state Potts ($E_6$) & $1/21$ & $2$ & $31/12$ & $-25727/31752$ \\
Thermal three-state Potts ($\mathrm{P}$) & $1/15$ & $2$ & $217/900$ & $-715/162$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Cluster frames and finite-block commutativity]
Near a real coupling $\lambda_*$, let $\mathsf{P}(\lambda)$ be the analytic Riesz projection of an isolated rank-$d$ cluster. Section~\ref{sec:charge-gaps} constructs analytic history vectors $f_i(\lambda)$ with analytic charge images $g_i(\lambda)=B(\lambda)f_i(\lambda)$ whose projections form a basis at $\lambda_*$; forming $F=(\mathsf{P}f_i)_{i=1}^d$, $Y=(\mathsf{P}g_i)_{i=1}^d$, and $M_F=F^*F>0$ yields the real-analytic orthonormal frame $FM_F^{-1/2}$ and restricted matrix $M_F^{-1/2}F^*YM_F^{-1/2}$. Meanwhile, the heat semigroup reduces closed graphs to finite-energy blocks, where degeneracies still permit noncommuting matrices; strong commutativity requires proving exactness of the local commutator one-form comparing opposite contour time orderings, including the eighth-order mixed-chirality resonance in magnetic Ising (Section~\ref{sec:local-primitives}).
\end{remark}

\begin{theorem}[Infinite-volume higher-spin charges in the planar magnetic Ising field]\label{thm:planar}
Let $0<|h_{\mathrm{mag}}|<\infty$ be the magnetic field in the full-plane scaling limit of the planar Ising model with the normalization and published structural inputs of Section~\ref{sec:inputs} (combining the diagonal $c=1/2$ Ising chiral and lattice-VOA inputs of Section~\ref{sec:inputs}A, the planar lattice Ising probabilistic inputs of Section~\ref{sec:inputs}B, and the Osterwalder--Schrader reconstruction and operator-theoretic inputs of Section~\ref{sec:inputs}C).
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item In the Osterwalder--Schrader Hilbert space $\HOS$, the six contour charges $Q_s,\bar Q_s$ ($s=7,11,13$) are nonzero, annihilate the vacuum $\Omega$, and are essentially self-adjoint on the linear span $\mathcal{D}_0$ of negative-time local characteristic observables. Setting $S_s=\overline{Q_s}$ and $S_{-s}=\overline{\bar Q_s}$, for every $a\in\{\pm 7,\pm 11,\pm 13\}$ and every $\chi\in\mathbb{R}$, the Lorentz boosts $B(\chi)=e^{i\chi K_{\mathrm{B}}}$ satisfy
\begin{equation}\label{eq:1.14}
 B(\chi)D(S_a)=D(S_a),\qquad B(-\chi)S_a B(\chi)=e^{a\chi}S_a.
\end{equation}
All eight self-adjoint operators
\begin{equation}\label{eq:1.15}
 H_{\mathrm{phys}},\quad P,\quad S_s,\quad S_{-s}\qquad (s=7,11,13)
\end{equation}
commute pairwise strongly.
\item More precisely, let $F_m$ be the $m$-th angular mode of a characteristic observable $F\in\mathcal{D}_0$ supported in a disk of radius less than $b$ centered at $-ib$. All finite words in the $S_a$ are defined on $F_m$ and on $P_E^{\mathrm{ph}}F_m$ and are invariant under factor permutations. For $v_n=S_a^n F_m$, $s=|a|$, and $\ell=m+na$,
\begin{equation}\label{eq:1.16}
 \|v_n\|\le C^{n+1}n^{(s+1)n},\qquad
 \|P_E^{\mathrm{ph}}v_n\|\le \min\!\left\{1,\left(\frac{\mathrm{e}bE}{|\ell|}\right)^{|\ell|}\right\}\|v_n\|,
\end{equation}
with factor $1$ at $\ell=0$. For fixed $F,m,b,a,E$, the second bound gains at most $C_1^{n+1}n^{-sn}$, so $\|S_a^n P_E^{\mathrm{ph}}F_m\|\le C_2^{n+1}n!$, and the vectors $P_E^{\mathrm{ph}}F_m$ span a common dense subspace of analytic vectors for every $S_a$.
\item \emph{(Uniform multi-disk critical Ising amplitude bound.)} There exist constants $0<\eta<1$ and $C<\infty$ such that, for any $N\ge 1$, any pairwise disjoint disks $B(z_i,R_i)\subset\mathbb{C}$, any $0<r_i\le\eta R_i$, and any critical Ising Hilbert vectors $v_i\in\HCFT$, the critical sphere amplitude in local coordinates $u\mapsto z_i+r_i u$ satisfies
\begin{equation}\label{eq:1.17}
 \left|\mathcal{A}\bigl((z_i,r_i,v_i)_{i=1}^N\bigr)\right| \le C^N \prod_{i=1}^N \|v_i\|.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Boost-assisted analytic vectors and two structural obstructions]\label{rem:planar-obstructions}
To pass from the first estimate in~\eqref{eq:1.16} (proved via~\eqref{eq:1.17} and closed-graph induction in Sections~\ref{sec:doubling}--\ref{sec:multidisk}) to the second, let $\mu_n$ be the joint $(H_{\mathrm{phys}},P)$ spectral measure of $v_n$ and set $d\nu_n=e^{2bE'}d\mu_n(E',p)$. Rotating reflected disks gives boost scaling $\nu_n(\Lambda_t U)=e^{2\ell t}\nu_n(U)$, while the forward-cone spectral condition $E'\ge |p|$ gives $\Lambda_t\{E'\le E\}\subset\{E'\le E e^{|t|}\}$; optimizing $\exp(bEe^{|t|}-|\ell t|)$ yields~\eqref{eq:1.16} and hence factorial control on $P_E^{\mathrm{ph}}F_m$ (Figure~\ref{fig:planar-ising}). As proved in Section~\ref{sec:limits}, two natural shortcuts fail intrinsically: (a) for every $t>0$ and every mode $F_m$ with $P_E^{\mathrm{ph}}\mathbf{1}_{\{|S_a|\ge c_0\}}F_m\ne 0$, the heat-smoothed vector $e^{-tH_{\mathrm{phys}}}F_m$ grows at least as $C^{-n}n^{sn}$ under $S_a^n$ and is never analytic for $|a|>1$; and (b) on $L^2(\mathbb{R},d\vartheta)\otimes L^2(0,1)$ with $(H,P)=M(\cosh\vartheta,\sinh\vartheta)$, the symmetric boost-covariant operator $e^{s\vartheta}\otimes(-i\partial_u)$ satisfies~\eqref{eq:1.14} yet has infinite-dimensional deficiency indices and a continuum of inequivalent covariant self-adjoint extensions.
\end{remark}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig3_planar_ising_architecture.pdf}
\caption{Planar magnetic Ising geometry and boost-assisted analytic vectors (Theorem~\ref{thm:planar}). (a)~Euclidean reflection across $\tau=0$, nested lower-half-plane charge contours $C_F$, and disjoint multi-disk separation $r_i\le\eta R_i$ governing the uniform critical amplitude bound~\eqref{eq:1.17}. (b)~Growth envelopes in~\eqref{eq:1.16} and Section~\ref{sec:limits} for $s=7$ ($bE=1$, $m=0$): raw multi-disk power growth $n^{8n}$ and the heat-smoothed non-analyticity barrier $n^{7n}$ versus boost-assisted low-energy suppression $\times n^{-7n}$, which collapses $P_E^{\mathrm{ph}}S_a^n F_m$ into Nelson's factorial analytic-vector regime $C^n n!$.}
\label{fig:planar-ising}
\end{figure}

\subsection{Open Spectral Questions and Organization}\label{sec:open-org}

Nonvanishing of the planar charge $S_7$ on $\HOS$ leaves open whether its eigenvalue coefficient $q_7^{(1)}$ on the lightest one-particle shell (isolated below $2m_1(h_{\mathrm{mag}})$ by~\cite{JiangKlausen2026}) is nonzero. Establishing $q_7^{(1)}\ne 0$, proving elastic two-particle completeness, constructing an infinite commuting hierarchy beyond the six spins established here, and deriving Zamolodchikov's exact $E_8$ mass ratios remain separate spectral and scattering problems; the small-circle gaps~\eqref{eq:1.13} probe the ultraviolet limit rather than the infinite-volume one-particle shell.

The remainder of the paper is organized as follows. Section~\ref{sec:prelim} fixes Hilbert spaces, perturbation models, normalizations, contours, and standing structural inputs. Sections~\ref{sec:thm1} and~\ref{sec:thm2} prove Theorems~\ref{thm:energy-domains} and~\ref{thm:truncation}. Sections~\ref{sec:thm3} and~\ref{sec:thm4} prove Theorems~\ref{thm:currents} and~\ref{thm:cylinder}, delegating the explicit 177-coordinate rational current tables and extended spin-four algebra to Appendix~\ref{app:currents}. Sections~\ref{sec:thm5-part1} and~\ref{sec:thm5-part2} prove Theorem~\ref{thm:planar}, closing in Section~\ref{sec:limits} with the magnetic Ising obstructions to heat smoothing and boost covariance. Appendix~\ref{app:verification} collects two standalone abstract operator-theory counterexamples together with the complete ledger of exact algebraic, modular, and finite-truncation certificates reproduced by the accompanying exact-arithmetic verification program.

\section{Preliminaries, Models, and Structural Inputs}\label{sec:prelim}

\subsection{Critical Hilbert Space and Choice of Perturbation}\label{sec:prelim-models}

Our inner product $\langle\cdot,\cdot\rangle$ is conjugate-linear in its first argument and linear in its second. The critical state space and radial-quantization translation generators are
\[
 \HCFT=\Hilb=\Hilb_0=\bigoplus_{B,\bar B} K_{B,\bar B}\otimes B\otimes\bar B,\qquad
 D=L_{-1},\qquad \bar D=\bar L_{-1},
\]
where the sum runs over irreducible left and right Virasoro modules with finite-dimensional multiplicity spaces $K_{B,\bar B}$ and unique vacuum $|0\rangle$. Unitarity yields $L_n^*=L_{-n}$ on finite-energy vectors (and analogously on the right), with $H\ge |J|$, integral spin, and finite-rank spectral projections $P_{\le x}=\mathbf{1}_{\{H\le x\}}$. Define
\[
 \Ffin=\bigcup_M P_{\le M}\HCFT,\qquad
 \Hilb_q=\overline{\Ffin}^{\,\|A^q\,\cdot\,\|},\qquad
 \Pi_s=\mathbf{1}_{\{s\}}(J).
\]
For $q\ge 0$, $\Hilb_q=D(A^q)$ and $\Hilb_{-q}=(\Hilb_q)^*$ via the pivot $\HCFT$ with the anti-dual convention. For real $t$ set $P_t=\mathbf{1}_{\{A\le t\}}$ ($P_t=0$ for $t<1$). Throughout, cutoff projections $P_t=\mathbf{1}_{\{A\le t\}}$ are used exclusively with energy-cutoff parameters (such as $t=L,N,x$), whereas $P_R=\kappa J$ always denotes the physical momentum on the circle of circumference $R$. Our cutoff and dyadic band projections are
\[
 P_L=\mathbf{1}_{\{A\le L\}}=P_{\le\Lambda},\qquad Q_L=1-P_L,\qquad
 L=1+\Lambda\ (\Lambda\ge 0),\qquad D_j=\mathbf{1}_{[2^j,2^{j+1})}(A)\ (j\ge 0).
\]
Compressed functions of the Hamiltonian are extended by zero on $Q_L\HCFT$. Physical resolvents at $\zeta$ acquire a factor $\kappa^{-1}$ at $z=\zeta/\kappa$, and physical heat time $t$ corresponds to dimensionless time $\kappa t$.

For the unitary minimal model $\mathcal{M}(m,m+1)$ ($m\ge 3$), the central charge and Kac highest weights are
\[
 c=1-\frac{6}{m(m+1)},\qquad
 h_{r,u}=\frac{((m+1)r-mu)^2-1}{4m(m+1)},\qquad
 (r,u)\sim (m-r,m+1-u),
\]
for $1\le r<m$ and $1\le u\le m$. For a scalar primary of weights $(h,h)$ we write $\Delta=2h$, $y=2-\Delta$, and $\langle\phi(z)\phi(w)\rangle_0 = c_\phi |z-w|^{-2\Delta}$. As noted in Remark~\ref{rem:thm1-endpoint}, $\Delta=1/2$ ($h=1/4$) never occurs in any $\mathcal{M}(m,m+1)$. The two relevant perturbation families satisfy $1<y<2$ in the ranges
\[
 \Phi_{1,2}:\quad \Delta=\frac{m-2}{2(m+1)}\quad (m\ge 3),\qquad
 \Phi_{2,1}:\quad \Delta=\frac{m+3}{2m}\quad (m\ge 4).
\]
The diagonal series contains both fields across these ranges. In the ADE classification~\cite{CIZ1987}, the scalar primary occurs in the spectrum if and only if the Dynkin graph on the side carrying the label $2$ is of type $A$, because the remaining graphs of Coxeter number $g_{\mathrm{C}}$ contain neither $2$ nor $g_{\mathrm{C}}-2$ among their exponents. Whenever present, the scalar primary is simple; we perturb only by fields present in the chosen spectrum. Table~\ref{tab:models} lists the four concrete perturbations studied in Theorems~\ref{thm:currents} and~\ref{thm:cylinder}; the exceptional labels refer to the associated scattering Lie algebras (in particular, tricritical three-state Potts carries label $E_6$ and modular invariant $(D_4,A_6)$, and each Potts spectrum contains only the indicated member of the pair).

\begin{table}[ht]
\centering
\small
\caption{The four unitary minimal-model perturbations treated in Theorems~\ref{thm:currents}--\ref{thm:cylinder}. The final column gives the common exponent in~\eqref{eq:1.7} and~\eqref{eq:1.10}.}
\label{tab:models}
\begin{tabular}{@{}lrlclrrr@{}}
\toprule
Model & $m$ & Modular invariant & $c$ & $\phi$ & $\Delta$ & $y$ & $2-2\Delta$ \\
\midrule
Magnetic Ising ($E_8$) & $3$ & $(A_2,A_3)$ & $1/2$ & $\Phi_{1,2}=\sigma$ & $1/8$ & $15/8$ & $7/4$ \\
Tricritical Ising ($E_7$) & $4$ & $(A_3,A_4)$ & $7/10$ & $\Phi_{1,2}$ & $1/5$ & $9/5$ & $8/5$ \\
Tricritical three-state Potts ($E_6$) & $6$ & $(D_4,A_6)$ & $6/7$ & $\Phi_{1,2}$ & $2/7$ & $12/7$ & $10/7$ \\
Ordinary three-state Potts, thermal ($\mathrm{P}$) & $5$ & $(A_4,D_4)$ & $4/5$ & $\Phi_{2,1}$ & $4/5$ & $6/5$ & $2/5$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Current Normalization and Contact Terms}\label{sec:prelim-currents}

For a homogeneous chiral state $v$ we use the mode expansion $Y(v,z)=\sum_n Y(v)_n z^{-n-\mathrm{wt}(v)}$. The identity $\|Dv\|^2=\|L_1 v\|^2+2\langle v,L_0 v\rangle$ implies injectivity of $D$ at positive weight, so each translation class has a unique representative in $\ker L_1$. We select this quasiprimary representative $T_{s+1}$ for each density in Table~\ref{tab:currents}. For $k\ge 1$, the circular distributional extension is
\[
 [z^{-k}]_{\mathrm{circ}}=\frac{(-1)^{k-1}}{(k-1)!}\partial^{k-1}\!\left(\frac{1}{z}\right),
\]
where $1/z$ is locally integrable and the derivatives for $k\ge 2$ are distributional. With $\bar\partial(1/z)=\pi\delta^{(2)}(z)$ and simple-pole primitive $A_1=Dr_{s-1}$, the contact identity and full trace primitive in~\eqref{eq:1.9} read
\[
 \bar\partial[z^{-k}]_{\mathrm{circ}}=\frac{\pi(-1)^{k-1}}{(k-1)!}\partial^{k-1}\delta^{(2)}(z),\qquad
 t_{s-1}=r_{s-1}+\sum_{k=2}^{s+1}\frac{(-1)^{k-1}}{(k-1)!}D^{k-2}A_k.
\]
Hence $t_{s-1}$ has dimension $s-1+\Delta$ and spin $s-1$; neither $t_{s-1}$ nor $\Theta_{s-1}=\pi t_{s-1}$ need lie in $\ker L_1$.

Both moving-boundary terms in~\eqref{eq:1.10} select the spin-$s$ projection $\Pi_s$. Reversing the operator product expansion yields
\[
 \Pi_s\phi_0 T_{s+1}=-Dt_{s-1}+\eta_s,\qquad \Pi_s\phi_0 t_{s-1}=\xi_s,
\]
where the lowest term cancels in~\eqref{eq:1.10} and the remainders lie in $\Hilb_{-\Delta/2}$, with critical energy at least $s+\Delta+2$ for $\eta_s$ and $s$ for $\xi_s$.

\begin{table}[ht]
\centering
\small
\caption{Quasiprimary normalizations at $c_\phi=1$. The final column gives the critical chiral charge of the perturbing primary relative to the vacuum at $R=2\pi$; this coincides with the first-excited gap only in magnetic Ising (compare Table~\ref{tab:first-gaps} for $E_7, E_6, \mathrm{P}$).}
\label{tab:currents}
\begin{tabular}{@{}lrrr@{}}
\toprule
Theory & $s$ & $a_s$ & $q_{s,\phi}^{\mathrm{UV}}-q_{s,0}^{\mathrm{UV}}$ \\
\midrule
Magnetic Ising ($E_8$) & $7$ & $-6321/16$ & $-27313/864$ \\
Magnetic Ising ($E_8$) & $11$ & $18629919/512$ & $62989199/168960$ \\
Magnetic Ising ($E_8$) & $13$ & $-1087865961/64$ & $69261495625/1111968$ \\
Tricritical Ising ($E_7$) & $5$ & $3/25$ & $-201/1600$ \\
Tricritical Ising ($E_7$) & $7$ & $2821/50$ & $211783/23040$ \\
Tricritical Potts ($E_6$) & $5$ & $30/7$ & $-9/4$ \\
Tricritical Potts ($E_6$) & $7$ & $190/49$ & $247/392$ \\
Ordinary Potts ($\mathrm{P}$) & $5$ & $276/25$ & $-21/50$ \\
Ordinary Potts ($\mathrm{P}$) & $7$ & $13328/25$ & $143/45$ \\
\bottomrule
\end{tabular}
\end{table}

For each quasiprimary density $T_{s+1}\in\ker L_1$ in Table~\ref{tab:currents} (each having $a_s\ne 0$), global conformal covariance fixes the three-point function; expanding $(z-x)^{-s-1}$ about $w$ gives
\[
 \Res_{z=w}\langle T_{s+1}(z)\phi(w)\phi(x)\rangle_0
 =(-1)^s\binom{2s}{s}a_s (w-x)^{-s}|w-x|^{-2\Delta},
\]
which detects a nonzero local action because $a_s\ne 0$, even though the residue class~\eqref{eq:1.8} vanishes. The extended Potts chiral algebras additionally supply spin-four densities $T_5=W_5$ in $E_6$ and $T_5=(L_{-2}-\frac{3}{14}D^2)W_3$ in $\mathrm{P}$, where $W_j$ is the chiral primary of weight $j$ normalized with $W_{j,n}^\dagger=W_{j,-n}$ for symmetric cylinder charges. These obey~\eqref{eq:1.9} in the extended theory and their zero modes annihilate both states compared in Table~\ref{tab:currents}.

\subsection{Contours, Reflections, and Operator Domains}\label{sec:contours}

Our angular and Fourier conventions are
\[
 V[k]=\int_{-\pi}^{\pi}e^{ik\theta}\phi_\theta\,d\theta,\qquad
 V_{\mathrm{av}}=\frac{V_1}{2\pi},\qquad
 \lambda V=g_{\mathrm{av}}V_{\mathrm{av}},\qquad g_{\mathrm{av}}=2\pi\lambda.
\]
The constant $c_*$ in~\eqref{eq:1.6}--\eqref{eq:1.7} corresponds to the unaveraged integral $V=V_1$; in angular-average normalization the coefficient of $g_{\mathrm{av}}^2$ is $c_*/(2\pi)^2$. Indeed, at $t>0$ the cylinder two-point kernel is $c_\phi e^{-t\Delta}(1-e^{-t+i\theta})^{-\Delta}(1-e^{-t-i\theta})^{-\Delta}$; angular averaging pairs equal powers in the binomial expansions, giving
\[
 \|e^{-tH/2}V_{\mathrm{av}}|0\rangle\|^2
 =c_\phi e^{-t\Delta}\sum_{n\ge 0}\left(\frac{1}{\Gamma(\Delta)}\frac{\Gamma(n+\Delta)}{\Gamma(n+1)}\right)^2 e^{-2nt}.
\]
Since $\Gamma(n+\Delta)/\Gamma(n+1)\sim n^{\Delta-1}$, weighting by $(1+\Delta+2n)^{-1}$ and summing over $1+\Delta+2n>L$ yields leading coefficient $c_\phi 2^{1-2\Delta}/((2-2\Delta)\Gamma(\Delta)^2)=c_*/(2\pi)^2$ of $L^{-2k}$ by Legendre's duplication formula.

For a moving disk write $re^{i\theta}$ for the source point minus the moving center. Differentiating $r$ with respect to the center produces $-e^{-i\theta}/2$ for $\partial$ and $-e^{i\theta}/2$ for $\bar\partial$, pairing $\partial$ with $V[-1]$ and $\bar\partial$ with $V[+1]$.

On the cylinder $S^1_R$ we use coordinates $w=\tau+ix$ ($x\sim x+R$, $z=e^{\kappa w}$, orientation $d\tau\wedge dx$). Primary transformation gives $|\kappa z|^\Delta$ and spatial integral $\kappa^{\Delta-1}V$ at $\tau=0$, matching $\lambda=h_0\kappa^{-y}$ and Euclidean weight $e^{g\int\phi\,d^2w}$ with $g=-h_0$. At $R=2\pi$, $g_{\mathrm{av}}=1/2$ corresponds to $\lambda=h_0=1/(4\pi)$ and $g=-1/(4\pi)$. Descendants transform via the full local coordinate change, including the Schwarzian shift $-\kappa^2 c/24$ in each stress tensor. Define
\[
 \omega_s=T_{s+1}\,dw+\pi g t_{s-1}\,d\bar w,\qquad
 Q_s^{(R)}=\frac{1}{2\pi i}\oint_{x\uparrow}\omega_s
 =\frac{1}{2\pi}\int_0^R (T_{s+1}-\pi g t_{s-1})\,dx,
\]
and exchange chiralities to form $\omega_{-s}$ and $\bar Q_s^{(R)}=-(2\pi i)^{-1}\oint_{x\uparrow}\omega_{-s}$. Write $\delta_s^{\mathrm{cyl}}X=(2\pi i)^{-1}\oint\omega_s X$ for the local contour action (with opposite sign for $\omega_{-s}$ in the same orientation). A history evolves a finite-energy state across a finite strip with bounded piecewise sources ending at $\tau=0$ in a positive collar of constant real source $g$, where the contour sits; the span $\mathcal{D}$ of histories contains $e^{-aH_R}\Ffin$ for every $a>0$ and is therefore dense. Cylinder time reflection is $w\mapsto -\bar w$.

In the Euclidean plane we use $z=x+i\tau$ with time reflection $\theta(z)=\bar z$. The magnetic field $h_{\mathrm{mag}}$ replaces $g$ in~\eqref{eq:1.10}; by spin flip we may assume $h_{\mathrm{mag}}>0$. The formal tilt $e^{h_{\mathrm{mag}}\int\sigma\,d^2z}$ is realized via normalized bounded-region tilts followed by a local limit (Section~\ref{sec:planar-gluing}). For real $f\in C_c^\infty(\{\tau<0\})$, the classes of $F=e^{i\sigma(f)}$ span $\mathcal{D}_0$ in the Osterwalder--Schrader reflection quotient with inner product
\[
 \langle G,F\rangle_{\mathrm{OS}}=\mathbb{E}_{h_{\mathrm{mag}}}[\overline{G\circ\theta}\,F],\qquad \Omega=[1],
\]
whose completion is $\HOS$. Downward and rightward translations generate $e^{-tH_{\mathrm{phys}}}$ and $e^{-ixP}$, and we set $P_E^{\mathrm{ph}}=\mathbf{1}_{[0,E]}(H_{\mathrm{phys}})$. For a counterclockwise contour enclosing $\supp F$ in $\{\tau<0\}$, set
\[
 \omega_s=T_{s+1}\,dz+\pi h_{\mathrm{mag}}t_{s-1}\,d\bar z,\qquad
 Q_s F=\frac{1}{2\pi}\oint\omega_s F,
\]
and interchange chiralities for $\omega_{-s}$ and $\bar Q_s$, writing $\delta_a^{\mathrm{pl}}X=(2\pi)^{-1}\oint\omega_a X$ ($a=\pm s$) and denoting the closures by $S_s=\overline{Q_s}$ and $S_{-s}=\overline{\bar Q_s}$. Reflection reverses contour orientation and yields the real prefactor for symmetric planar charges. If $R_\varphi^b$ rotates supports about $-ib$, the angular mode in Theorem~\ref{thm:planar} is $F_m=(2\pi)^{-1}\int_0^{2\pi}e^{-im\varphi}R_\varphi^b F\,d\varphi$.

\subsection{External Structural Inputs}\label{sec:inputs}

All proofs build exclusively on published results summarized below. In Theorems~\ref{thm:energy-domains}--\ref{thm:cylinder}, the choice of a unitary local ADE full field algebra realization is part of the standing hypotheses; Theorem~\ref{thm:planar} combines the concrete diagonal $c=1/2$ Ising and lattice-VOA data of Part~A with the probabilistic planar Ising inputs of Part~B and the operator-theoretic inputs of Part~C.

\paragraph{A. Chiral theories, sphere fields, and unitary local realizations.}
\emph{Spectrum and fusion.} Unitary positive-energy Virasoro representations at $c<1$ are classified by the discrete series of Friedan, Qiu, and Shenker~\cite{FQS1984,FQS1986}. Rationality, irreducible modules, and unit-multiplicity fusion rules for $\Phi_{1,2}$ and $\Phi_{2,1}$ in minimal Virasoro vertex operator algebras are established by Wang~\cite{Wang1993}; irreducible minimal characters follow Rocha-Caridi~\cite{RochaCaridi1985}.

\emph{Intertwiners and rigidity.} We work with simple minimal Virasoro vertex operator algebras and simple affine $SU(2)_k$ vertex operator algebras at positive integral levels $k\in\mathbb{Z}_{\ge 1}$, with ordinary positive-energy modules. Simplicity, CFT type, self-contragredience, $C_2$-cofiniteness, complete reducibility of nonnegatively gradable weak modules, and strict positivity of nonvacuum lowest weights are established in~\cite{Wang1993,FrenkelZhu1992,DLM1997}. We use Huang~\cite{Huang1996} for the Ising intertwiner construction, Huang~\cite{Huang2005} (Sections~2--3) for regular-singular differential equations and convergence and analytic continuation of products and iterates of intertwining operators, Huang~\cite{Huang2008Verlinde} for the Verlinde fusion formula, and Huang~\cite{Huang2008Rigidity} (Section~4, Theorems~4.5 and~4.6) for rigidity and modularity of the vertex tensor category (in particular, the evaluation--coevaluation triangle identities).

\emph{Local realization (standing hypothesis for Theorems~\ref{thm:energy-domains}--\ref{thm:cylinder}).} The ADE classification of Cappelli, Itzykson, and Zuber~\cite{CIZ1987} specifies the modular-invariant multiplicity matrix. Within the genus-zero framework of Huang and Kong~\cite{HuangKong2007} (Section~2), Theorems~\ref{thm:energy-domains}--\ref{thm:cylinder} assume a chosen unital associative local multiplication with opposite left and right braidings, together with a compatible unitary real structure, positive-definite radial adjoints, and sphere reflection positivity. Because the multiplicity matrix alone does not automatically determine these full field algebra structures, they are retained explicitly as standing hypotheses for the minimal-model cylinder theorems. In diagonal Ising ($c=1/2$), the weights are $0,1/16,1/2$ with fusion $\sigma^2=\mathbf{1}+\varepsilon$, $\sigma\varepsilon=\sigma$, $\varepsilon^2=\mathbf{1}$, and unit-normalized two-point structure constant $C_{\sigma\sigma\varepsilon}=1/2$.

\emph{Coset branching and lattice fields.} For $k=m-2\ge 1$, we use the unitary diagonal coset construction of Goddard, Kent, and Olive~\cite{GKO1986} and the branching functions of Kac and Wakimoto~\cite{KacWakimoto1988}: for $0\le\ell\le k$ and $e\in\{0,1\}$,
\[
 U_\ell^k\otimes U_e^1
 =\bigoplus_{\substack{0\le j\le k+1\\ \ell+e+j\text{ even}}}
 V^{(m)}_{\ell+1,j+1}\otimes U_j^{k+1},
\]
where $U_j^k$ is the integrable $SU(2)_k$ module of spin $j/2$ and Sugawara lowest weight $j(j+2)/(4(k+2))$, and diagonal plus coset energies sum to the product energy. Affine Weyl symmetry and the Verlinde sine matrix (entries $\propto\sin((j+1)t_p)$, $t_p=(p+1)\pi/(k+2)$, acted on by fundamental eigenvalue $2\cos t_p$) yield the truncated two-neighbor fusion rule. For the level-one doublet in Section~\ref{subsec:coset-branching} and the doubled-Ising bosonization in Section~\ref{sec:doubling}, we use the Heisenberg Fock representation and normal-ordered lattice vertex operators of Frenkel, Lepowsky, and Meurman~\cite[Ch.~8]{FLM1988} (including the standard non-chiral $(1,1)$ Lorentzian lattice extension of the oscillator and cocycle formalism in Section~\ref{sec:doubling}).

\paragraph{B. Planar Ising probabilistic inputs for Theorem~\ref{thm:planar}.}
\emph{Fields and normalization.} We use the critical and near-critical magnetization scaling-limit theorems of Camia, Garban, and Newman~\cite{CGN2015,CGN2016}. On the square lattice of mesh $d$ (denoted $a$ in Section~\ref{sec:thm5-part1}), write
\[
 X_d(x)=c_{\mathrm{lat}}d^{-1/8}s_x,\qquad
 \sigma_d=d^2\sum_x X_d(x)\delta_x=c_{\mathrm{lat}}d^{15/8}\sum_x s_x\delta_x,
\]
choosing $c_{\mathrm{lat}}>0$ so the critical continuum two-point coefficient equals $1$, with magnetic exponent per site $h_{\mathrm{mag}}c_{\mathrm{lat}}d^{15/8}s_x$. We use lattice reflection positivity and the exponential decay bound of Camia, Jiang, and Newman~\cite{CJN2020}, whose lattice estimate and continuum limit yield the large-distance truncated two-point bound $C_{h_{\mathrm{mag}}}|x-y|^{-1/4}e^{-m_{h_{\mathrm{mag}}}|x-y|}$ ($m_{h_{\mathrm{mag}}}>0$) for $h_{\mathrm{mag}}>0$, with spin flip covering $h_{\mathrm{mag}}<0$.

\emph{Correlation inequalities and crossings.} We use the FKG positive-association inequality~\cite{FKG1971}, the GHS concavity inequality~\cite{GHS1970} for nonnegative external fields, the Edwards--Sokal random-cluster coupling~\cite{EdwardsSokal1988}, and the uniform critical FK-Ising rectangle-crossing theorem~\cite[Theorem~1]{DCHN2011} and one-arm comparison of Duminil-Copin, Hongler, and Nolin~\cite{DCHN2011}. Gluing crossings bounds dual circuit probabilities below uniformly across boundary conditions at fixed aspect ratio, and bulk one-arm probabilities to radius $r\ge d$ are comparable to $(d/r)^{1/8}$ (bounded above by the central wired/plus disk magnetization and below by conditioning on an outermost open circuit in the annulus $\{r\le |x|\le 2r\}$ and applying domain monotonicity).

\emph{Separated points and boundary removal.} We use the bounded-domain plus-boundary critical spin correlation theorem of Chelkak, Hongler, and Izyurov~\cite[Section~1]{CHI2015}. For distinct $z_1,\dots,z_{2n}\in\mathbb{C}$ with $x_i\to z_i$,
\[
 \lim_{d\downarrow 0}\mathbb{E}_{0,\mathbb{C}}\prod_{i=1}^{2n}X_d(x_i)
 =\left(2^{-n}\sum_{\substack{\mu_i=\pm 1\\ \sum_i\mu_i=0}}
 \prod_{i<j}|z_i-z_j|^{\mu_i\mu_j/2}\right)^{1/2},
\]
with odd moments vanishing by spin flip and $n=1$ giving $|z_1-z_2|^{-1/4}$. Indeed, placing the marks in $B(0,r/2)$ with plus boundary at radius $R>4r$, the square of the continuum disk formula carries prefactor $2^{-n}$, conformal-radius factors $[R(1-|z_i|^2/R^2)]^{-1/4}$, and pair factors $|R(z_i-z_j)/(R^2-z_i\bar z_j)|^{\mu_i\mu_j/2}$, so the total power of $R$ in each summand is $-(\sum_i\mu_i)^2/4$, leaving precisely the neutral signs as $R\to\infty$. Uniformly in $d$ after spin rescaling, exploring inward from $\partial B(0,R)$ toward $B(0,r)$ couples the wired disk monotonically with the full-plane conditional law; stopping at the outermost closed dual circuit in the wired configuration couples both interiors identically, so failure across disjoint fixed-ratio annuli has probability at most $C(r/R)^\delta$ ($\delta>0$) without revealing edges inside $B(0,r)$. On failure, nonvanishing conditional spin expectation requires an arm out of disjoint fixed-radius balls $B(z_i,a)\subset B(0,r)$; successive conditioning and the wired one-arm bound give $C(d/a)^{2n/8}$, canceling the rescaling $d^{-2n/8}$ and leaving gap at most $C_{a,n}(r/R)^\delta$, which vanishes upon sending $d\downarrow 0$ and then $R\to\infty$.

\emph{Removal of diagonals.} Disjoint one-arm events give $\mathbb{E}_0[s_x s_y]\le C(d/(|x-y|\vee d))^{1/4}$, and Aizenman's zero-field random-current switching argument~\cite{Aizenman1982} yields
\[
 0\le\mathbb{E}_0\prod_{i=1}^{2n}X_d(x_i)
 \le C^n\sum_{\mathcal{M}}\prod_{\{i,j\}\in\mathcal{M}}(|x_i-x_j|\vee d)^{-1/4}
\]
over pairings $\mathcal{M}$ (first pairing repeated sites via $s_x^2=1$). Extending lattice kernels over cells of side $d$ satisfies $|z_i-z_j|\le (1+\sqrt{2})(|x_i-x_j|\vee d)$, dominating each pairing by an integrable kernel $\prod_{\{i,j\}\in\mathcal{M}}|z_i-z_j|^{-1/4}$. Hence coincidence neighborhoods contribute uniformly vanishing integrals, establishing convergence and uniform integrability of smeared critical spin moments (while composite insertions are constructed separately in Sections~\ref{sec:thm5-part1}--\ref{sec:thm5-part2}).

\paragraph{C. Operator theory, reconstruction, and scalar identities.}
\emph{Forms and analytic projections.} We use Kato~\cite[Ch.~VI, Thm.~2.1 and Ch.~VII, \S 4]{Kato1976} for closed semibounded forms and holomorphic families of forms with fixed domain, and Reed--Simon~\cite[Thms.~X.12 and~X.17]{ReedSimonII} for the Kato--Rellich and KLMN theorems. The positive Laplace--Stieltjes case of Karamata's Tauberian theorem used for~\eqref{eq:1.6} is proved directly in Section~\ref{subsec:leading-term}.

\emph{Reflection positivity and self-adjointness.} We use the Osterwalder--Schrader reflection-positive quotient~\cite{OS1973,OS1975}, the symmetric local semigroup generator theorem of Klein and Landau~\cite{KleinLandau1981} for local Euclidean rotations, and the analytic and quasi-analytic vector criteria of Nelson~\cite{Nelson1959} and Nussbaum~\cite{Nussbaum1965} (also~\cite[Thms.~X.39--X.40]{ReedSimonII}).

\emph{Covariant extensions.} The remark on covariant self-adjoint extensions in Section~\ref{sec:lorentz} invokes von Neumann's deficiency parametrization~\cite{vonNeumann1930}, Mackey's transitive imprimitivity theorem~\cite{Mackey1949}, and Dixmier's direct-integral decomposability theorem~\cite[Ch.~II, \S\S 1--2]{Dixmier1969}.

\emph{Scalar identities.} Section~\ref{sec:sharpness} invokes Gauss's summation formula~\cite[Eq.~15.4.20]{DLMF15} for ${}_2F_1(a,b;c;1)$ with $\Re(c-a-b)>0$. Pringsheim's theorem for power series $\sum_{n\ge 0} a_n z^n$ ($a_n\ge 0$) follows immediately from expanding Taylor derivatives at a real $x<R$ near a finite analytic radius $R$ and interchanging nonnegative sums via the binomial theorem.

\section{Energy Bounds, Real-Time Locality, and Hamiltonian Domains}\label{sec:thm1}

\paragraph{Proof strategy.}
We first combine chiral fusion rigidity with the level-one lattice realization and the unitary Goddard--Kent--Olive coset branching to establish sharp energy-cutoff bounds $\|P_{\le N}\phi_\theta P_{\le N}\|=\Theta((1+N)^\Delta)$ for the scalar primaries $\Phi_{1,2}$ and $\Phi_{2,1}$ in every unitary ADE minimal model.
Genus-zero analytic continuation of four-point blocks then yields real-time spacelike commutativity and time-smeared regularity, enabling a maximum-principle and Cauchy-estimate analysis of heat-damped angular averages that produces the dyadic and weighted bounds~\eqref{eq:3.1}--\eqref{eq:3.2}.
Finally, pairing the KLMN and Kato--Rellich theorems with the exact short-time identity-channel asymptotic~\eqref{eq:3.3} determines the sharp Sobolev threshold~\eqref{eq:3.4} for $V_f u$, establishes the Hamiltonian domain transition across $\Delta=1/2$, and characterizes the regularity of the circular point-splitting boundary states.

\medskip
Theorem~\ref{thm:energy-domains} gives a symmetric bound with $\Delta/2$ powers on each side of the angular integral; for nonzero smearing and a nonzero form-domain vector, the image has strict Sobolev threshold $1/2-\Delta$.
We work in a unitary Virasoro minimal theory $\mathcal{M}(m,m+1)$, $m\ge 3$, with a unique vacuum and a local bosonic full field algebra. Thus
\begin{equation*}
  c = 1-\frac{6}{m(m+1)},\qquad
  h_{r,s} = \frac{((m+1)r-ms)^2-1}{4m(m+1)},\qquad
  (r,s)\sim (m-r,m+1-s)
\end{equation*}
for $1\le r<m$ and $1\le s\le m$. The nonzero scalar primary $\phi$ has type $(1,2)$ or $(2,1)$ on both sides, with $h=\bar h=\Delta/2$ and $0<\Delta<1$. We use a Hermitian field for the Hamiltonian and write $c_\phi>0$ for the identity coefficient in $|w|^{2\Delta}\phi^\dagger(w)\phi(0)$ at coincidence.

The inner product is conjugate-linear in its first slot and linear in its second. Put
\begin{equation*}
  H = L_0+\bar L_0,\quad
  J = L_0-\bar L_0,\quad
  A = 1+H,\quad
  P_{\le x} = \mathbf{1}_{\{H\le x\}},\quad
  \Pi_s = \mathbf{1}_{\{s\}}(J).
\end{equation*}
The completion of the finite-energy span $\mathcal{F}_{\mathrm{fin}}$ in $\|A^q u\|$ is $\mathcal{H}_q$, with $\mathscr{H}_{\mathrm{CFT}}=\mathcal{H}=\mathcal{H}_0$. Under the Hilbert pairing, $\mathcal{H}_{-q}$ is the anti-dual of $\mathcal{H}_q$. On the unit circle we set
\begin{equation*}
  \phi_\theta = e^{i\theta J}\phi_0 e^{-i\theta J},\qquad
  V_f = \int_{-\pi}^{\pi} f(\theta)\phi_\theta\,d\theta,\qquad
  V = V_1,
\end{equation*}
where $\phi_0$ is the field at the plane point $1$. We start with matrix elements on $\mathcal{F}_{\mathrm{fin}}$; angular norms use Lebesgue measure $d\theta$.

\subsection{The Vacuum Coefficient and Compression}\label{subsec:vac-compression}

We use the genus-zero convergence and rigidity results recalled in Section~\ref{sec:prelim}~\cite{Wang1993,Huang2005,Huang2008Rigidity} for the Virasoro and affine theories. Products between finite-energy states converge in radial order and reexpand in the collision channel in convergent powers with exponents determined by the intermediate weights. The chiral tensor category is rigid and semisimple, with simple vacuum $\mathbf{1}$.

Let $I:B\otimes X\to Y$ be a nonzero fusion morphism between simples, and let $v$ be a nonzero lowest-energy vector of $B$, of weight $h_B$. Tensor products here denote fusion. Let $p_B:B^\vee\otimes B\to\mathbf{1}$ be the vacuum-channel OPE pairing fixed by positive two-point normalization, so that $\mathcal{Y}_{p_B}(v^\dagger,z)v=z^{-2h_B}(\|v\|^2|0\rangle+O(z))$. By semisimplicity and nondegeneracy of the vacuum summand in $B^\vee\otimes B$, any rigidity coevaluation $\operatorname{coev}_B:\mathbf{1}\to B^\vee\otimes B$ satisfies $p_B\circ\operatorname{coev}_B\ne 0$; rescaling $\operatorname{coev}_B$ and reciprocally rescaling the left rigidity evaluation $\operatorname{ev}_B^L:B\otimes B^\vee\to\mathbf{1}$ preserves both triangle identities of Section~\ref{sec:prelim}~\cite{Huang2008Rigidity} and fixes the normalization $p_B\circ\operatorname{coev}_B=1_{\mathbf{1}}$. For $K:B^\vee\otimes Y\to X$ the vacuum coefficient in positive two-point normalization is then
\begin{equation*}
  D(K,I)1_X = K(1_{B^\vee}\otimes I)(\operatorname{coev}_B\otimes 1_X),
  \qquad \operatorname{coev}_B:\mathbf{1}\to B^\vee\otimes B.
\end{equation*}
Associativity isomorphisms are understood. Rigidity identifies $I$ with the map $(1_{B^\vee}\otimes I)(\operatorname{coev}_B\otimes 1_X)$ into $B^\vee\otimes Y$ before composition with $K$, with inverse given by $\operatorname{ev}_B^L$ (whereas $p_B$ is the positive two-point pairing). In a simple decomposition of $B^\vee\otimes Y$, composition pairs the column of copies of $X$ with its full row dual. Thus $D$ is nondegenerate. Radial adjunction $I\mapsto I^\sharp$ is an antilinear bijection onto the space of $K$'s. Because $p_B\circ\operatorname{coev}_B=1_{\mathbf{1}}$ isolates the coefficient of $p_B\otimes 1_X$ in the vacuum collision channel of $K(1_{B^\vee}\otimes I)$, for finite-energy $u\in X$ vacuum fusion gives
\begin{equation*}
  \lim_{t\downarrow 0} t^{2h_B}\|e^{-tL_0/2}I(v,1)u\|^2
  = D(I^\sharp,I)\|v\|^2\|u\|^2.
\end{equation*}
The radial separation is $1-e^{-t}\sim t$, external dilation factors tend to one, and every other weight or positive descendant level contributes a positive extra power. The limit is nonnegative for every intertwiner. Polarization gives a positive semidefinite Hermitian pairing, whose null vectors lie in its radical by Cauchy--Schwarz. Hence $D(I^\sharp,I)>0$.

Write $M_{I(v)}(N)$ for the norm with incoming and outgoing chiral energies cut at $N$. Fix unit $u$ as above and denote the squared norm by $S(t)=\sum_E a_E e^{-tE}$, $a_E\ge 0$. If $S(t)\sim C t^{-2h_B}$, choose $B_0>1$ with $2^{2h_B+1}e^{-B_0/2}<1/4$. For large $x$,
\begin{equation*}
  \sum_{E>B_0 x} a_E e^{-E/x}
  \le e^{-B_0/2}S(1/(2x))
  \le \frac{C x^{2h_B}}{4},\qquad
  S(1/x)\ge \frac{C x^{2h_B}}{2}.
\end{equation*}
Taking $x=N/B_0$ and including $u$ in the input proves $M_{I(v)}(N)\ge c' N^{h_B}$. If an orthogonal branching compression of a field bounded by $C(1+N)^p$ equals $\gamma I_1\otimes I_2$, $\gamma\ne 0$, the rectangular cutoffs at $N,N$ lie in the total cutoff at $2N$. Multiplicativity of the tensor norm yields
\begin{equation*}
  |\gamma| M_{I_1}(N)M_{I_2}(N)\le C(1+2N)^p,\qquad
  M_{I_1}(N)\le C'(1+N)^{p-h_2}.
\end{equation*}
Bounded cutoff intervals are covered by finite dimensionality.

\subsection{Fundamental Fields and Coset Branching}\label{subsec:coset-branching}

In the level-one $SU(2)$ lattice realization~\cite{FLM1988} the charge lattices are $\sqrt{2}\,\mathbb{Z}+e/\sqrt{2}$, $e=0,1$. A fundamental component shifts momentum by $\alpha=\pm 1/\sqrt{2}$. The zero-mode factor at $1$ maps $|p\rangle$ to $\epsilon(\alpha,p)|p+\alpha\rangle$, with $|\epsilon(\alpha,p)|=1$, preserving orthogonality. With $[a_n,a_{-l}]=n\delta_{nl}$, positive $n,l$, put $B=\alpha\sum_{n=1}^{\lfloor N\rfloor}a_{-n}/n$. In the normally ordered exponential, annihilators above $N$ kill the input and creators above $N$ miss the output. Since $[B,-B^*]=\alpha^2\sum_{n\le N}1/n$, normal ordering the finite-mode Weyl operator gives
\begin{equation*}
  e^B e^{-B^*}
  = \exp\!\left(\frac{\alpha^2}{2}\sum_{n\le N}\frac{1}{n}\right) e^{B-B^*}
\end{equation*}
on oscillator polynomial matrix elements. Unitarity of the last factor gives $M_{\psi_\pm}(N)\le C(1+N)^{1/4}$.

Use the unitary Goddard--Kent--Olive branching~\cite{GKO1986} and the diagonal branching functions~\cite{KacWakimoto1988} recalled in Section~\ref{sec:prelim}. With $U_l^{(q)}$ the level-$q$ module of horizontal spin $l/2$ and $B_{r,s}$ a minimal module, it reads
\begin{equation*}
  U_l^{(m-2)}\otimes U_e^{(1)}
  = \bigoplus_{\substack{0\le j\le m-1\\ l+e+j\ \mathrm{even}}}
    B_{l+1,j+1}\otimes U_j^{(m-1)}.
\end{equation*}
The two energy sums agree. The doublet $1\otimes\psi$ applied to the vacuum has diagonal $\mathfrak{su}(2)$ twice-spin (Dynkin label) $j=1$ (Sugawara conformal weight $3/[4(m+1)]$) and coset weight $1/4-3/[4(m+1)]=h_{1,2}$. It lies at grade zero, so positive diagonal and coset modes annihilate it. The fundamental fusion rules~\cite{Wang1993,Huang2008Verlinde} change $j$ by one and keep $l$ fixed, with multiplicity one. Restriction to a pair of summands satisfies both commuting intertwining identities. The one-dimensional spaces therefore give a scalar times $I_{1,2}\otimes\psi^{(m-1)}$ on each arrow.

Fix $0\le l\le m-2$ and include $e=0,1$. There is one vertex for each $j=0,\ldots,m-1$. Adjunction interchanges the two orientations of each edge, and horizontal rotations relate the two components. A missing edge would make the projection onto one side of the cut commute with all doublet modes and diagonal currents. It would commute with every product coefficient of the doublets. In the lattice realization~\cite{FLM1988} the opposite-charge product has first correction $\alpha a_{-1}\mathbf{1}$ after its leading power, while the equal-charge products have leading states of charges $\pm\sqrt{2}$, each with a nonzero cocycle factor. These give the three level-one currents up to nonzero sector factors, which commute with the projection since it preserves $e$. Subtracting them from the diagonal currents recovers the first factor. Irreducibility for the two current algebras makes the projection scalar on each $e$ sector. The nonzero charge translations connecting them force equal scalars, a contradiction. Thus every edge occurs. Section~\ref{subsec:vac-compression} in both directions gives exponents $h_{1,2}$ and $3/[4(m+1)]$. Varying $m\ge 3$ covers all levels $q=m-1\ge 2$, and level one was proved directly.

For $m\ge 4$ fix $l'=l\pm 1$ in range and $e'=1-e$. Couple the two fundamental intertwiners on these arrows to the unit horizontal singlet
\begin{equation*}
  B_{\mathrm{sing}}
  = \frac{1}{\sqrt{2}}\bigl(\psi^{(m-2)}_+\otimes\psi^{(1)}_-
    - \psi^{(m-2)}_-\otimes\psi^{(1)}_+\bigr)
\end{equation*}
in compatible doublet bases. The affine primary commutator with a diagonal current mode is the horizontal action times a power of the insertion coordinate, hence vanishes. The singlet preserves $j$ and acts as the identity on the diagonal module times a coset intertwiner. Its grade-zero state in the doublet product belongs to $B_{2,1}\otimes U_0^{(m-1)}$, of weight $3/(4m)+1/4=h_{2,1}$. For every nonzero finite-energy vector $u$ in any input branch,
\begin{equation*}
  \lim_{t\downarrow 0} t^{2h_{2,1}}
  \|e^{-tL_0^{\mathrm{tot}}/2}B_{\mathrm{sing}}(1)u\|^2
  = D_{m-2}D_1\|u\|^2 > 0.
\end{equation*}
Indeed, expand $u$ in finite tensors and apply the polarized vacuum formula in each factor. The component Gram matrices are identities times the positive evaluations $D_q$, so cross terms vanish in the limit. Every allowed branch survives. Rectangular upper cutoffs in the two original factors give exponent $h_{2,1}$, which passes to each coset arrow by fixing a diagonal ground vector and adding its fixed energy to the cutoff.

\subsection{The Physical Spectrum and Multiplicities}\label{subsec:phys-spectrum}

In the ADE classification~\cite{CIZ1987} let $G,G'$ have Coxeter numbers $m,m+1$, respectively. One diagram is of type $A$. A diagonal sector occurs precisely for a pair of exponents of the respective diagrams, modulo field identification. The $A_{p-1}$ exponents are $1,\ldots,p-1$. For $D_l$, $l\ge 4$, they are $1,3,\ldots,2l-3$ and $l-1$. For $E_6,E_7,E_8$ they are respectively
\begin{equation*}
  (1,4,5,7,8,11),\quad
  (1,5,7,9,11,13,17),\quad
  (1,7,11,13,17,19,23,29).
\end{equation*}
These lists are invariant under reflection about half the Coxeter number. This gives the following occurrence table, with $D_3=A_3$:
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lcc}
  \hline
  Diagrams & $\Phi_{1,2}$ & $\Phi_{2,1}$ \\
  \hline
  $A,A$ & yes & yes \\
  $D,A$ or $E,A$ & yes & no \\
  $A,D$ or $A,E$ & no & yes \\
  \hline
\end{tabular}
\end{center}
Each ``yes'' has multiplicity one. The dimensions are $(m-2)/(2(m+1))$ and $(m+3)/(2m)$, respectively (see Table~\ref{tab:models} for the four distinguished realizations). The second field at $m=3$ is outside the strict range of Theorem~\ref{thm:energy-domains}.

In the ADE invariant the moving label, on the $A$ diagram of the perturbing field, can be taken equal on the left and right of each physical sector. The spectator labels form an allowed pair on the other diagram. Fix a sector $X\otimes\bar X'$ and a vector $v\ne 0$ in its multiplicity space. The chiral fusion rule gives the two neighboring moving labels in range, with one neighbor at an end. Only matching moves can contribute to the physical product. Indeed, the difference of the two possible output weights is $ms/(m+1)-r$ for the $s$ move and $(m+1)r/m-s$ for the $r$ move. These numbers are nonintegral. Equal moves change left and right weights by amounts differing by an integer, so opposite moves would violate integral spin.

Consider the return matrix element with $\phi^\dagger,\phi$ between ground states of this sector with multiplicity vector $v$. In the channel acting on the ket first, the row for move $i$ vanishes if the corresponding physical coefficient matrix $C_i$ kills $v$. Change the right chiral basis to the collision channel and extract its vacuum coefficient. The left collision channel must then also be the vacuum. Indeed, the only other possible weights are $h_{1,3}=(m-1)/(m+1)$ or $h_{3,1}=(m+2)/m$, both nonintegral. The resulting left block is the vacuum block times $c_\phi\|v\|^2$ in unit ground-state normalization. Its expansion has a nonzero entry at every move. To see this, bend the dual insertion by rigidity~\cite{Huang2008Rigidity}. The vacuum pairing becomes the identity on $B\otimes X$, with $B$ the inserting simple object. In the decomposition into neighboring simples this identity is the sum of all their nonzero projections. The fusion paths are precisely those projections up to nonzero normalizations. Changing the right basis cannot restore a zero left row. Hence $C_i v\ne 0$ for every allowed move. Applying the same proof to the returning adjoint arrow proves injectivity of $C_i^*$ as well. This proves full rank, including repeated spectator exponents.

The full field is a finite sum of these matrices times chiral tensor products. The rectangular cutoff at $N,N$ contains the total cutoff at $N$, giving the upper bound by Section~\ref{subsec:coset-branching}. Conversely, isolate one nonzero matrix entry between fixed sectors and use rectangular cutoffs at $N/2,N/2$ and both lower bounds of Section~\ref{subsec:vac-compression}. Rotation preserves the cutoff. Uniformly in $\theta$, as $N\to\infty$,
\begin{equation*}
  \|P_{\le N}\phi_\theta P_{\le N}\| = \Theta\bigl((1+N)^\Delta\bigr).
\end{equation*}

\subsection{Spacelike Commutation from Genus Zero}\label{subsec:locality}

Use $e^{wH}\phi_\theta e^{-wH}$ at Euclidean time $w$, writing $\phi(t,\theta)$ for its real-time value at $w=it$. For finite-energy $u,v$, let $d>0$ be the shorter angular distance and put
\begin{align*}
  F_+(z) &= \langle v,\phi_\theta^\dagger e^{-zH}\phi_{\theta'}u\rangle,
    && \Re z > 0,\\
  F_-(z) &= \langle v,e^{-zH}\phi_{\theta'} e^{zH}\phi_\theta^\dagger e^{-zH}u\rangle,
    && \Re z < 0.
\end{align*}
The outer exponentials are evaluated on finite-energy states. In both expressions the common external factor on the ket is $e^{-zH}$ after writing the insertion at $-z$. The chiral coordinate ratios are $e^{-z\pm i(\theta'-\theta)}$. The only finite collision points are $z=i(2\pi l\pm(\theta'-\theta))$, $l\in\mathbb{Z}$.

In the collision basis a half-turn acts by
\begin{equation*}
  e^{i\pi(h_p-2h)}e^{-i\pi(\bar h_q-2h)}
  = e^{i\pi(h_p-\bar h_q)}
\end{equation*}
for one orientation, and by its inverse for the other. The antiholomorphic path is oppositely oriented. Each side fuses to the vacuum or the single nonintegral weight in Section~\ref{subsec:phys-spectrum}. Integral spin forces matching channels, so the product is exactly one. The braid acts on the entire intertwiner block. In a power series the additional signs $(-1)^{l+\bar l}$ at descendant levels are precisely the change of the relative coordinate under exchange. Thus the genus-zero Euclidean permutation identity~\cite{HuangKong2007} identifies the two radial expansions at separated angles, with no residual phase. Equivalently, continue through $z=0$ along real $z$, where the two plane coordinates are conjugate and the full field product is real analytic. Its unique complex germ in $z$ gives both orders. Genus-zero continuation of the blocks away from collision~\cite{Huang2005} and simple connectivity then glue the functions throughout $|\Im z|<d$. Virasoro Ward identities express external descendants by derivatives with rational coefficients regular off collision.

The point bound ensures distributional boundary values. Indeed, the total absolute spectral coefficients through energy $N$ are polynomially bounded by Cauchy--Schwarz on the intermediate projection, so pairing with a smooth compactly supported time function converges by Fourier decay. Taking the common boundary value and removing the external phase on each ket energy gives
\begin{equation*}
  [\phi^\dagger(0,\theta),\phi(-\tau,\theta')] = 0
  \qquad (|\tau|<d)
\end{equation*}
as a real-time distribution on finite-energy matrix elements. Time translation gives the corresponding assertion at any pair of times.

For the operator domain set $E_j=\mathbf{1}_{[j,j+1)}(H)$, $j\ge 0$. Each energy is a sum of two minimal weights and a nonnegative integer. The finite list of weight pairs thus bounds the number of distinct energies in each interval, independently of multiplicities. For $f\in C_c^\infty(\mathbb{R})$ put $\phi(f,\theta)=\int f(t)\phi(t,\theta)\,dt$. Split each interval into its distinct energy projections. On a pair of energies $p,q$, smearing multiplies the point matrix by $\int f(t)e^{it(p-q)}\,dt$. The point estimate and Fourier decay give, uniformly in $\theta$,
\begin{equation*}
  \|E_j\phi(f,\theta)E_l\|\le C_N(1+j+l)^\Delta(1+|j-l|)^{-N}.
\end{equation*}
For $r\ge 0$, multiplication by the output weight $(1+j)^r$ and input weight $(1+l)^{-r-\Delta}$ bounds the result by $C_{N,r}(1+|j-l|)^{r+\Delta-N}$, since $1+j+l\le 2(1+l)(1+|j-l|)$. Choose $N>r+\Delta+2$. The row and column sums are uniformly bounded, and $A\asymp 1+j$ on $E_j$. The Schur test on the sequence of block norms yields continuity $\phi(f,\theta):\mathcal{H}_{r+\Delta}\to\mathcal{H}_r$ uniformly in $\theta$. Hence every such smearing preserves $\bigcap_{n\ge 0}\mathcal{H}_n$, on which the products of successive smearings are defined.

Alternatively, equality of distributional traces suffices for gluing. On a smaller rectangle meeting the imaginary axis the two functions grow at most as $C|\Re z|^{-2\Delta}$, by the spectral estimate below. Choose third primitives separately on the half rectangles. Integrating horizontally from fixed interior vertical lines gives continuous traces of the primitives, since the integral remainder has kernel bounded by $C x^2$ at distance $x$ from the axis and $x^{2-2\Delta}$ is integrable. The initial values and first two derivatives on the interior lines are continuous in height. The third distributional derivative in height of the trace difference is $i^3$ times the jump, hence zero. The difference is a polynomial of degree at most two in height. Subtract its holomorphic extension in $-iz$ on one side. The primitives now join continuously, and splitting any triangle at the axis cancels the common edge integrals by continuity. Morera's theorem gives holomorphy. Three derivatives restore both functions.

\subsection{Angular Averaging and the Endpoint Estimate}\label{subsec:angular-averaging}

Take unit $u=v=P_{\le M}u$, $M\ge 1$. For $x=\Re z>0$ the point bound controls the squared norm of $e^{-xH/2}\phi_\theta u$ by
\begin{equation*}
  C M^{2\Delta} + C\sum_{l\ge 0}(2^l M)^{2\Delta}e^{-x 2^l M}
  \le C\bigl(M^{2\Delta}+x^{-2\Delta}\bigr).
\end{equation*}
Below $1/x$ the geometric sum is controlled by its largest term, and above it the scaled terms decay exponentially. Cauchy--Schwarz gives this bound for $|F_+(z)|$. On the left replace $x$ by $|x|$ and multiply by $e^{2M|x|}$ for the outer vectors, using the adjoint point bound.

Take $r=\tfrac{1}{2}\min(d,M^{-1})$. On $|z|=r$ the multiplier $W(z)=(1+z^2/r^2)^2$ has modulus $4|\Re z|^2/r^2$. Hence $|WF|\le C r^{-2\Delta}$ there, including the two zeros by continuity, since $2\Delta<2$. The maximum principle and $|W|\ge 9/16$ on $|z|\le r/2$ bound $F$ there. For $0<t\le r/4$ use Cauchy's formula on a circle of radius $r/4$ about $t$. For $t>r/4$ use radius $t/2$ in the right half-plane. In the latter case either $d\le 8t$ or $M^{-1}\le 8t$. In the former $t+d$ is comparable to $d$. Thus for $n=0,1$,
\begin{equation*}
  |\partial_t^n F_+(t)|\le C_n\bigl(M^{2\Delta+n}+(t+d)^{-2\Delta-n}\bigr).
\end{equation*}
At $d=0$ the right half-plane argument alone suffices.

Let $f\in L^\infty$, $Y=V_f u$, and $S_{u,f}(t)=\|e^{-tH/2}Y\|^2$. The double angular integral of $F_+$ against $\overline{f(\theta)}f(\theta')$ equals $S_{u,f}$, by absolute convergence after heat damping. With $N\ge M$ and $t=1/N$, the low projection costs at most $e^{1/2}$ in norm. Integrating $(t+d)^{-2\Delta}$ from $0$ to $\pi$ therefore gives
\begin{equation*}
  \|P_{\le N}V_f P_{\le M}\|
  \le C\|f\|_\infty
  \begin{cases}
    M^\Delta, & \Delta<1/2,\\
    M^{1/2}+\sqrt{\log(2N)}, & \Delta=1/2,\\
    M^\Delta+N^{\Delta-1/2}, & \Delta>1/2.
  \end{cases}
\end{equation*}
Integrating the derivative instead gives
\begin{equation*}
  -S'_{u,f}(t)
  = \|H^{1/2}e^{-tH/2}Y\|^2
  \le C\|f\|_\infty^2\bigl(M^{2\Delta+1}+t^{-2\Delta}\bigr).
\end{equation*}
Set $D_j=\mathbf{1}_{[2^j,2^{j+1})}(A)$, $j\ge 0$, and now take $N=2^j\ge M=2^k$. The input lies below $2M$, and $H e^{-H/N}\ge c_0 N$ on $D_j$ for $j\ge 1$. Taking square roots, and using the point bound for $j=0$, yields
\begin{equation}\label{eq:3.1}
  \|D_j V_f D_k\|
  \le C\|f\|_\infty\bigl(N^{-1/2}M^{\Delta+1/2}+N^{\Delta-1/2}\bigr).
\end{equation}
The reverse estimate follows by adjunction. Write $\beta=\Delta-1/2$. After multiplying by $N^{-b}M^{-a}$ the terms become
\begin{equation*}
  (M/N)^{b+1/2}M^{\Delta-a-b},\qquad
  (M/N)^{b-\beta}M^{\beta-a-b}.
\end{equation*}
For $a+b\ge\Delta$ and $a,b>\beta$ both decay geometrically in $j-k$. On the other triangle interchange $a,b$. Uniform summability of rows and columns and the Schur test on the sequence of shell norms prove
\begin{equation}\label{eq:3.2}
  \|A^{-b}V_f A^{-a}\|\le C_{a,b}\|f\|_\infty,\qquad
  a+b\ge\Delta,\quad a,b>\Delta-1/2.
\end{equation}
This includes $a=b=\Delta/2$ throughout the range and $a=\Delta$, $b=0$ when $\Delta<1/2$.

\subsection{Form Domain, Operator Domain, and Boundary States}\label{subsec:domains}

Let $\kappa=2\pi/R>0$, $\lambda\in\mathbb{R}$, and $f\in L^\infty(S^1)$ be real. In the Hamiltonian statements of this section we allow the replacement $V\mapsto V_f$, recovering $V=V_1$ at $f=1$. The physical normalization is
\begin{equation*}
  H_R = \kappa(H-c/12+\lambda V_f) = \kappa H_\lambda.
\end{equation*}
By~\eqref{eq:3.2}, $|V_f[u]|\le C\langle u,A^\Delta u\rangle$. Since $x^\Delta\le\epsilon x+C_\epsilon$ on $[1,\infty)$ for every $\epsilon>0$, the perturbation is infinitesimally form bounded. The KLMN theorem~\cite{ReedSimonII} gives a closed semibounded form on $\mathcal{H}_{1/2}$ and a unique associated self-adjoint operator. Its resolvent is compact because the form norm after a suitable shift is equivalent to $\|A^{1/2}u\|$ and $A^{-1/2}$ is compact. If $\Delta<1/2$,~\eqref{eq:3.2} also gives $\|V_f u\|\le C\|A^\Delta u\|$. Spectral calculus gives relative operator bound zero by the same scalar inequality. Kato--Rellich~\cite{Kato1976,ReedSimonII} gives self-adjointness on $D(H)$. This operator is contained in the form operator by testing against the dense form core $\mathcal{F}_{\mathrm{fin}}$, hence they coincide and $D(H_R)=D(H)$.

Indeed, the relative bound less than one makes the graph norms equivalent, so $\mathcal{F}_{\mathrm{fin}}$ remains an operator core in this range. For every $0<\Delta<1$,~\eqref{eq:3.2} gives $V_f:\mathcal{H}_{1/2}\to\mathcal{H}_{-1/2}$. The form representation theorem~\cite{Kato1976} puts $u\in\mathcal{H}_{1/2}$ in the operator domain precisely when its form functional is represented by a Hilbert vector. Testing first against $\mathcal{F}_{\mathrm{fin}}$ and then using form continuity gives exactly~\eqref{eq:1.3}. The norm and collision estimates below allow complex $f$.

We next prove that, for $0\ne u\in\mathcal{H}_{1/2}$ and $0\ne f\in L^\infty$,
\begin{equation}\label{eq:3.3}
\begin{aligned}
  -S'_{u,f}(t) &\sim c_\phi K_\Delta\|u\|^2\|f\|_2^2\, t^{-2\Delta},\\
  K_\Delta &= 2\Delta\int_{\mathbb{R}}(1+y^2)^{-\Delta-1}\,dy
    = \frac{2\sqrt{\pi}\,\Gamma(\Delta+1/2)}{\Gamma(\Delta)},
\end{aligned}
\end{equation}
which establishes~\eqref{eq:1.1} (the cases $u=0$ or $f=0$ being trivial). The substitution $x=y^2$ on the positive half-line gives the beta integral for $K_\Delta$. First take $u$ of finite energy. At separation $\delta=\theta'-\theta$ the identity term is
\begin{equation*}
  c_\phi\bigl[2(\cosh t-\cos\delta)\bigr]^{-\Delta}\langle u,e^{-tH}u\rangle.
\end{equation*}
This is the plane singularity transformed by the exponential map with both primary factors. The remaining terms have a positive extra power of $\rho=(t^2+\delta^2)^{1/2}$ by the collision expansion. More explicitly, the factors $1-e^{-t\pm i\delta}$ have moduli comparable to $\rho$. Removing the leading power, all nonconstant terms have total degree at least some $\epsilon>0$. Absolute convergence on a larger collision disc bounds their differentiated sum by $O(\rho^{\epsilon-1})$, since shrinking the disc absorbs the level factors. External finite-energy matrix elements and their derivatives are uniformly bounded in the common angle. Thus, differentiating at fixed $\delta$ and then setting $\delta=ty$,
\begin{equation*}
  t^{2\Delta+1}(-\partial_t F_+)(t;\theta,\theta+ty)
  \longrightarrow 2\Delta c_\phi\|u\|^2(1+y^2)^{-\Delta-1}.
\end{equation*}
Integrate over $|y|\le\pi/t$ and $\theta$. The constant term in the derivative bound of Section~\ref{subsec:angular-averaging} contributes $O_u(t^{2\Delta})$, and the other scaled bound is $C_u(1+|y|)^{-2\Delta-1}$. Translation is continuous in $L^2$, so the integrated angular factor tends to $\|f\|_2^2$ for fixed $y$. Dominated convergence, first on bounded intervals and then on their tails, proves~\eqref{eq:3.3}.

For extension to the form domain use~\eqref{eq:3.1} and Cauchy--Schwarz in the input index. At output scale $N$ the sum of squared block bounds after input weighting by $M^{-1/2}$, apart from $C\|f\|_\infty^2$, is at most
\begin{equation*}
  \sum_{M\le N}\bigl(N^{-1}M^{2\Delta}+N^{2\beta}M^{-1}\bigr)
  + \sum_{M>N}\bigl(M^{-2}N^{2\Delta+1}+M^{2\Delta-2}\bigr)
  \le C N^{2\beta}
\end{equation*}
over dyadic $M$. Hence $t^\Delta H^{1/2}e^{-tH/2}V_f$ is uniformly bounded from $\mathcal{H}_{1/2}$ to $\mathcal{H}$ for $0<t\le 1$, since $t^{2\Delta}\sum_N N^{2\Delta}e^{-tN}$ is bounded. Approximate $u$ in the form norm and apply the reverse triangle inequality to the scaled norms. This proves~\eqref{eq:3.3} without differentiating a limit of forms.

In particular, with $Y=V_f u$,
\begin{equation}\label{eq:3.4}
  Y\in\mathcal{H}_q\quad\Longleftrightarrow\quad q<1/2-\Delta,
\end{equation}
which gives~\eqref{eq:1.2}. Indeed, the shell estimate just proved is summable in squared weighted norm for $q<-\beta$. At equality, integrate $-S'_{u,f}(t)$ against $t^{2\Delta-1}$ from $0$ to $1$. The integral diverges logarithmically by~\eqref{eq:3.3}. The finitely many eigenvalues of $H$ in $(0,1)$ contribute a finite amount to this integral, while by positivity the contribution at each energy $E\ge 1$ is
\begin{equation*}
  E^{1-2\Delta}\|\mathbf{1}_{\{E\}}(H)Y\|^2
  \int_0^E x^{2\Delta-1}e^{-x}\,dx,
\end{equation*}
with the last factor bounded above and below by positive constants. This excludes equality and every larger exponent. Testing on a finite-energy vector and taking adjoints also shows why the two individual strict inequalities in~\eqref{eq:3.2} cannot be closed.

Return to real $f$ and real coupling. Suppose $1/2\le\Delta<1$. For $u\in D(H_R)$,~\eqref{eq:1.3} and~\eqref{eq:3.4} imply $Hu\in\mathcal{H}_q$ for every $q<1/2-\Delta$. Since $A=1+H$, this gives $u\in\mathcal{H}_{q+1}$ for all such $q$. On the other hand, $u\in D(H_R)\cap\mathcal{H}_{3/2-\Delta}$ implies
\begin{equation*}
  \lambda V_f u = \kappa^{-1}H_R u - (H-c/12)u \in \mathcal{H}_{1/2-\Delta}.
\end{equation*}
Here the Hilbert space embeds in the indicated nonpositive scale. For $\lambda f\ne 0$,~\eqref{eq:3.4} forces $u=0$, establishing~\eqref{eq:1.4}. The resulting domain phase diagram across $\Delta=1/2$---separating the Kato--Rellich regime $D(H_R)=D(H)$ for $\Delta<1/2$ from the strict Sobolev ceiling $q<3/2-\Delta$ with $D(H_R)\cap\mathcal{H}_{3/2-\Delta}=\{0\}$ for $1/2\le\Delta<1$---is illustrated in Figure~\ref{fig:domain-truncation}.

Finally, for a nonzero finite-energy state $w$ of spin $j$,
\begin{equation*}
  \Pi_s\phi_0 w = (2\pi)^{-1}V[j-s]w.
\end{equation*}
This follows by integrating the rotation law. The Fourier smearing here can be complex, as allowed in~\eqref{eq:3.4}. In circular point splitting let $T_{s+1}$ and $t_{s-1}$ denote the nonzero finite-energy input states of the indicated spins. With the lowest contact component normalized to $-L_{-1}t_{s-1}$, the states are
\begin{equation*}
  \eta_s = \Pi_s\phi_0 T_{s+1} + L_{-1}t_{s-1},\qquad
  \xi_s = \Pi_s\phi_0 t_{s-1}.
\end{equation*}
The contact term has finite energy and belongs to every scale. Thus each boundary state belongs to $\mathcal{H}_q$ exactly for $q<1/2-\Delta$, including the strict exclusion of the Hilbert space at $\Delta=1/2$. At this endpoint the assertions are conditional on the point-field bound, real-time locality, and the rational collision expansion used in~\eqref{eq:3.3}. In a unitary minimal model $h=1/4$ would require the square $((m+1)r-mu)^2=m(m+1)+1$ strictly between $m^2$ and $(m+1)^2$, so no scalar primary realizes the endpoint. This completes the proof of Theorem~\ref{thm:energy-domains}.

\section{Optimal Conformal Truncation and the Universal Energy Shift}\label{sec:thm2}

\paragraph{Proof strategy.}
Combining the symmetric form bound~\eqref{eq:3.2} for uniform coercivity with a smooth frequency window and the spacelike commutativity of Section~\ref{subsec:locality}, we derive the lossless single-band estimate~\eqref{eq:4.1} and the tail bound~\eqref{eq:4.2} on the form domain.
A Schur-complement factorization of the compressed resolvent then delivers the uniform block bounds~\eqref{eq:4.4}--\eqref{eq:4.5}, rules out finite-energy spectral pollution, and yields the variational eigenvalue rate~\eqref{eq:4.6} and spectral projection control.
Finally, Karamata's Tauberian theorem applied to the identity-channel asymptotic~\eqref{eq:3.3} identifies the exact scaling limit~\eqref{eq:4.8} of the low-energy resolvent block, proving the universal energy shift~\eqref{eq:4.7}, matching lower bounds for all four blocks, sharpness examples in the abstract class, and optimal heat-semigroup convergence.

\medskip
We prove Theorem~\ref{thm:truncation} in dimensionless energy units. Put
\begin{gather*}
  L = 1+\Lambda,\qquad
  P_L = \mathbf{1}_{\{A\le L\}} = P_{\le\Lambda},\qquad
  Q_L = 1-P_L,\\
  k = 1-\Delta,\qquad
  \beta = \Delta-1/2,\qquad
  b_* = k+1/2.
\end{gather*}
Use $P=P_L$, $Q=Q_L$ at fixed cutoff, with $P_t=\mathbf{1}_{\{A\le t\}}=0$ for $t<1$. Here $V=V_1$ and $\lambda$ is real. The truncated operator $H_{\lambda,L}$ is the restriction of the form to $P\mathcal{H}$, and $H_{R,\Lambda}=\kappa H_{\lambda,L}$. Functions of a truncated operator are extended by zero on $Q\mathcal{H}$. List eigenvalues $e_n, e_{n,L}$ in nondecreasing order with multiplicities, $n\ge 0$.

\subsection{Uniform Lower Bounds}\label{subsec:lower-bounds}

Set $b=1+c/12$ and $g_V=|\lambda|\|A^{-\Delta/2}VA^{-\Delta/2}\|$. Maximizing $g_V x^\Delta-\eta x$ for $x\ge 0$ at $x=(g_V\Delta/\eta)^{1/k}$ gives
\begin{equation*}
  \mathcal{F}_\Delta(g_V,\eta) = k\,\Delta^{\Delta/k}g_V^{1/k}\eta^{-\Delta/k},\qquad
  |\lambda V[u]| \le \eta\|A^{1/2}u\|^2 + \mathcal{F}_\Delta(g_V,\eta)\|u\|^2.
\end{equation*}
This holds also at $g_V=0$. Taking $\eta=1$ in $H_\lambda=A-b+\lambda V$ proves
\begin{equation*}
  E_0(R)\ge \kappa\bigl[-b-\mathcal{F}_\Delta(g_V,1)\bigr].
\end{equation*}
Fix $0<\eta<1$, and write $F_0=\mathcal{F}_\Delta(g_V,\eta)$, $\mu=b+F_0$, and $T=H_\lambda+\mu$. The two signs of the same inequality give
\begin{equation*}
  aA\le T\le a_+ A,\qquad a = 1-\eta,\quad a_+ = 1+\eta+2F_0,
\end{equation*}
using $A\ge 1$. These bounds persist on every cutoff. For $X=1,P$ write $G_X$ for the inverse of the restriction of $T$ to $X\mathcal{H}$ in the form sense, extended by zero, and $G=G_1$. Testing its equation on $G_X v$ gives $a\|A^{1/2}G_X v\|^2\le\|G_X v\|\|v\|$, hence $\|A^{1/2}G_X\|\le a^{-1}$.

\subsection{Single-Band Localization}\label{subsec:single-band}

\begin{lemma}[Single-band localization]\label{lem:single-band}
There is $F<\infty$ such that, for $x\ge 1$,
\begin{equation}\label{eq:4.1}
  \|\mathbf{1}_{[x,2x)}(A)V P_{x/4}\|\le F x^{\Delta-1/2}.
\end{equation}
\end{lemma}

\begin{proof}
Choose real $\widehat{\psi}\in C_c^\infty((1/2,5/2))$ equal to one on $[3/4,2]$, with $\widehat{\psi}(\omega)=\int\psi(t)e^{it\omega}\,dt$. The function $\psi$ is rapidly decreasing with all derivatives. For $V(t)=e^{itH}Ve^{-itH}$ define
\begin{equation*}
  \mathcal{V}_x = \int x\psi(xt)V(t)\,dt.
\end{equation*}
On a matrix entry from $A$-energy $p$ to $q$ the multiplier is $\widehat{\psi}((q-p)/x)$. Thus on $u=P_{x/4}u$ the desired band is unchanged and $\mathcal{V}_x^\dagger u=0$, since $q\ge 1$. We estimate the difference of the two squared norms.

Take $\chi\in C_c^\infty((-1,1))$ with $\sum_{m\in\mathbb{Z}}\chi(t-m)=1$, obtained by dividing a nonnegative bump positive on $[-1/2,1/2]$ by its periodization. Write
\begin{equation*}
  B_m(\theta) = \int \psi(s)\chi(s-m)e^{isH/x}\phi_\theta e^{-isH/x}\,ds.
\end{equation*}
For any $p_0>0$,
\begin{equation*}
  \|B_m(\theta)u\| + \|B_m(\theta)^\dagger u\|
  \le C_{p_0}(1+|m|)^{-p_0}x^\Delta\|u\|.
\end{equation*}
For output $A<2x$ this follows directly by the point estimate. On an output band $[y,2y)$, $y=2^l x$, $l\ge 1$, integrate twice by parts using $e^{isH/x}=-x^2 H^{-2}\partial_s^2 e^{isH/x}$ on that band. There $H\ge y/2$. Each derivative falling on the low vector costs at most $1/4$, and derivatives through order two of the scalar window have $L^1$ norms bounded by $C_{p_0}(1+|m|)^{-p_0}$. The resulting bound has $y^\Delta(x/y)^2$ in place of $x^\Delta$. Summing the geometric series proves the estimate for the window and its complex conjugate.

Expand
\begin{equation*}
  \|\mathcal{V}_x u\|^2 - \|\mathcal{V}_x^\dagger u\|^2
  = \sum_{m,n}\int\!\!\int
    \bigl(\langle B_m(\theta)u,B_n(\theta')u\rangle
    - \langle B_n(\theta')^\dagger u,B_m(\theta)^\dagger u\rangle\bigr)
    \,d\theta\,d\theta'.
\end{equation*}
The estimates justify absolute convergence. Each difference is the time-smeared commutator and vanishes by Section~\ref{subsec:locality} when $d>(|m-n|+2)/x$. The complementary angular measure is at most $4\pi(|m-n|+2)/x$. Cauchy--Schwarz and the summable weights with $p_0>2$ give $C x^{2\Delta-1}\|u\|^2$, proving~\eqref{eq:4.1}.
\end{proof}

For $x=2^i$ apply~\eqref{eq:4.1} below $x/4$. On the remaining inputs partition into dyadic bands of scale $y\ge x/4$. By~\eqref{eq:3.2} each contribution is at most $C x^{\Delta/2}y^{-k/2}\|A^{1/2}D_j u\|$, $y=2^j$. Cauchy--Schwarz and $\sum_{y\ge x/4}y^{-k}\le C x^{-k}$ give
\begin{equation*}
  \|D_i Vu\|\le C_{\mathrm{band}}2^{\beta i}\|A^{1/2}u\|.
\end{equation*}
Consequently, summing squared norms for $2^i>L/2$,
\begin{equation}\label{eq:4.2}
\begin{aligned}
  \|A^{-1/2}Q_L Vu\| &\le C_T L^{-k}\|A^{1/2}u\|,
    & C_T &= \frac{2^k C_{\mathrm{band}}}{\sqrt{1-2^{-2k}}},\\
  \|A^{-1/2}Q_L V G_X\| &\le W L^{-k},
    & W &= \frac{C_T}{a}.
\end{aligned}
\end{equation}
No exponent is lost.

\subsection{Schur Complement and Uniform Resolvent Control}\label{subsec:schur}

With the compressed resolvent extended by zero, our notation is
\begin{align*}
  R(z) &= G(z) = (H_\lambda-z)^{-1}, &
  R_P(z) &= P_L(H_{\lambda,L}-z)^{-1}P_L,\\
  \mathcal{D}(z) &= \mathcal{E}_L(z) = R(z)-R_P(z), &
  G &= R(-\mu),\qquad G_P = R_P(-\mu).
\end{align*}
Fix a compact set $K\subset\rho(H_\lambda)$, adjoining its conjugate. Write
\begin{equation*}
  d_K = \operatorname{dist}(K,\operatorname{spec} H_\lambda),\quad
  m_K = \sup_{z\in K}|b+z|,\qquad
  B_K = a^{-1}\!\left(1+\sup_{z\in K}\frac{|z+\mu|}{d_K}\right).
\end{equation*}
The bounded form matrix $C(z)=A^{-1/2}(H_\lambda-z)A^{-1/2}$ has inverse of norm at most $B_K$. Indeed, $A^{1/2}T^{-1/2}$ has norm at most $a^{-1/2}$ and $T^{1/2}R(z)T^{1/2}=1+(z+\mu)R(z)$. These factorizations give the inverse by composing the form maps on $\mathcal{H}_{\pm 1/2}$.

For $C_{PP}=PCP|_{P\mathcal{H}}$, the difference of $C$ from $C_{PP}\oplus 1_Q$ has norm bounded by $2g_V L^{-k/2}+m_K/L$. In fact the perturbation is the bounded symmetric sandwich of Section~\ref{subsec:lower-bounds} between two factors $A^{-k/2}$, and the difference retains at least one $Q$ factor. Thus the explicit condition
\begin{equation}\label{eq:4.3}
  L\ge \max\bigl\{1,(8g_V B_K)^{2/k},4m_K B_K\bigr\}
\end{equation}
makes the difference at most $1/(2B_K)$. The Neumann series gives $\|C_{PP}^{-1}\|\le 2B_K$ and excludes truncated spectrum on $K$. In particular, no finite limit point of truncated eigenvalues can lie outside the exact spectrum.

Write $A_P,A_Q$ for the restrictions and set
\begin{gather*}
  B = QCP,\qquad
  Z(z) = \bigl(C_{QQ}-BC_{PP}^{-1}B^*\bigr)^{-1},\\
  Y(z) = BC_{PP}^{-1}A_P^{-1/2}
       = \lambda A_Q^{-1/2}QV R_P(z)|_{P\mathcal{H}}.
\end{gather*}
Here $B$ is independent of $z$. Solving $C(p,q)=(v,w)$ gives $p=C_{PP}^{-1}(v-B^*q)$ and $q=Z(w-BC_{PP}^{-1}v)$. Invertibility of $C$ and $C_{PP}$ proves that of the Schur complement, with $Z=QC^{-1}Q|_{Q\mathcal{H}}$. Multiplying the two sides of the inverse by $A^{-1/2}$ and subtracting the truncated inverse gives all four blocks at once:
\begin{equation}\label{eq:4.4}
  \mathcal{D}(z)
  = \begin{pmatrix}-Y(\bar z)^*\\ A_Q^{-1/2}\end{pmatrix}
    Z(z)
    \begin{pmatrix}-Y(z) & A_Q^{-1/2}\end{pmatrix}.
\end{equation}
In particular $\|Z\|\le B_K$, $\|B\|\le g_V L^{-k/2}$, and
\begin{equation*}
  \|Z-1_Q\| \le B_K\bigl[(g_V+2B_K g_V^2)L^{-k}+m_K/L\bigr],\qquad
  \|Y(z)\| \le 2|\lambda| C_T B_K L^{-k}.
\end{equation*}
The first inequality follows by multiplying $1_Q-Z^{-1}$ by $Z$, the second by~\eqref{eq:4.2} and $\|A^{1/2}R_P(z)\|\le 2B_K$. Since $\|A_Q^{-1/2}\|\le L^{-1/2}$, uniformly on $K$,
\begin{equation}\label{eq:4.5}
\begin{aligned}
  \|\mathcal{D}(z)\| &\le B_K\bigl[(2|\lambda| C_T B_K)^2 L^{-2k}+L^{-1}\bigr],\\
  \|\mathcal{D}(z)-QA^{-1}Q\| &= O_K\bigl(L^{-\min(2k,b_*)}\bigr).
\end{aligned}
\end{equation}
Indeed, the off-diagonal blocks cost $L^{-b_*}$ and the remaining high block costs $L^{-1-k}$. Multiplying~\eqref{eq:4.4} on the left by $A^{1/2}$ replaces the lower entry by the identity and the upper entry has norm at most $2B_K g_V L^{-k/2}$. Hence $A^{1/2}\mathcal{D}(z)\to 0$ uniformly as well.

\subsection{Eigenvectors, Variational Bounds, and Spectral Projections}\label{subsec:variational}

For a normalized eigenvector $u_n$, the form equation reads
\begin{equation*}
  (A-b-e_n)u_n = -\lambda V u_n.
\end{equation*}
On bands $2^i>2|b+e_n|$ the inverse multiplier has norm at most $2^{1-i}$. The band estimate therefore gives $\|D_i u_n\|\le C_n 2^{-b_* i}$, implying $u_n\in\bigcap_{q<b_*}\mathcal{H}_q$ by square summation. Let $U_n$ be the span of the first $n+1$ orthonormal eigenvectors and set
\begin{equation*}
  \sigma_n(L) = \|A^{1/2}Q|_{U_n}\| = O_n(L^{-k}),\qquad
  \tau_n(L) = \|Q|_{U_n}\| = O_n(L^{-b_*}).
\end{equation*}
The rates follow by summing the geometric tails for each vector and applying Cauchy--Schwarz to its expansion coefficients.

For $\tau_n(L)<1$ the space $PU_n$ has dimension $n+1$. Given $v=Pu$, $u\in U_n$, decompose $v$ along $U_n$ and its orthogonal complement. The form $H_\lambda-e_n$ is nonpositive on the first part and has zero cross term. The second part is the projection of $-Qu$ onto the complement. Since the projection commutes with $T$ and $e_n+\mu>0$, its contribution is bounded by $T[Qu]\le a_+\sigma_n(L)^2\|u\|^2$. Also $\|v\|^2\ge(1-\tau_n(L)^2)\|u\|^2$. The min-max principle on the full and restricted form domains now gives
\begin{equation}\label{eq:4.6}
  0 \le e_{n,L}-e_n
  \le \frac{a_+\sigma_n(L)^2}{1-\tau_n(L)^2}
  = O_n(L^{-2k}).
\end{equation}

As $L$ increases the trial spaces are nested, so $e_{n,L}\downarrow e_n$ for each fixed ordered index.

For an isolated finite cluster choose a positively oriented contour $\Gamma$ in the resolvent set enclosing only that cluster. With our sign convention the Riesz projections are
\begin{equation*}
  \mathsf{P} = -\frac{1}{2\pi i}\int_\Gamma R(z)\,dz,\qquad
  \mathsf{P}_L = -\frac{1}{2\pi i}\int_\Gamma R_P(z)\,dz.
\end{equation*}
The constant $QA^{-1}Q$ integrates to zero, so~\eqref{eq:4.5} yields
\begin{equation*}
  \|\mathsf{P}_L-\mathsf{P}\| = O_\Gamma\bigl(L^{-\min(2k,b_*)}\bigr).
\end{equation*}
Once this norm is less than one, each projection is injective on the other's range, proving equality of ranks.

\subsection{The Universal Leading Term}\label{subsec:leading-term}

For every $\lambda\in\mathbb{R}$ and $n\ge 0$,
\begin{equation}\label{eq:4.7}
  e_{n,L}-e_n = \lambda^2 c_* L^{-2k} + o(L^{-2k}),\qquad
  c_* = \frac{2\pi c_\phi K_\Delta}{(2-2\Delta)\Gamma(2\Delta)}.
\end{equation}
The coefficient is independent of the eigenspace. Locally uniformly on $\rho(H_\lambda)$ in operator norm,
\begin{equation}\label{eq:4.8}
  L^{2k}P_L\mathcal{D}(z)P_L \longrightarrow \lambda^2 c_* R(z)^2.
\end{equation}

To prove this, fix $u\in\mathcal{H}_{1/2}$, put $\alpha=2\Delta$, and form the positive measure
\begin{equation*}
  d\nu_u(E) = \sum_{q>0} q\|\mathbf{1}_{\{q\}}(H)Vu\|^2\,\delta_q(dE).
\end{equation*}
Here $q$ runs over the positive free energies. Its Laplace transform is $-S'_{u,1}(t)$. By~\eqref{eq:3.3} and the Laplace--Stieltjes Karamata theorem,
\begin{equation*}
  N_u(X) = \nu_u([0,X]) = C_u X^\alpha + o(X^\alpha),\qquad
  C_u = \frac{2\pi c_\phi K_\Delta\|u\|^2}{\Gamma(1+\alpha)}.
\end{equation*}
To see the Tauberian step, rescale the measure to $X^{-\alpha}\,d\nu_u(Xy)$ and weight it by $e^{-y}$. Push it onto $[0,1]$ by $r=e^{-y}$. Its moments of order $j\ge 0$ tend to $C_u\Gamma(1+\alpha)(j+1)^{-\alpha}$, the moments of the same pushforward of $C_u\alpha y^{\alpha-1}e^{-y}\,dy$. Bounded total masses and polynomial approximation give weak convergence. Integrating $r^{-1}\mathbf{1}_{[e^{-1},1]}(r)$ is legitimate by continuous upper and lower approximation since the limit has no atom at the discontinuity. This gives the displayed asymptotic, including the zero vector.

With $X=L-1$, integration by parts gives
\begin{align*}
  \|A^{-1/2}Q_L Vu\|^2
  &= \int_{(X,\infty)}\frac{d\nu_u(E)}{E(1+E)},\\
  \int_{(X,\infty)} E^{-2}\,d\nu_u(E)
  &= -X^{-2}N_u(X) + 2\int_X^\infty E^{-3}N_u(E)\,dE\\
  &= \frac{\alpha C_u}{2-\alpha}X^{\alpha-2} + o(X^{\alpha-2}).
\end{align*}
The boundary at infinity vanishes since $\alpha<2$. The remainder is uniform after division by $E^\alpha$ for $E\ge X$ as $X\to\infty$, and the first integrand differs from the second by a relative $O(X^{-1})$. Thus for $B_L=L^k A^{-1/2}Q_L V$, polarization gives
\begin{equation}\label{eq:4.9}
  \langle B_L v, B_L u\rangle \longrightarrow c_*\langle v,u\rangle
  \qquad (u,v\in\mathcal{H}_{1/2}).
\end{equation}

By~\eqref{eq:4.2} these forms have uniformly bounded norms on $\mathcal{H}_{1/2}$. Convergence is uniform on products of compact subsets by taking finite nets and bounding the error of replacing each argument by its net point. The operators $R(z):\mathcal{H}\to\mathcal{H}_{1/2}$ are compact since $A^{1/2}R(z)=C(z)^{-1}A^{-1/2}$. They depend continuously on $z$ in this norm by inversion, so the union of their unit-ball images over $K$ has compact closure. Indeed, a finite operator-norm net reduces total boundedness to finitely many compact operators. By~\eqref{eq:4.5} and the subsequent form-norm estimate we may replace $R_P$ by $R$ in both arguments with uniform $o(1)$ error. Now the low block in~\eqref{eq:4.4}, scaled by $L^{2k}$ and paired against unit $v,u$, is
\begin{equation*}
  \lambda^2\langle B_L R_P(\bar z)v, Z(z) B_L R_P(z)u\rangle.
\end{equation*}
Since $Z-1_Q=o(1)$, its limit is $\lambda^2 c_*\langle R(\bar z)v,R(z)u\rangle$, uniformly on both unit balls. This proves~\eqref{eq:4.8}, which is~\eqref{eq:1.6}.

\paragraph{Matching lower bounds in the minimal models.}
Fix $z\in\mathbb{C}\setminus\mathbb{R}$ and $\lambda\in\mathbb{R}\setminus\{0\}$. By~\eqref{eq:4.8},
\begin{equation*}
  L^{2k}\|P_L\mathcal{E}_L(z)P_L\|
  \longrightarrow \lambda^2 c_*\|G(z)^2\| > 0,
\end{equation*}
since $G(z)$ is injective and $c_*>0$. This proves $\|P_L\mathcal{E}_L(z)P_L\|=\Omega(L^{-2k})$.

For the $QP$ block fix a finite-energy unit vector $w$ and let $u=G(z)w\ne 0$. Then $u\in D(H_\lambda)\subset\mathcal{H}_{1/2}$, and $P_L w=w$ for all sufficiently large $L$. The compressed resolvent takes values in $P_L\mathcal{H}$. Projecting the form equation $(A-b-z)u+\lambda Vu=w$ therefore gives
\begin{equation*}
  Q_L\mathcal{E}_L(z)P_L w
  = Q_L u
  = -\lambda(A_Q-b-z)^{-1}Q_L V u.
\end{equation*}
The last multiplier acts from the negative form scale to the form domain, since $x/|x-b-z|$ is bounded for $x\ge 1$. Equivalently, the identity holds at each free energy. With $X=L-1$ and the same measure $\nu_u$ as in~\eqref{eq:4.9}, it gives the exact tail
\begin{equation*}
  \|Q_L u\|^2
  = \lambda^2\int_{(L-1,\infty)} x^{-1}|1+x-b-z|^{-2}\,d\nu_u(x).
\end{equation*}
The scalar integrand is $x^{-3}(1+O_z(x^{-1}))$ uniformly for $x>X$ as $X\to\infty$. With $\alpha=2\Delta<2$ and $N_u(x)=C_u x^\alpha+o(x^\alpha)$, integration by parts gives
\begin{align*}
  \int_{(X,\infty)} x^{-3}\,d\nu_u(x)
  &= -X^{-3}N_u(X) + 3\int_X^\infty x^{-4}N_u(x)\,dx\\
  &= \frac{\alpha C_u}{3-\alpha}X^{\alpha-3} + o(X^{\alpha-3}).
\end{align*}
The upper boundary term vanishes and the relative error from the multiplier is $O_z(X^{-1})$ by positivity. Since $\Gamma(1+\alpha)=\alpha\Gamma(\alpha)$, we obtain
\begin{equation*}
  \|Q_L u\|^2
  \sim \frac{\lambda^2\,2\pi c_\phi K_\Delta\|u\|^2}{(3-2\Delta)\Gamma(2\Delta)}
       L^{-(3-2\Delta)}.
\end{equation*}
The coefficient is positive and $3-2\Delta=2b_*$. Testing on $w$ proves $\|Q_L\mathcal{E}_L(z)P_L\|=\Omega(L^{-b_*})$. The identity $\mathcal{E}_L(\bar z)^*=\mathcal{E}_L(z)$ gives the same lower bound for $P_L\mathcal{E}_L(z)Q_L$ by applying this argument at $\bar z$. Thus $\|P_L\mathcal{E}_L(z)Q_L\|=\Omega(L^{-b_*})$.

For the $QQ$ block,~\eqref{eq:4.4} and $\|Z-1_Q\|=O_z(L^{-k})$ give
\begin{equation*}
  Q_L\mathcal{E}_L(z)Q_L
  = A_Q^{-1/2}Z(z)A_Q^{-1/2}
  = Q_L A^{-1}Q_L + O_z(L^{-1-k})
\end{equation*}
in norm, with the middle expression extended by zero. For every integer $n\ge 2$, the vacuum descendant $L_{-n}|0\rangle$ has $A$-eigenvalue $1+n$ and squared norm $c(n^3-n)/12>0$ by the Virasoro commutator. Taking $n=\lfloor L\rfloor$ gives an eigenvalue in $(L,L+1]$ for all large $L$. Hence
\begin{equation*}
  \|Q_L\mathcal{E}_L(z)Q_L\|
  \ge (L+1)^{-1} - C_z L^{-1-k}
  \ge \tfrac{1}{2}L^{-1}
\end{equation*}
for all sufficiently large $L$. Thus $\|Q_L\mathcal{E}_L(z)Q_L\|=\Omega(L^{-1})$. Together with~\eqref{eq:4.4}--\eqref{eq:4.5} this proves the optimality of all four blocks and of the full norm in~\eqref{eq:1.5} at every such $z,\lambda$.

\paragraph{Spectral projections and individual shifts.}
For the contour of Section~\ref{subsec:variational}, integrate~\eqref{eq:4.8} in operator norm. Since $G'(z)=G(z)^2$ on the resolvent set,
\begin{equation*}
  L^{2k}P_L(\mathsf{P}_L-\mathsf{P})P_L
  = \frac{1}{2\pi i}\int_\Gamma L^{2k}P_L\mathcal{E}_L(z)P_L\,dz
  \longrightarrow \frac{\lambda^2 c_*}{2\pi i}\int_\Gamma G(z)^2\,dz
  = 0.
\end{equation*}
Thus $\|P_L(\mathsf{P}_L-\mathsf{P})P_L\|=o(L^{-2k})$. Also $Q_L\mathsf{P}_L=\mathsf{P}_L Q_L=0$, and the finite cluster tail in Section~\ref{subsec:variational} gives $\|Q_L\mathsf{P}\|=\|\mathsf{P}Q_L\|=O(L^{-b_*})$. It follows that
\begin{equation*}
  \|\mathsf{P}_L-\mathsf{P}\|
  \le \|P_L(\mathsf{P}_L-\mathsf{P})P_L\| + 2\|Q_L\mathsf{P}\|
  = o(L^{-2k}) + O(L^{-b_*}).
\end{equation*}
For $\Delta>1/2$ we have $b_*>2k$, proving the full $o(L^{-2k})$ improvement in the minimal models.

Take a contour enclosing only the exact eigenvalue $e$ with projection $\mathsf{P}$. Let $\mathsf{P}_{j,L}$ denote the orthogonal eigenspace projections of the distinct Ritz values $e_{j,L}$ in the truncated cluster. In this sum $j$ labels distinct values, each counted once. Because $(z-e)R(z)$ is regular inside, the sign convention for the resolvent gives
\begin{equation*}
  \sum_j L^{2k}(e_{j,L}-e)\mathsf{P}_{j,L}
  = \frac{1}{2\pi i}\int_\Gamma (z-e)L^{2k}P\mathcal{D}(z)P\,dz
  \longrightarrow \lambda^2 c_*\mathsf{P}.
\end{equation*}
Indeed, $R(z)^2=(z-e)^{-2}\mathsf{P}$ plus a regular term. Replace $\mathsf{P}$ on the right by $\mathsf{P}_L=\sum_j \mathsf{P}_{j,L}$ with an error tending to zero. The norm of the difference is the maximum absolute scalar error on these orthogonal summands. Rank stability and~\eqref{eq:4.6} identify all the ordered indices, proving~\eqref{eq:4.7} without a simplicity or small-coupling condition. Multiplication by $\kappa$ gives~\eqref{eq:1.7} and the common leading term cancels in every fixed gap. For $\lambda=0$ the fixed eigenvalues are eventually exact.

For $\lambda\ne 0$ no nonzero eigenvector lies in $\mathcal{H}_{b_*}$, even for $\Delta<1/2$. Otherwise $(b+e_n-A)u_n=\lambda V u_n$ belongs to $\mathcal{H}_{b_*-1}$, contradicting~\eqref{eq:3.4}. This argument uses the eigenvector equation when the target index is positive. At $\lambda=0$ the eigenvectors instead lie in $\mathcal{F}_{\mathrm{fin}}$, hence in every $\mathcal{H}_q$.

\paragraph{Sharpness of the eigenprojection bound in the abstract class.}
The form and band estimates alone give $O(L^{-\min\{2k,b_*\}})$ for the projection error. The cancellation above uses the scalar identity-channel limit~\eqref{eq:4.9} in addition. Consider the solvable star model on an orthonormal basis $w_0,w_1,\ldots$ with $A w_j=(j+1)w_j$. Couple only the center to the leaves by $V_{j0}=V_{0j}=v_j=j^{\Delta-1}$ for $j\ge 1$, with all other entries zero. The symmetric sandwich is bounded since $\sum j^{-\Delta}v_j^2=\sum j^{\Delta-2}<\infty$. Its separated band norm is $(\sum_{x\le j+1<2x}v_j^2)^{1/2}\asymp x^\beta$ by comparison with an integral. Use $A+\lambda V$ with $\lambda\ne 0$, absorbing the scalar shift. Below $1$ its eigenvalue equation and unnormalized eigenvector are
\begin{equation*}
  f(e) = 1-e-\lambda^2\sum_{j\ge 1}\frac{v_j^2}{j+1-e} = 0,\qquad
  u(e) = w_0 - \lambda\sum_{j\ge 1}\frac{v_j}{j+1-e}w_j.
\end{equation*}
Eliminating the leaf components gives these identities, and the vector belongs to the form domain by summability of $v_j^2/j$. The function decreases from infinity to a negative value at $1$ with derivative $-\|u(e)\|^2$. The unique root is the ground energy. The truncated function omits $j+1>L$, so its root $e_L$ tends to $e$ by uniform convergence near the root. The mean value theorem and integral comparison give
\begin{equation*}
  e_L-e \sim \frac{\lambda^2 L^{-2k}}{2k\|u(e)\|^2},\quad
  \|Q_L u(e)\| \asymp L^{-b_*},\qquad
  \|A^{1/2}Q_L u(e)\| \asymp L^{-k}.
\end{equation*}
Indeed, $f_L(e)=\lambda^2\sum_{j+1>L}v_j^2/(j+1-e)$ and $f_L'\to f'$ uniformly near $e$. Removing $\lambda^2$, the summands for this residual and the two squared tails are asymptotic to $j^{2\Delta-3}$, $j^{2\Delta-4}$, and $j^{2\Delta-3}$. The projection difference dominates the normalized missing tail. It also dominates a constant times $|e_L-e|$ since the ratio of first leaf to center changes by that order, and equals the ratio of the corresponding projection entries in column zero with denominator bounded away from zero. Consequently,
\begin{equation*}
  \|\mathsf{P}_L-\mathsf{P}\|
  \asymp \max\{L^{-b_*},L^{-2k}\}
  = L^{-\min\{2k,b_*\}}
\end{equation*}
for the star ground projections. This attains the projection exponent in the abstract class. Indeed,~\eqref{eq:4.9} cannot hold with a positive scalar $c_*$ here, since $Q_L V w_1=0$ for large $L$.

For this same star model the resolvent difference at a fixed real $z<e$ has center entry $1/f(z)-1/f_L(z)\asymp L^{-2k}$. Its high block dominates the free inverse there by elimination of the center, giving order at least $L^{-1}$. The center-to-tail column has norm $|\lambda/f(z)|(\sum_{j+1>L}v_j^2/(j+1-z)^2)^{1/2}\asymp L^{-b_*}$. Thus the three block exponents and the full resolvent rate are attained.

\paragraph{The role of band control.}
To see what can fail without the band estimate, keep only the leaves $j=2^l$, $l\ge 1$, with couplings $v_{2^l}=l\,2^{\beta l}$. Every sandwich in~\eqref{eq:3.2} remains bounded since $\sum l^2 2^{-2(s-\beta)l}<\infty$ for $s=a,b>\beta$. Yet at $L=2^l$ the omitted first term alone gives $e_L-e\ge c_0 l^2 L^{-2k}$ by the same mean value formula, whose derivative stays bounded because $\sum v_j^2/j<\infty$. The band bound fails by a factor of order $l$. Thus the family of weighted bounds alone cannot ensure the asserted rate; control at the individual band scale, as supplied by locality, removes this loss. Appendix~\ref{app:certificates} and Figure~\ref{fig:domain-truncation}(b) record separate finite-cutoff consistency benchmarks for the distinct band-bounded convergent dyadic-star model ($|v_j|^2=\frac{1}{4}2^{(2\Delta-1)j}$, whose secular exponents approach $2-2\Delta$ without logarithmic loss directly from its secular equation and mean-value formula above) and for zero-momentum magnetic Ising TCSA resolvent increments $\|R_\Lambda-R_{\Lambda-2}\|$; as noted there, those finite-cutoff benchmarks test numerical consistency only, whereas asymptotic convergence for minimal-model TCSA follows from Theorem~\ref{thm:truncation}.

\subsection{Functional Calculus and Real-Time Evolution}\label{subsec:functional-calculus}

For $f\in C_0(\mathbb{R})$ the function $p_f(x)=f(x^{-1}-\mu)$ on $0<x\le a^{-1}$ extends continuously by $p_f(0)=0$. Approximate $p_f$ uniformly by polynomials with zero constant term, subtracting their values at zero. By~\eqref{eq:4.5}, $G_P\to G$ in norm, so telescoping powers proves
\begin{equation*}
  \|f(H_{\lambda,L})P_L - f(H_\lambda)\| \longrightarrow 0.
\end{equation*}
Replacing $f(x)$ by $f(\kappa x)$ gives the physical assertion.

For the heat kernel we retain the faster rate. At $z=-\mu$ write
\begin{equation*}
  K_L = Q_L A^{-1}Q_L,\qquad
  E_L^{\mathrm{rem}} = \mathcal{E}_L(-\mu) - Q_L A^{-1}Q_L,\qquad
  G - G_P = K_L + E_L^{\mathrm{rem}}.
\end{equation*}
By~\eqref{eq:4.5}, $\|E_L^{\mathrm{rem}}\|=O(L^{-\min(2k,b_*)})$. Since $K_L G_P=G_P K_L=0$,
\begin{equation*}
  G^2 - G_P^2
  = G_P E_L^{\mathrm{rem}} + E_L^{\mathrm{rem}}G_P + (K_L+E_L^{\mathrm{rem}})^2
  = O\bigl(L^{-\min(2k,b_*)}\bigr)
\end{equation*}
in norm. For $\theta>0$ extend $x\mapsto e^{-\theta\kappa/\sqrt{x}}$ from $0<x\le a^{-2}$ by zero on the negative axis and at zero, and multiply by a smooth compact cutoff equal to one on $[0,a^{-2}]$. This gives a smooth function $p$ since the exponential is flat at zero. Fourier inversion and the identity obtained by differentiating $e^{i(t-s)B}e^{isC}$ give, for bounded self-adjoint $B,C$,
\begin{equation*}
  \|p(B)-p(C)\|
  \le (2\pi)^{-1}\int |t\widehat{p}(t)|\,dt\,\|B-C\|.
\end{equation*}
Since $e^{-\theta H_R}=e^{\theta\kappa\mu}p(G^2)$ and the same holds with $G_P$ after zero extension, this proves
\begin{equation*}
  \|e^{-\theta H_{R,\Lambda}}P_L - e^{-\theta H_R}\|
  = O_\theta\bigl(L^{-\min(2k,b_*)}\bigr).
\end{equation*}
The bound is uniform for $\theta$ in compact subintervals of $(0,\infty)$, since the cutoff can be fixed and the first three derivatives of $p$ are uniformly bounded there. Integration by parts three times controls the Fourier integral at infinity. Taking $\theta=t/\kappa$ proves the dimensionless heat estimate of Theorem~\ref{thm:truncation}.

The abstract star model attains this rate. The ground spectral projections of the two heat operators differ by at most a constant times the heat error by the resolvent identity on a fixed circle about the isolated largest eigenvalue. Their lower bound in Section~\ref{subsec:leading-term} therefore applies.

Finally, take $0\le f\le 1$ continuous of compact support and equal to one on an increasing energy interval. For any $u$, $\|(1-f(H_R))u\|$ tends to zero by the spectral theorem. The truncated remainder is bounded by this norm plus $\|(f(H_{R,\Lambda})P_L-f(H_R))u\|$, by applying $P_L$ to the difference. The cutoff evolutions converge in norm by the preceding calculus for $e^{-itx}f(x)$, uniformly for bounded $t$ by compactness of this family in the supremum norm. Contractivity and removal of $f$ prove
\begin{equation*}
  e^{-itH_{R,\Lambda}}P_L u \longrightarrow e^{-itH_R}u
\end{equation*}
locally uniformly in time. On any unit vector in $Q_L\mathcal{H}$ the norm of the difference is one, ruling out operator-norm convergence. This completes the proof of Theorem~\ref{thm:truncation}.

\section{Rational Higher-Spin Currents and Circular Point-Splitting}\label{sec:thm3}

\paragraph{Proof strategy.}
We first determine the exact Virasoro residue kernels~\eqref{eq:1.8}, construct all nine rational quasiprimary currents together with both extended Potts spin-four currents (archiving the complete 177 rational coordinates and spin-four derivations in Appendix~\ref{app:currents}), verify critical contour nontriviality, commutativity, and cylinder spectra, and prove the absolute collision divergence of Ising $T_8$ at orders $m=2,3,4$.
Invoking the equal-time angular form bound of Theorem~\ref{thm:energy-domains} and~\eqref{eq:3.2}, we then implement moving-hole circular point-splitting (Figure~\ref{fig:point-splitting}) so that spin-$s$ angular projection cancels the leading singular contact boundary against the complete higher-pole trace partner $\Theta_{s-1}=\pi t_{s-1}$ in~\eqref{eq:1.9}, yielding the locally uniform $O(\epsilon^{2-2\Delta})$ estimate~\eqref{eq:1.10}.
Finally, an antisymmetric Vandermonde summation via Gauss's hypergeometric identity evaluates the second-order Taylor coefficient $K_s$ in closed form and proves $K_s/a_s<0$ for every odd $s>1$ with $a_s\ne 0$, establishing the sharpness assertion~\eqref{eq:1.11}.

The nine Virasoro kernels below are one-dimensional, and the Potts extensions supply two spin-four currents. Circular point-splitting cancels the first contact term and gives an $O(\epsilon^{2-2\Delta})$ error under the radial hypotheses of Section~\ref{sec:circular-ps}. For a quasiprimary density $T_{s+1}\in\ker L_1$ satisfying~\eqref{eq:1.9} with odd $s>1$ and nonzero highest-pole coefficient $a_s$, the exponent is sharp at second order in the normalization of Section~\ref{sec:sharpness}. Absolute integration fails already for Ising $T_8$.

Throughout this section we take $c_\phi=1$, so that $\langle\phi(w)\phi(x)\rangle_0=|w-x|^{-2\Delta}$ with $h=\bar h=\Delta/2$, and tilt by $e^{g\int\phi\,d^2z}$. Write $D=L_{-1}$, $d=s+1$, $T=T_{s+1}$, $t=t_{s-1}=\Theta_{s-1}/\pi$, and $y=2-\Delta$. The unitary minimal model with parameter $m$ has
\begin{equation*}
  c = 1 - \frac{6}{m(m+1)},\qquad
  h_{r,u} = \frac{((m+1)r - mu)^2 - 1}{4m(m+1)}.
\end{equation*}
The two Potts spectra are non-diagonal; as in Table~\ref{tab:models}, we use $P$ for ordinary three-state Potts with thermal perturbation.

\begin{center}
\small
\begin{tabular}{@{}lrrlrrr@{}}
\toprule
Theory & $m$ & $c$ & $\phi$ & $h$ & $\Delta$ & $2-2\Delta$ \\
\midrule
Ising $E_8$ & $3$ & $1/2$ & $\Phi_{1,2}=\sigma$ & $1/16$ & $1/8$ & $7/4$ \\
Tricritical Ising $E_7$ & $4$ & $7/10$ & $\Phi_{1,2}$ & $1/10$ & $1/5$ & $8/5$ \\
Tricritical three-state Potts $E_6$ & $6$ & $6/7$ & $\Phi_{1,2}$ & $1/7$ & $2/7$ & $10/7$ \\
$P$ & $5$ & $4/5$ & $\Phi_{2,1}$ & $2/5$ & $4/5$ & $2/5$ \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Shapovalov Reduction and the Residue Map}\label{sec:shapovalov}

Write $V_{a,n}$ for level $n$ of the irreducible left module of $a$. Use the PBW words $[j_1,\dots,j_k]_a = L_{-j_1}\cdots L_{-j_k}|a\rangle$ with $j_1\ge\cdots\ge j_k>0$, ordered by decreasing lexicographic order, and normalize the highest vector to unity. Commute the adjoint of the first letter through the second word by
\begin{equation*}
  L_i L_{-j} = L_{-j} L_i + (i+j)L_{i-j}
    + \delta_{ij}\frac{c}{12}(i^3 - i),\qquad L_i^\dagger = L_{-i}.
\end{equation*}
A positive mode kills the highest vector, $L_0$ returns the weight, and a negative mode is inserted in order by the same rule. This determines every entry of the Verma Gram matrix $G$.

Clear a common denominator. For each nonzero diagonal pivot $p=G_{kk}$, replace the trailing entries by $(p G_{ij} - G_{ik}G_{kj})/p_{\mathrm{prev}}$, with initial divisor $1$; this is a positive multiple of the Schur complement. By Cauchy--Schwarz a zero pivot has zero remaining row and may be skipped. The retained words $I$ have nonsingular Gram matrix and span modulo the radical. Solve $G_{II}x=(\langle i|v\rangle)_{i\in I}$ and check $v-\sum_{i\in I} x_i|i\rangle$ against every partition. The resulting ranks $v_n=\dim V_{0,n}$ and $w_n=\dim V_{\phi,n}$ are as follows (the last two rows stop at level eight):

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrrrrrrrrrrrr@{}}
\toprule
$n$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ \\
\midrule
Verma & $1$ & $1$ & $2$ & $3$ & $5$ & $7$ & $11$ & $15$ & $22$ & $30$ & $42$ & $56$ & $77$ & $101$ & $135$ \\
$E_8,\ v_n$ & $1$ & $0$ & $1$ & $1$ & $2$ & $2$ & $3$ & $3$ & $5$ & $5$ & $7$ & $8$ & $11$ & $12$ & $16$ \\
$E_8,\ w_n$ & $1$ & $1$ & $1$ & $2$ & $2$ & $3$ & $4$ & $5$ & $6$ & $8$ & $10$ & $12$ & $15$ & $18$ & $22$ \\
$E_7,E_6,P,\ v_n$ & $1$ & $0$ & $1$ & $1$ & $2$ & $2$ & $4$ & $4$ & $7$ & & & & & & \\
$E_7,E_6,P,\ w_n$ & $1$ & $1$ & $1$ & $2$ & $3$ & $4$ & $6$ & $8$ & $11$ & & & & & & \\
\bottomrule
\end{tabular}
\end{center}

Use physical modes $Y(v,z)=\sum_n Y(v)_n z^{-n-\mathrm{wt}(v)}$, starting with $Y(\mathbf{1})_n=\delta_{n0}I$. In right-nested normal ordering, $L_{-j}v$ inserts the derivative of order $j-2$ of the stress tensor divided by $(j-2)!$. Differentiating $z^{-i-2}$ gives $b_j(i)=\binom{-i-2}{j-2}$. On level $l$,
\begin{equation*}
  Y(L_{-j}v)_n = \sum_{i=n-l}^{-2} b_j(i) L_i Y(v)_{n-i}
    + \sum_{i=-1}^{l} b_j(i) Y(v)_{n-i} L_i,\qquad j\ge 2.
\end{equation*}
Outside these limits the first mode applied would give negative level. Hence $A_k=Y(T)_{k-d}\phi$ is precisely the coefficient of $z^{-k}$ in $T(z)\phi(0)$ for $1\le k\le d$.

Since $\|Dv\|^2=\|L_1v\|^2+2\langle v,L_0v\rangle$, the operator $D$ is injective at positive weight and $(\operatorname{im}D)^\perp=\ker L_1$. A differentiated Laurent series has zero residue, so the residue map~\eqref{eq:1.8},
\begin{equation*}
  R_s: V_{0,s+1}/DV_{0,s} \longrightarrow V_{\phi,s}/DV_{\phi,s-1},\qquad
  [T] \longmapsto [Y(T)_{-s}\phi],
\end{equation*}
is well defined. Find a basis $U_i$ of $\ker L_1$ by pairing $L_1$ of the retained words against level $s$. For a basis $e_j$ of $V_{\phi,s-1}$, pair the columns $(Y(U_i)_{-s}\phi,-De_j)$ against the target level $s$. Projection of the resulting nullspace onto the first coordinates is bijective onto $\ker R_s$, since $A_1=Dr_{s-1}$ has a unique primitive there. Put $u_s=v_{s+1}-v_s$ and $w'_s=w_s-w_{s-1}$.

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Theory & $s$ & $u_s$ & $w'_s$ & rank & nullity \\
\midrule
$E_8$ & $5$ & $1$ & $1$ & $1$ & $0$ \\
$E_8$ & $7$ & $2$ & $1$ & $1$ & $1$ \\
$E_8$ & $11$ & $3$ & $2$ & $2$ & $1$ \\
$E_8$ & $13$ & $4$ & $3$ & $3$ & $1$ \\
$E_7,E_6,P$ each & $3$ & $1$ & $1$ & $1$ & $0$ \\
$E_7,E_6,P$ each & $5$ & $2$ & $1$ & $1$ & $1$ \\
$E_7,E_6,P$ each & $7$ & $3$ & $2$ & $2$ & $1$ \\
\bottomrule
\end{tabular}
\end{center}

For a direct rank certificate take the retained $e_j$ in order and pair the columns $De_j$, followed by the residues of the first $w'_s$ words from
\begin{equation*}
  [s-1,2],\qquad [s-3,2,2],\qquad [8,4,2],
\end{equation*}
against the retained level-$s$ words in order. The determinants for the nine currents, listed by increasing spin within each theory (and independently verified in Appendix~\ref{app:certificates}), are as follows:

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Theory & $s$ & Determinant \\
\midrule
$E_8$ & $7$ & $116148375/1024$ \\
$E_8$ & $11$ & $702379363066432734375/16$ \\
$E_8$ & $13$ & $-23477961394054177770514990435200000000$ \\
$E_7$ & $5$ & $767637/2500$ \\
$E_7$ & $7$ & $336700432605405141/62500000$ \\
$E_6$ & $5$ & $235008000/117649$ \\
$E_6$ & $7$ & $353923567693332480000000/678223072849$ \\
$P$ & $5$ & $9289728/625$ \\
$P$ & $7$ & $139173436402006228992/1953125$ \\
\bottomrule
\end{tabular}
\end{center}

Thus the residues span the quotient. Quasiprimary projection preserves residues because derivatives have zero residue.

For Ising at $s=5$ the sole candidate is $-20[6]-56[4,2]+35[3,3]$. Its residue is
\begin{equation*}
  \tfrac{63}{4}(-3[5]-16[4,1])_\sigma
  = \tfrac{63}{4}(-16D[4]+45[5])_\sigma
  \equiv \tfrac{2835}{4}[5]_\sigma.
\end{equation*}
At $s=3$ the candidate $-3[4]+5[2,2]$ gives $10h[3]+10[2,1]=10D[2]+10(h-1)[3]$, with quotient coefficients $-9$, $-60/7$, and $-6$ for $E_7$, $E_6$, and $P$. In these four cases the pairing determinants of $(De_j,[s]_\phi)$ against the retained level-$s$ words are respectively $147/32$, $-9/10$, $-80/49$, and $-16/5$. Thus each obstruction survives the quotient.

\paragraph{Zamolodchikov counting.}
Following~\cite{Zamolodchikov1989a,Zamolodchikov1989b}, the stripped Rocha--Caridi character~\cite{RochaCaridi1985} of $(r,u)$ is
\begin{equation*}
  \frac{\sum_{k\in\mathbb{Z}}
    \bigl(q^{m(m+1)k^2 + ((m+1)r - mu)k}
    - q^{m(m+1)k^2 + ((m+1)r + mu)k + ru}\bigr)}
    {\prod_{j\ge 1}(1-q^j)}.
\end{equation*}
Start with $p_0=1$ and other entries zero. For each $j=1,\dots,N$ add $p_{i-j}$ to $p_i$ in increasing order $j\le i\le N$, implementing the geometric factor. Shift and subtract these arrays by the numerator exponents for $(1,1)$ and the perturbing label $(1,2)$ (or $(2,1)$ for ordinary thermal three-state Potts). This reproduces the corresponding Gram ranks and gives the following tables, with $\delta_s=u_s-w'_s$:

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrrrrrrrrrrrrrrr@{}}
\toprule
$E_8,\ s$ & $1$ & $3$ & $5$ & $7$ & $9$ & $11$ & $13$ & $15$ & $17$ & $19$ & $21$ & $23$ & $25$ & $27$ & $29$ & $31$ \\
\midrule
$u_s$ & $1$ & $1$ & $1$ & $2$ & $2$ & $3$ & $4$ & $5$ & $7$ & $9$ & $11$ & $15$ & $19$ & $24$ & $31$ & $40$ \\
$w'_s$ & $0$ & $1$ & $1$ & $1$ & $2$ & $2$ & $3$ & $5$ & $6$ & $8$ & $12$ & $15$ & $20$ & $27$ & $34$ & $44$ \\
$\delta_s$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $1$ & $-1$ & $0$ & $-1$ & $-3$ & $-3$ & $-4$ \\
\bottomrule
\end{tabular}
\end{center}

\begin{center}
\footnotesize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lrrrrrrrrrrrrrrrrrrr@{}}
\toprule
$E_7,\ s$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ \\
\midrule
$u_s$ & $1$ & $0$ & $1$ & $0$ & $2$ & $0$ & $3$ & $1$ & $4$ & $2$ & $6$ & $3$ & $9$ & $6$ & $12$ & $9$ & $18$ & $14$ & $25$ \\
$w'_s$ & $0$ & $0$ & $1$ & $1$ & $1$ & $2$ & $2$ & $3$ & $3$ & $5$ & $5$ & $8$ & $8$ & $11$ & $13$ & $17$ & $19$ & $25$ & $28$ \\
$\delta_s$ & $1$ & $0$ & $0$ & $-1$ & $1$ & $-2$ & $1$ & $-2$ & $1$ & $-3$ & $1$ & $-5$ & $1$ & $-5$ & $-1$ & $-8$ & $-1$ & $-11$ & $-3$ \\
\bottomrule
\end{tabular}
\end{center}

Rank--nullity gives $\dim\ker R_s\ge \delta_s$. The guaranteed spins are $1,7,11,13,17,19$ for $E_8$ and $1,5,7,9,11,13$ for $E_7$ in these ranges. At the next Coxeter exponents, $23$ and $17$ respectively, and at the subsequent displayed exponents the count is inconclusive; a nonpositive count cannot exclude a current.

\subsection{Exact Currents, Critical Contours, and Cylinder Charges}\label{sec:exact-currents}

For $k\ge 1$ use the circular distributional extension
\begin{equation*}
  [z^{-k}]_{\mathrm{circ}} = \frac{(-1)^{k-1}}{(k-1)!}\partial^{k-1}(1/z).
\end{equation*}
Here $1/z$ is locally integrable, whereas for $k\ge 2$ the ordinary function $z^{-k}$ fails to be absolutely integrable near zero. The extension agrees with deleting a round disk and taking its radius to zero. Indeed, when differentiating the cutoff integral for $z^{-k}$ against a smooth test function, the boundary term is proportional to $\epsilon^{1-k}$ times its angular Fourier coefficient of order $k+1$ at radius $\epsilon$. Taylor expansion bounds that coefficient by $O(\epsilon^{k+1})$, so induction from $k=1$ gives the stated prescription. Differentiating $\bar\partial(1/z)=\pi\delta^{(2)}(z)$ yields
\begin{equation*}
  \bar\partial[z^{-k}]_{\mathrm{circ}}
  = \pi\frac{(-1)^{k-1}}{(k-1)!}\partial^{k-1}\delta^{(2)}(z).
\end{equation*}
Convolution with a constant coupling times the pole coefficient differentiates that coefficient. When $A_1=Dr_{s-1}$, the first-order right-hand side of the Ward identity is $\pi g B_s$, where
\begin{equation*}
  B_s = \sum_{k=1}^{s+1}\frac{(-1)^{k-1}}{(k-1)!}D^{k-1}A_k = Dt_{s-1},\qquad
  t_{s-1} = r_{s-1} + \sum_{k=2}^{s+1}\frac{(-1)^{k-1}}{(k-1)!}D^{k-2}A_k.
\end{equation*}
All higher poles contribute derivatives, so they preserve the obstructions of Section~\ref{sec:shapovalov}. Here $r_{s-1}$ is the simple-pole primitive, $t_{s-1}$ is the full primitive in~\eqref{eq:1.9}, and $\Theta_{s-1}=\pi t_{s-1}$ is the trace component. Each listed density satisfies $L_1 T_{s+1}=0$; we impose no quasiprimary condition on the trace. For these densities, expanding $[L_1,T(z)]=(z^2\partial_z+2dz)T(z)$ gives the additional checks $L_1 A_k=(2d-1-k)A_{k+1}$.

Let $A_d=a_s\phi$, with $a_s=0$ when that pole is absent. For the quasiprimary Virasoro representatives, global covariance fixes the three-point function to be
\begin{equation*}
  \langle T(z)\phi(w)\phi(x)\rangle_0
  = a_s\frac{(w-x)^d |w-x|^{-2\Delta}}{(z-w)^d(z-x)^d}.
\end{equation*}
The $s$-th coefficient of $(1+(z-w)/(w-x))^{-d}$ gives
\begin{equation*}
  \operatorname{Res}_{z=w}\langle T(z)\phi(w)\phi(x)\rangle_0
  = C_s (w-x)^{-s}|w-x|^{-2\Delta},\qquad
  C_s = (-1)^s\binom{2s}{s}a_s.
\end{equation*}
An independent evaluation uses $f(v)=\langle 0|\phi(1)|v\rangle$. For $v\in V_{\phi,l}$, moving $L_{-j}$ to the left differentiates $z^{-2h-l}\bar z^{-2h}f(v)$ with a minus sign and adds $(j-1)hf(v)$ at $z=1$. Thus $f(\phi)=1$ and $f(L_{-j}v)=((j+1)h+l)f(v)$. For every pole this yields $f(A_k)=a_s\binom{2d-k-1}{d-k}$.

In the summary table below (consistent with the normalizations in Table~\ref{tab:currents}), the last column gives the numbers of Verma tests for $L_1 T$, $A_1-Dr_{s-1}$, and $B_s-Dt_{s-1}$, in that order. All pairings vanish, using unreduced poles and the 177 rational coordinates of Appendix~\ref{app:currents} (certified in Appendix~\ref{app:certificates}). A primary has no lower level, and we normalize to unity the highest vectors $W_5$ and $W_3$.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Theory & $s$ & $\|T_{s+1}\|^2$ & $a_s$ & $C_s$ & Zero pairings \\
\midrule
$E_8$ & $7$ & $16149192099040$ & $-6321/16$ & $2711709/2$ & $(15,15,15)$ \\
$E_8$ & $11$ & $179639286661374996729/4$ & $18629919/512$ & $-1642767627501/64$ & $(56,56,56)$ \\
$E_8$ & $13$ & $152428289250494400323040000$ & $-1087865961/64$ & $1414307339247075/8$ & $(101,101,101)$ \\
$E_7$ & $5$ & $3360798/5$ & $3/25$ & $-756/25$ & $(7,7,7)$ \\
$E_7$ & $7$ & $219913452759$ & $2821/50$ & $-4840836/25$ & $(15,15,15)$ \\
$E_6$ & $5$ & $32206680$ & $30/7$ & $-1080$ & $(7,7,7)$ \\
$E_6$ & $7$ & $310061700$ & $190/49$ & $-652080/49$ & $(15,15,15)$ \\
$P$ & $5$ & $587664/5$ & $276/25$ & $-69552/25$ & $(7,7,7)$ \\
$P$ & $7$ & $4111755648$ & $13328/25$ & $-45741696/25$ & $(15,15,15)$ \\
$E_6,\ W_5$ & $4$ & $1$ & $0$ & $0$ & $(0,1,1)$ \\
$P,\ W_3$ & $4$ & $299/35$ & $0$ & $0$ & $(1,3,3)$ \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Extended currents.}
The minimal-model fusion indices~\cite{Wang1993} run from $|a-b|+1$ in steps of two to $\min(a+b,2M-a-b)-1$, with $M=m,m+1$ for the two indices. Consequently $(m-1,1)$ squares to the identity and sends $(r,u)$ to $(m-r,u)$. Denote its chiral field by $W$. The identity channel in $WW$ forces $W\phi\ne 0$ by associativity. In the unique fusion channel absorb the leading $W\phi$ coefficient into $X$; the right weight remains $h$. The left weights $(h_W,h_X)$ are $(5,22/7)$ and $(3,7/5)$, respectively, and in both cases $h_X-h-h_W=-2$. Appendix~\ref{app:currents} gives the exact spin-four derivations and currents:

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Theory & $T_5$ & $\Theta_3$ \\
\midrule
$E_6$ & $W_5$ & $(3\pi/11)X$ \\
$P$ & $(L_{-2}-\tfrac{3}{14}D^2)W_3$ & $\pi\bigl(\tfrac{13}{85}L_{-2}-\tfrac{247}{8330}D^2\bigr)X$ \\
\bottomrule
\end{tabular}
\end{center}

Both diagonal three-point functions vanish by module orthogonality. Nevertheless $Q_s^{(0)}=\oint T_{s+1}(z)\,dz/(2\pi i)$ acts by $A_1$ around $\phi$. For $E_6$, normalize the dual by $\langle X(w)X^\vee(x)\rangle=(w-x)^{-44/7}(\bar w-\bar x)^{-2/7}$; differentiating with $14D/11$ gives
\begin{equation*}
  \operatorname{Res}_{z=w}\langle W_5(z)\phi(w)X^\vee(x)\rangle_0
  = -8(w-x)^{-51/7}(\bar w-\bar x)^{-2/7} \ne 0.
\end{equation*}
For $P$, one has $L_1^3 A_1 = 8\cdot 7\cdot 6\,A_4 \ne 0$. Together with the nine nonzero values of $C_s$, these tests prove nontriviality of all eleven critical contours.

\paragraph{Critical commutators.}
Subtract the two nestings of the contours. The inner circle then surrounds only the other density, giving the integral of $W_{s,r}=Y(T_{s+1})_{-s}T_{r+1}$ at level $n=s+r+1$. On the vacuum module use the quasiprimary projection
\begin{equation*}
  P_n^{\mathrm{qp}} = \sum_{k=0}^{n-1}
  \frac{(-1)^k D^k L_1^k}{k!\prod_{j=1}^k(2n-1-j)}.
\end{equation*}
Indeed $[L_1,D^k]L_1^k v = k(2n-1-k)D^{k-1}L_1^k v$ on level $n$, which cancels successive terms of $L_1 P_n^{\mathrm{qp}}$, with the last term vanishing since $V_{0,1}=0$. The difference from the identity lands in $\operatorname{im}D$, so a vanishing projection makes the contour an integral of a derivative.

For Ising we compute independently in the even Neveu--Schwarz Majorana space. Use $\{\psi_r,\psi_t\}=\delta_{r+t,0}$ for half-integer modes and decreasing positive odd labels $a$ for $\psi_{-a/2}$. The mode rules are
\begin{equation*}
  [L_m,\psi_{-a/2}] = \tfrac{a-m}{2}\psi_{m-a/2},\qquad
  L_{-l}|0\rangle = \sum_{\substack{a>b>0,\ a+b=2l\\ a,b\ \mathrm{odd}}}
    \tfrac{a-b}{4}\psi_{-a/2}\psi_{-b/2}|0\rangle.
\end{equation*}
For each letter replace $a$ by $a-2m$ with the commutator coefficient; reorder positive labels with the permutation sign, discarding repetitions. A negative label contracts with its opposite to the right with sign $(-1)^{\#\text{ intervening letters}}$, or contributes zero. Add the vacuum action at the right end. These rules reconstruct all three norms and $L_1 T=0$. The mode recursion and projection in this orthonormal basis give the following counts:

\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$(s,r)$ & $n$ & Nonzero coordinates before projection & After projection \\
\midrule
$(7,11)$ & $19$ & $37$ & $0$ \\
$(7,13)$ & $21$ & $52$ & $0$ \\
$(11,13)$ & $25$ & $98$ & $0$ \\
\bottomrule
\end{tabular}
\end{center}

For the other three theories we apply the same recursion in Verma coordinates and pair $P_{13}^{\mathrm{qp}}Y(T_6)_{-5}T_8$ with every partition of $13$:

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Theory & $\|W_{5,7}\|^2$ & Nonzero projected pairings \\
\midrule
$E_7$ & $474068411666541321458976$ & $0/101$ \\
$E_6$ & $27412430006121641280000$ & $0/101$ \\
$P$ & $3634136852013707010048$ & $0/101$ \\
\bottomrule
\end{tabular}
\end{center}

Thus $[Q_s^{(0)},Q_r^{(0)}]=0$ for all six listed pairs. Opposite chiralities have regular mutual operator products. These statements concern the critical planar contour algebra.

\paragraph{Cylinder spectrum.}
At circumference $2\pi$ the spatial average of a vacuum descendant preserves each module and $L_0$, hence acts by a scalar $q_{s,h_{\mathrm{top}}}^{\mathrm{UV}}=\ell_{h_{\mathrm{top}}}(T)$ on its highest line of weight $h_{\mathrm{top}}$, where $\ell_{h_{\mathrm{top}}}(v)=\langle h_{\mathrm{top}}|Y_{\mathrm{cyl}}(v,0)|h_{\mathrm{top}}\rangle$. The exponential map $z=e^w$ gives the stress tensor $\sum_n L_n e^{-nw}-c/24$. In its product with $Y_{\mathrm{cyl}}(v,0)$ between highest states, negative modes annihilate the bra. Commute each positive mode through the field: the contour kernel $e^{nw}$ gives $n^{i+1}L_i v/(i+1)!$ from the local pole $w^{-i-2}$, and translation invariance kills $i=-1$. For $\Re w>0$ the mode sum is
\begin{equation*}
  \sum_{n\ge 1} n^{i+1} e^{-nw} = (-\partial_w)^{i+1}(e^w - 1)^{-1}.
\end{equation*}
Expand $(e^w-1)^{-1}=\sum_{k\ge 0} B_k w^{k-1}/k!$, where $B_0=1$ and $B_k=-\sum_{j<k}\binom{k+1}{j}B_j/(k+1)$. The coefficient of $w^{j-2}$ uses $k=i+j$. Since $w/(e^w-1)+w/2$ is even, only even $k\ge 2$ contribute, so $\zeta(1-k)=-B_k/k$ gives
\begin{equation*}
  \begin{aligned}
    \ell_{h_{\mathrm{top}}}(L_{-j}v)
    &= \delta_{j2}(h_{\mathrm{top}} - c/24)\ell_{h_{\mathrm{top}}}(v)\\
    &\quad + \sum_{i\ge 0}\frac{(-1)^{j-2}\zeta(1-i-j)}{(j-2)!(i+1)!}
      \ell_{h_{\mathrm{top}}}(L_i v),\qquad j\ge 2.
  \end{aligned}
\end{equation*}
The sum stops at the level of $v$. Starting with $\ell_{h_{\mathrm{top}}}(\mathbf{1})=1$ and $\ell_{h_{\mathrm{top}}}(Dv)=0$ gives $\ell_{h_{\mathrm{top}}}([2,2])=h_{\mathrm{top}}^2-(c+2)h_{\mathrm{top}}/12+c(5c+22)/2880$ and the values below, with $q_{s,\phi}^{\mathrm{UV}}$ evaluated at $h_{\mathrm{top}}=h$. For either extension the zero mode preserves left weight, but the vacuum and perturbing lines map into modules starting at $h_W>0$ and $h_X>h$; both images vanish.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Theory & $s$ & $q_{s,0}^{\mathrm{UV}}$ & $q_{s,\phi}^{\mathrm{UV}}$ & $q_{s,\phi}^{\mathrm{UV}}-q_{s,0}^{\mathrm{UV}}$ \\
\midrule
$E_8$ & $7$ & $-236665/5184$ & $-400543/5184$ & $-27313/864$ \\
$E_8$ & $11$ & $5914848029/6082560$ & $8182459193/6082560$ & $62989199/168960$ \\
$E_8$ & $13$ & $5466424052425/26687232$ & $7128699947425/26687232$ & $69261495625/1111968$ \\
$E_7$ & $5$ & $-4403/38400$ & $-9227/38400$ & $-201/1600$ \\
$E_7$ & $7$ & $109596487/11059200$ & $211252327/11059200$ & $211783/23040$ \\
$E_6$ & $5$ & $-21/16$ & $-57/16$ & $-9/4$ \\
$E_6$ & $7$ & $16809/31360$ & $36569/31360$ & $247/392$ \\
$P$ & $5$ & $-89/600$ & $-341/600$ & $-21/50$ \\
$P$ & $7$ & $30173/10800$ & $64493/10800$ & $143/45$ \\
$E_6,\ W_5$ & $4$ & $0$ & $0$ & $0$ \\
$P,\ W_3$ & $4$ & $0$ & $0$ & $0$ \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{First excited levels.}
In magnetic Ising the perturbing primary $\sigma$ gives the simple first excitation. In $E_7$, $E_6$, and $P$ the perturbing primary $\phi$ is not the lightest non-vacuum primary. In $E_7$ the smallest non-vacuum value of $|(m+1)r-mu|$ is two. The $D_4$ spectra of $E_6$ and $P$~\cite{CIZ1987} restrict $r$ and $u$, respectively, to the exponents $1,3,3,5$. The same absolute value is then odd, with smallest non-vacuum value three; the repeated exponent gives two copies of the corresponding scalar primary. The off-diagonal pairs involving the vacuum have the other chiral weight $h_W$, and positive descendant levels add at least one to the energy. Thus the first levels have the weights and multiplicities below.

A Virasoro vacuum descendant acts identically on equivalent copies. Evaluating the recursion at the indicated $h_{\mathrm{top}}$ and subtracting its value at zero gives the two gaps $q_{s,\mathrm{first}}^{\mathrm{UV}}-q_{s,0}^{\mathrm{UV}}$:

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Theory & $(r,u)$ & $h_{\mathrm{top}}=\bar h_{\mathrm{top}}$ & Multiplicity & $s=5$ & $s=7$ \\
\midrule
$E_7$ & $(2,2)$ & $3/80$ & $1$ & $4257/12800$ & $-3900611/245760$ \\
$E_6$ & $(3,3)$ & $1/21$ & $2$ & $31/12$ & $-25727/31752$ \\
$P$ & $(2,3)$ & $1/15$ & $2$ & $217/900$ & $-715/162$ \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Extended zero modes.}
The primaries $(3,3)$ in $E_6$ and $(2,3)$ in $P$ are simple-current fixed points under $(r,u)\mapsto(m-r,u)$ up to field identification. On each highest-weight space the zero mode of $W$ has a nonzero matrix $Z_W$: if it vanished, all highest couplings in the unique fusion channel would vanish, hence so would every descendant coupling by Ward recursion, contradicting the identity channel of $WW$ by associativity. In $E_6$ the $T_5=W_5$ charge restricts to $Z_{W_5}$. In $P$ the recursion applies entrywise, with the $D^2 W_3$ term zero by translation invariance and only $i=0$ contributing in the sum for $L_{-2}W_3$; thus the $P$ charge of $T_5$ restricts to $(1/15-(4/5)/24-3/12)Z_{W_3}=(-13/60)Z_{W_3}$. Both spin-four blocks differ from the zero vacuum block.

The Ising energy primary $\varepsilon$ has $h_{\mathrm{top}}=1/2$:

\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
$s$ & $q_{s,\varepsilon}^{\mathrm{UV}}$ & $q_{s,\varepsilon}^{\mathrm{UV}}-q_{s,0}^{\mathrm{UV}}$ \\
\midrule
$7$ & $17046887/5184$ & $180037/54$ \\
$11$ & $93474478733/6082560$ & $608052991/42240$ \\
$13$ & $58041550657825/26687232$ & $2190630275225/1111968$ \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Absolute Divergence of the Naive Collision Integrals}\label{sec:divergence}

Let $m$ now count Ising spins approaching $T_8(0)$. From $\sigma\times\sigma=\mathbf{1}+\varepsilon$ and $\varepsilon\times\sigma=\sigma$, the lowest output dimension $d_m$ is zero for even $m$ and $1/8$ for odd $m$. Test against the vacuum for $m=2,4$ and against $\sigma(\infty)=\lim_{R\to\infty}|R|^{1/4}\sigma(R)$ for $m=3$. Write $F_m$ for this correlator and $G_m$ for the same correlator with $T_8$ omitted. Dilation gives $F_m(rw)=r^{-8-m/8+d_m}F_m(w)$, and including the $2m$ integration coordinates gives shell exponent $15m/8-8+d_m$.

To verify that the leading coefficients occur, use $G_2=|w_{12}|^{-1/4}$ and the critical four-spin expression
\begin{equation*}
  \begin{gathered}
    G_4 = \left(\frac{a+b+c}{2\sqrt{abc}}\right)^{1/2},\\
    (a,b,c) = (|w_{12}w_{34}|,\,|w_{13}w_{24}|,\,|w_{14}w_{23}|),\qquad
    w_{ij} = w_i - w_j.
  \end{gathered}
\end{equation*}
For $G_3$ the limit removes the factors involving $w_4$ from $a,b,c$. Deforming the $L_{-j}$ contour away from zero gives the negative sum of the residues of the stress tensor times $w^{1-j}$, hence
\begin{equation*}
  \mathcal{D}_j = \sum_{i=1}^m
  \left(\frac{j-1}{16 w_i^j} - w_i^{1-j}\partial_{w_i}\right).
\end{equation*}
Apply these operators in PBW order with the rightmost acting first. At real $w_i=i$ keep the conjugates fixed and put $w_i=i+x_i$. Each distance becomes $|i-j|(1+(x_i-x_j)/(i-j))^{1/2}$. For any power $U^\nu$ divide by its constant term and expand $\sum_{k=0}^3\binom{\nu}{k}(U/U(0)-1)^k$; degree three suffices because the longest word has three derivatives. For each word take the constant term after acting on $G_m/G_m(0)$, where zero denotes zero increments.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Word & $m=2$ & $m=3$ & $m=4$ \\
\midrule
$[8]$ & $1291/4096$ & $10126183/26873856$ & $2308704067/6879707136$ \\
$[6,2]$ & $4265/65536$ & $47121109/429981696$ & $8339811529/110075314176$ \\
$[5,3]$ & $913/4096$ & $17312869/53747712$ & $860185291/3439853568$ \\
$[4,4]$ & $31761/65536$ & $92248675/143327232$ & $19489061035/36691771392$ \\
$[4,2,2]$ & $313335/1048576$ & $987589985/2293235712$ & $195470679605/587068342272$ \\
\midrule
$F_m/G_m$ & $-6321/4096$ & $-2771430235/8957952$ & $-35745042235/2293235712$ \\
Shell exponent & $-17/4$ & $-9/4$ & $-1/2$ \\
\bottomrule
\end{tabular}
\end{center}

The ratio is the dot product with the $T_8$ row of Appendix~\ref{app:currents} (see also the inset of Figure~\ref{fig:point-splitting} and the verification record in Appendix~\ref{app:certificates}). Continuity gives a separated neighborhood $S$ of positive volume on which $|F_m|$ has a positive lower bound. Choose the ratio of extreme configuration radii below two. The sets $2^{-k}S$ are disjoint, and the integral of $|F_m|$ over each is the positive integral over $S$ times $2^{-k(15m/8-8+d_m)}$. Their sum diverges in all three cases. Thus an integrable majorant for the unprojected cutoffs is impossible by Fatou's lemma, and absolute Fubini interchange is unavailable.

\subsection{Universal Circular Point-Splitting}\label{sec:circular-ps}

Let $\phi$ be any local scalar primary with $0<\Delta<1$ in unitary radial quantization. Take any integer $s\ge 1$ and a chiral $T_{s+1}$ satisfying $B_s=Dt_{s-1}$ as in~\eqref{eq:1.9}. The argument covers general vacuum-module currents with this pole identity, without a quasiprimary hypothesis. Put
\begin{equation*}
  H = L_0 + \bar L_0,\quad A = 1 + H,\quad J = L_0 - \bar L_0,\quad
  \Pi_s = \mathbf{1}_{\{s\}}(J),\quad p = \Delta/2 < 1/2.
\end{equation*}
Write $\mathcal{H}_q$ for the completion of finite-energy vectors in $\|A^q\cdot\|$, so $\mathscr{H}_{\mathrm{CFT}}=\mathcal{H}=\mathcal{H}_0$. Assume the angular form bound
\begin{equation*}
  V_f = \int_0^{2\pi} f(\theta)\phi(e^{i\theta})\,d\theta,\qquad
  \|A^{-p} V_f A^{-p}\| \le C\|f\|_\infty
\end{equation*}
for bounded cutoffs (established for the minimal-model families in Theorem~\ref{thm:energy-domains}, Section~\ref{sec:thm1}, and~\eqref{eq:3.2}), together with a bounded exterior functional on $\mathcal{H}_p$ at fixed radius, locally uniformly away from other insertions. These are the analytic inputs. The restriction on $\Delta$ ensures time integrability. The argument covers $\Delta=1/2$ in any rational theory satisfying these estimates and the stated collision assumptions; no scalar Virasoro primary of a unitary minimal model realizes that value, since $h=1/4$ would require $((m+1)r-mu)^2=m(m+1)+1$, strictly between $m^2$ and $(m+1)^2$.

\paragraph{Radial evolution.}
In logarithmic radius $u=\log r$, the area factor and primary scaling give $g e^{yu}V\,du$, where $V=V_1$ commutes with $J$. Let $U_s(t,a)$ be the time-ordered evolution generated by $-H+g e^{yu}V$ on spin $s\ge 0$, with $a<t\le b=\log R$. Write $\beta=2p$ and $k(v)=1+v^{-\beta}$. On $H\ge l\ge 0$,
\begin{equation*}
  \|e^{-vH}\|_{-p\to p} \le C_l e^{-lv} k(v)
\end{equation*}
by maximizing $(1+l+x)^\beta e^{-vx}$ over $x\ge 0$. In particular $H\ge |J|$ permits $l=s$.

In the $n$-th Dyson term take $t>u_1>\cdots>u_n>a$, and set $v_i=u_i-u_{i+1}$ with $u_0=t$ and $u_{n+1}=a$. With $L=t-a$, the norm after removing $C'_s e^{-sL}(C'_s |g| e^{yb}\|V\|_{p\to -p})^n$ is bounded by
\begin{equation*}
  \int_{\sum v_i = L}\prod_{i=0}^n k(v_i)
  \exp\!\left[-y\sum_{i=0}^{n-1}(n-i)v_i\right]dv_0\cdots dv_{n-1}.
\end{equation*}
Indeed $\sum_{j=1}^n(t-u_j)=\sum_{i<n}(n-i)v_i$. Split according to the largest gap $v_m$, eliminate it with unit Jacobian, and bound $k(v_m)\le (n+1)^\beta k(L)$. If $m<n$, replace $v_m$ in the exponential by the smaller $v_n$. The remaining gaps now carry the rates $yj$ ($1\le j\le n$), each once. Extending their ranges to the positive half-line gives
\begin{equation*}
  \int_0^\infty k(v)e^{-yjv}\,dv
  = (yj)^{-1} + \Gamma(1-\beta)(yj)^{\beta-1}
  \le C j^{\beta-1}.
\end{equation*}
Thus the integral is at most $(n+1)^{1+\beta}k(L)C^n/(n!)^{1-\beta}$. Summation converges locally uniformly in complex $g$ and gives
\begin{equation*}
  \|U_s(t,a)\|_{-p\to p} \le \mathcal{C}_s(1+(t-a)^{-2p})e^{-s(t-a)}.
\end{equation*}
The same argument with $l=0$ allows bounded time-dependent angular cutoffs. For separated endpoints rescale the time simplex to a fixed simplex. At fixed positive propagation gaps, consider uniformly bounded measurable sources converging almost everywhere in the rescaled variables, as for moving piecewise constant cutoffs. Truncate on both sides of each angular insertion to $H\le N$. Dominated convergence in the angle gives convergence of every finite matrix element for almost every ordered time tuple. At each positive gap $v$ the heat factor is compact in the rational theories here; in particular,
\begin{equation*}
  \bigl\|\mathbf{1}_{\{H>N\}} e^{-vH}\bigr\|_{-p\to p}
  \le \sup_{E>N}(1+E)^{2p}e^{-vE} \longrightarrow 0.
\end{equation*}
Splitting the gaps on either side of each insertion removes the truncations in norm by the uniform angular form bound. The integrable products of $k(v_i)$ then control arbitrarily small gaps, and the summable Dyson bounds give norm continuity. This argument needs no convergence of a moving jump in angular supremum norm. For a fixed bounded source, continuity in separated endpoints alone also follows by keeping the insertion times fixed, discarding gaps below a small threshold using the same majorant, and using heat norm continuity on the remaining gaps.

\paragraph{Moving the hole.}
Take $B_R(z)$ inside the constant-coupling region $\Lambda$, separated from the exterior insertions $\mathcal{O}$, as illustrated in Figure~\ref{fig:point-splitting}. Define
\begin{equation*}
  M_\epsilon(z) = \int_\Lambda \mathbf{1}_{\{|w-z|>\epsilon\}}\phi(w)\,d^2w,\qquad
  F_X^\epsilon(z) = \langle X(z) e^{g M_\epsilon(z)}\mathcal{O}\rangle_0.
\end{equation*}
Use radial ordering for the exponential, and write $I_X(\theta)$ for the same expectation with $\phi(z+\epsilon e^{i\theta})$ inserted on the inner boundary. For $w-z=re^{i\theta}$, the derivatives $\bar\partial_z$ and $\partial_z$ of the indicator are $-\tfrac{1}{2}e^{\pm i\theta}\delta(r-\epsilon)$, respectively. Chirality and translation therefore give
\begin{equation*}
  \bar\partial F_T^\epsilon = -\frac{g\epsilon}{2}\int e^{i\theta} I_T(\theta)\,d\theta,\qquad
  \partial F_t^\epsilon = F_{Dt}^\epsilon - \frac{g\epsilon}{2}\int e^{-i\theta} I_t(\theta)\,d\theta.
\end{equation*}

Fix $\epsilon>0$ and vary the center by a distance $|\tau|$ in fixed radial coordinates. The changed cutoff occupies a time interval of width $O_\epsilon(|\tau|)$ between fixed, separated test circles. Expand in the difference of the two interactions between the original propagators. With $j\ge 1$ changes, the first time integration contributes $O_\epsilon(|\tau|)$ and the $j-1$ gap integrals contribute at most $(C_\epsilon|\tau|^{1-\beta})^{j-1}$ by integrating $k$. Thus terms with two or more changes sum to $O_\epsilon(|\tau|^{2-\beta})$, and only the linear term survives differentiation. First freeze its two original propagators at the boundary; their gaps to the test circles stay positive, so the continuity just proved and the uniform angular bound make the integrated error $o(|\tau|)$. For a displacement $\tau a$ with $|a|=1$, the signed area per unit angle satisfies
\begin{equation*}
  \frac{1}{\tau}\int_0^\infty
  \bigl(\mathbf{1}_{\{|re^{i\theta}-\tau a|>\epsilon\}}
    - \mathbf{1}_{\{r>\epsilon\}}\bigr)r\,dr
  = -\epsilon\Re(ae^{-i\theta}) + O_\epsilon(|\tau|).
\end{equation*}
Indeed the moving endpoint is $\epsilon+\tau\Re(ae^{-i\theta})+O_\epsilon(\tau^2)$ uniformly in angle. Now apply the $L^\infty$ angular bound to this integrated normal velocity, obtaining the two indicated complex derivatives. The field inside the free inner disk differentiates by the ordinary translation Ward identity.

For spin $j$ of $X$, rotation of the boundary field on $X$ gives $e^{i\theta(J-j)}\phi(1)X$. Multiplication by $e^{i\theta}$ for $j=s+1$ or $e^{-i\theta}$ for $j=s-1$ thus gives the same normalized average $\Pi_s\phi(1)X$, denoting a Fourier component in $\mathcal{H}_{-p}$; no symmetry of the exterior is required.

Before translation, $T(-u)\phi$ has right weight $h$ by chirality. Locality gives integer powers starting no lower than $-d$, since the next pole would give left weight $h-1<0$. Translation gives right weights $h+q$ ($q\in\mathbb{Z}_{\ge 0}$), and at spin $s$ this gives $H=s+\Delta+2q$. In the reversed expansion
\begin{equation*}
  \phi(u)T(0) = e^{uD + \bar u\bar L_{-1}}
  \left(\sum_{k=1}^d (-u)^{-k}A_k + O(u^0)\right),
\end{equation*}
the $q=0$ term of this spin has powers $u^{-1}\bar u^0$, with coefficient $\sum_k (-1)^k D^{k-1}A_k/(k-1)!=-B_s$. Orthogonality of different energies persists in the $A^{-p}$ norm, and for the second product $H\ge |J|$ suffices. Hence
\begin{equation*}
  \begin{aligned}
    \Pi_s\phi(1)T_{s+1} &= -Dt_{s-1} + \eta_s, &\qquad H|_{\eta_s} &\ge s+\Delta+2,\\
    \Pi_s\phi(1)t_{s-1} &= \xi_s, &\qquad H|_{\xi_s} &\ge s,
  \end{aligned}
\end{equation*}
where the inequalities specify spectral support.

Set $a=\log\epsilon$ and let $\mathcal{L}_\epsilon(v)$ pair $U_s(b,a)v$ with the exterior. Scaling the boundary product contributes $\epsilon^{-\Delta_X-\Delta}$, with $\Delta_T=s+1$ and $\Delta_t=s-1+\Delta$. Including the boundary length, the term from $-Dt$ is $+\pi g\epsilon^{-s-\Delta}\mathcal{L}_\epsilon(Dt)=\pi g F_{Dt}^\epsilon$. It cancels exactly, leaving
\begin{equation*}
  \mathcal{W}_\epsilon := \bar\partial F_T^\epsilon - \pi g\,\partial F_t^\epsilon
  = -\pi g\epsilon^{-s-\Delta}\mathcal{L}_\epsilon(\eta_s)
    + \pi^2 g^2 \epsilon^{-s+2-2\Delta}\mathcal{L}_\epsilon(\xi_s).
\end{equation*}

\paragraph{First interaction and local limits.}
For $L=b-a\ge 1$, the propagator bound gives $\mathcal{L}_\epsilon(\xi_s)=O(\epsilon^s)$. For $\eta_s$ isolate the earliest interaction:
\begin{equation*}
  U_s(b,a)\eta_s = e^{-LH}\eta_s
  + g\int_0^L U_s(b,a+v)e^{y(a+v)} V e^{-vH}\eta_s\,dv.
\end{equation*}
Use the stronger free threshold up to that interaction. The norm in $\mathcal{H}_p$ is at most
\begin{equation*}
  C\left[e^{-(s+\Delta+2)L}
    + e^{-sL}\epsilon^y\int_0^L k(L-v)k(v)e^{-2\Delta v}\,dv\right],
\end{equation*}
since $y-\Delta-2=-2\Delta$. On the first half the first factor $k$ is bounded and the remaining integral converges on the half-line; on the second half $k(v)$ is bounded and the integral is $O(e^{-\Delta L}(L+L^{1-\beta}))$. Thus $\mathcal{L}_\epsilon(\eta_s)=O(\epsilon^{s+y})$. Both errors are $O(\epsilon^{2-2\Delta})$, uniformly on bounded coupling sets with bounded exterior norms, proving~\eqref{eq:1.10}. The exponents are $7/4$, $8/5$, $10/7$, and $2/5$ in the order of Table~\ref{tab:models}.

For a finite-energy field of dimension $\Delta_X$ and spin $j\ge 0$, the same decomposition gives
\begin{equation*}
  e^{-a\Delta_X} U_j(b,a)X = e^{-b\Delta_X}X
  + g\int_a^b e^{(y-\Delta_X)u} U_j(b,u) V X\,du.
\end{equation*}
The upper endpoint is integrable by $2p<1$, and at the lower end the norm is $O(e^{(y+j-\Delta_X)u})$. The margins are $y>0$ for $T$ and $y-\Delta=2-2\Delta>0$ for $t$. Both local insertions converge in $\mathcal{H}_p$ at the outer circle, and local uniformity permits distributional differentiation of their limits. Consequently $\bar\partial T_{s+1}=g\,\partial\Theta_{s-1}$ in separated tilted correlations.

\subsection{Closed Form and Sharpness of the Second-Order Coefficient}\label{sec:sharpness}

For a quasiprimary density $T_{s+1}\in\ker L_1$ satisfying~\eqref{eq:1.9} with odd $s>1$, $a_s\ne 0$, and $c_\phi=1$, take the disk of radius $R$ (denoted $\rho$ in~\eqref{eq:1.11}) centered at zero with exterior bra $\langle 0|L_s$. Keep this plane bra fixed as $R$ varies. On a state rescaled from the outer circle to the unit circle it acts as $\langle 0|L_s R^H = R^s\langle 0|L_s$. Define $K_s$ by
\begin{equation*}
  [g^2]\mathcal{W}_\epsilon = \pi^2\epsilon^{2-2\Delta} K_s + O_R(\epsilon^2).
\end{equation*}
Put $\alpha=1-\Delta$, $b=d-\Delta=s+\alpha$, and $g_n(x)=(-1)^n\binom{x}{n}$. For vacuum descendants $L_s T=0$ since $V_{0,1}=0$. More generally a chiral weight-one output is primary since its $L_1$ image pairs with $D|0\rangle=0$, and its three-point function with identical scalars vanishes by exchange; this disposes of the $L_s T$ term. The quasiprimary condition is needed separately for the globally covariant three-point function of Section~\ref{sec:exact-currents},
\begin{equation*}
  F = \langle 0|\phi(v)\phi(u)|T\rangle
  = a_s(v-u)^d |v-u|^{-2\Delta}/(u^d v^d).
\end{equation*}
Commuting $L_s$ through both scalars therefore gives
\begin{equation*}
  \begin{aligned}
    \langle 0|L_s\phi(v)\phi(u)|T\rangle
    &= \sum_{x=u,v}(x^{s+1}\partial_x + dh x^s)F \\
    &= F\left[d(h-1)(u^s+v^s) + b\frac{v^{s+1}-u^{s+1}}{v-u}\right]
     = F\sum_{j=0}^s c_j u^j v^{s-j}.
  \end{aligned}
\end{equation*}
Thus $c_0=c_s=(s-1)h$, and $c_j=b$ inside. For $|u|=\epsilon<|v|=r$,
\begin{equation*}
  F = a_s u^{-d} r^{-2\Delta}(1-u/v)^b (1-\bar u/\bar v)^{-\Delta}.
\end{equation*}
An antiholomorphic power $n$ and holomorphic power $l$ survive the first boundary average precisely when $1-d+j+l-n=0$; the $v$ angle then cancels as well. Including the factor $\epsilon$, the surviving radial factor is $\epsilon^{2n}r^{-2\Delta-2n}$, with coefficient
\begin{equation*}
  d_n = a_s g_n(-\Delta)\sum_{j=0}^s c_j g_{s+n-j}(b).
\end{equation*}
The two choices of boundary insertion cancel $2!$, and the $n=0$ term cancels the field derivative by the reversed product. The factor $-1/2$ and both angle integrals give $-2\pi^2\sum_{n\ge 1}d_n\epsilon^{2n}\int_\epsilon^R r^{1-2\Delta-2n}\,dr$ at order $g^2$. The second boundary contributes $\pi^2\epsilon^{2\alpha}E$, where $L_s t=0$ by negative output weight and
\begin{equation*}
  E = \langle 0|L_s\phi(1)|t\rangle
  = (dh - 2h - s + 1)f(t) = (s-1)(h-1)f(t).
\end{equation*}
Evaluating the integral gives
\begin{equation*}
  K_s = E - \sum_{n\ge 1}\frac{d_n}{n-\alpha}.
\end{equation*}
Indeed the upper endpoint contributes $\pi^2 R^{2\alpha}\sum_{n\ge 1}d_n(\epsilon/R)^{2n}/(n-\alpha)=O_R(\epsilon^2)$. The recurrence $g_{n+1}(x)/g_n(x)=(n-x)/(n+1)$ gives $g_n(x)=O(n^{-1-x})$ by summing logarithms on the tail, so the integrated series converges absolutely. The expansion first holds with strictly separated radii, and the omitted endpoint region tends to zero since the scalar singularity $|v-u|^{-2\Delta}$ is locally integrable.

\paragraph{Antisymmetric Vandermonde sum.}
Cancelling factors gives $g_n(-\Delta)/(n-\alpha)=-g_n(\alpha)/\alpha$, including $n=0$. For $0\le l\le s$,
\begin{equation*}
  \begin{aligned}
    S_l &= \sum_{n\ge 0} g_n(\alpha)g_{n+l}(b)
      = g_l(b)\,{}_2F_1(-\alpha,l-b;l+1;1) \\
      &= \frac{(-1)^l\Gamma(1+\alpha+b)}{\Gamma(1+\alpha+l)\Gamma(1+b-l)}.
  \end{aligned}
\end{equation*}
The ratio of successive summands is $(n-\alpha)(n+l-b)/((n+1)(n+l+1))$, and Gauss summation~\cite{DLMF15} applies with excess $1+\alpha+b>0$. Replacing $l$ by $s-l$ exchanges the denominator factors and reverses the sign. Since $c_j=c_{s-j}$,
\begin{equation*}
  \sum_{n\ge 0}\frac{d_n}{n-\alpha}
  = -\frac{a_s}{\alpha}\sum_{j=0}^s c_j S_{s-j} = 0,\qquad
  K_s = E - \frac{d_0}{1-\Delta}.
\end{equation*}

To remove all descendant coordinates, take $v=1$ in $F$. The coefficient of $u^{-1}\bar u^0$ is both $a_s g_s(b)$ and $-f(Dt)=-(s-1+2h)f(t)$. Put $G=g_s(b)$. Pascal's identity telescopes to $\sum_{l=0}^s g_l(b)=g_s(b-1)=\alpha G/b$. Separating the two endpoint corrections gives
\begin{equation*}
  d_0 = a_s\bigl\{\alpha G + d(h-1)(1+G)\bigr\},\qquad
  E = \frac{a_s(s-1)(1-h)G}{s-1+2h}.
\end{equation*}
Since $(s-1)(1-h)-(s-1+2h)=-dh$, substitution yields
\begin{equation*}
  K_s = \frac{a_s(s+1)}{1-2h}
  \left[(1-h) + \frac{(s-1)(1-h)+h}{s-1+2h}(-1)^s\binom{s+1-2h}{s}\right],
\end{equation*}
which is~\eqref{eq:1.11}. For every odd $s>1$ and $0<h<1/2$,
\begin{equation*}
  -G = \prod_{j=1}^s(1+\alpha/j) > 1 + \alpha
  > 1 + \frac{h\alpha}{(s-1)(1-h)+h}
  = \frac{(1-h)(s-1+2h)}{(s-1)(1-h)+h}.
\end{equation*}
The first inequality uses the factors after $j=1$, and the second uses $(s-1)(1-h)>0$. Thus under the hypotheses of this subsection $K_s/a_s$ is a strictly negative rational function of $h$ on $0<h<1/2$, as displayed in Figure~\ref{fig:point-splitting}. The two boundary contributions give the following exact values:

\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.6}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Theory & $s$ & $d_0$ & $E$ & $K_s$ \\
\midrule
$E_8$ & $7$ & $-\frac{59517449957385}{4294967296}$ & $\frac{1251809269425}{536870912}$ & $\frac{304821941265}{16777216}$ \\
$E_8$ & $11$ & $\frac{27541196064274448524815}{9007199254740992}$ & $-\frac{348374412382630008375}{1125899906842624}$ & $-\frac{267676937062079094495}{70368744177664}$ \\
$E_8$ & $13$ & $-\frac{283440345088056416447253885}{144115188075855872}$ & $\frac{2987932636542472842357225}{18014398509481984}$ & $\frac{10869852626566204512276945}{4503599627370496}$ \\
$E_7$ & $5$ & $\frac{3524769}{1953125}$ & $-\frac{178524}{390625}$ & $-\frac{847773}{312500}$ \\
$E_7$ & $7$ & $\frac{79097449158}{48828125}$ & $-\frac{2692722123}{9765625}$ & $-\frac{1797366753}{781250}$ \\
$E_6$ & $5$ & $\frac{42491880}{823543}$ & $-\frac{1564992}{117649}$ & $-\frac{1437624}{16807}$ \\
$E_6$ & $7$ & $\frac{172777994160}{1977326743}$ & $-\frac{4287900240}{282475249}$ & $-\frac{5549071296}{40353607}$ \\
$P$ & $5$ & $\frac{35095608}{1953125}$ & $-\frac{3315312}{390625}$ & $-\frac{7682184}{78125}$ \\
$P$ & $7$ & $\frac{70732975488}{48828125}$ & $-\frac{4504211712}{9765625}$ & $-\frac{3009487488}{390625}$ \\
\bottomrule
\end{tabular}
\end{center}

These nonzero coefficients make the four powers sharp at second order and for any uniform bound controlling that Taylor coefficient, by Cauchy's formula on a fixed coupling circle. A lower bound at each fixed nonzero coupling would require control of higher orders.

The extended spin-four density in $E_6$ lies outside this sign statement. Here $L_4 W_5=0$ and the diagonal three-point function vanishes; the second boundary vanishes by $\langle\phi X\rangle=0$. Thus $C_4=K_{E_6,4}=q_{4,\phi}^{\mathrm{UV}}=0$ despite the mixed residue $-8$. In fact a second-order local output of dimension $H_{\mathrm{out}}$ scales with power $2y-(s+2)+H_{\mathrm{out}}$, so equality to $10/7$ at spin four forces weights $(4,0)$. The left fusion $(5,2)\times(1,2)=(5,1)+(5,3)$ starts at $5$ and $12/7$, neither of which reaches $4$ at a nonnegative integer level. The sharp $E_6$ tests come from spins five and seven. This completes the proof of the assertions in Section~\ref{sec:thm3}.

\section{Cylinder Integrability and Analytic Charge Gaps}\label{sec:thm4}

\paragraph{Proof strategy.}
Under the unitary local ADE full field algebra realization hypotheses of Section~\ref{sec:inputs}A, we prove Theorem~\ref{thm:cylinder} on $S^1_R$ by establishing sourced cylinder propagation, collar chart deformations, exterior one- and two-hole bounds, and the flat Ward identity on a dense history domain $\mathcal{D}$ (Sections~\ref{sec:sourced-prop}--\ref{sec:histories}), and then reducing closed symmetric graphs to finite-dimensional energy eigenspaces via the heat semigroup (Section~\ref{sec:finite-block}).
The logical dependency within this section is strictly acyclic: the critical affine, branching, collision, and empty-annulus bounds of Section~\ref{sec:several-disks} rely solely on critical CFT data and are logically independent of Sections~\ref{sec:sourced-prop}--\ref{sec:finite-block} that invoke them, while only the final radial recursion~\eqref{eq:6.7} in Section~\ref{sec:several-disks} uses~\eqref{eq:6.2} from Section~\ref{sec:sourced-prop} and feeds forward into the exact local primitives and period-commutation proof of Section~\ref{sec:local-primitives}.
Combining finite-block reduction with exactness of the local variations $\delta_s^{\mathrm{cyl}}\omega_{\pm r}$ yields essential self-adjointness on $\mathcal{D}$ and strong commutativity with $H_R$ and $P_R$ for all verified charges---including mutual commutativity of the eight-operator magnetic Ising family~\eqref{eq:1.12}, same-chirality spin-$5,7$ pairs in $E_7$, $E_6$, and $P$, and both Potts spin-four charges with energy and momentum---after which Section~\ref{sec:charge-gaps} constructs local real-analytic orthonormal cluster frames to establish real-analytic charge matrices, real-analytic eigenvalues along isolated simple energy branches, and persistent short-circle charge gaps~\eqref{eq:1.13}.

\subsection{Sourced Propagation and Coordinate Collars}\label{sec:sourced-prop}

Use $w=\tau+ix$ with $x\sim x+R$, $\kappa=2\pi/R$, and $z=e^{\kappa w}$, and set
\begin{equation*}
  \begin{gathered}
    H = L_0 + \bar L_0,\quad J = L_0 - \bar L_0,\quad A = 1 + H,\quad
    \Pi_s = \mathbf{1}_{\{s\}}(J),\\
    V_f = \int_{-\pi}^{\pi} f(\theta)\phi_\theta\,d\theta,\qquad V = V_1.
  \end{gathered}
\end{equation*}
For $k\in\mathbb{Z}$ use the Fourier convention
\begin{equation*}
  V[k] = V_{e^{ik\theta}} = \int_{-\pi}^{\pi} e^{ik\theta}\phi_\theta\,d\theta,\qquad
  V[0] = V.
\end{equation*}
By rotation covariance $V[k]$ maps spin $j$ to spin $j-k$, so the boundary term for $\partial$ uses $V[-1]$ and that for $\bar\partial$ uses $V[+1]$.

For the real scalar $\phi_\theta=\phi(e^{i\theta})$ the pairs $(c,\Delta)$ in theorem order are $(1/2,1/8)$, $(7/10,1/5)$, $(6/7,2/7)$, and $(4/5,4/5)$. Put
\begin{equation*}
  y = 2 - \Delta,\quad g = -h_0,\quad \lambda = h_0\kappa^{-y},\qquad
  H_R = \kappa(H - c/12 + \lambda V),\quad P_R = \kappa J.
\end{equation*}
Here $\lambda$ multiplies the angular integral. A coefficient $g_{\mathrm{av}}$ of the average $V/(2\pi)$ in the dimensionless Hamiltonian obeys $g_{\mathrm{av}}=2\pi\lambda$; thus at $R=2\pi$, $g_{\mathrm{av}}=1/2$ corresponds to $\lambda=h_0=1/(4\pi)$ and Euclidean $g=-1/(4\pi)$.

Write $\mathcal{H}_q$ for the completion of the finite-energy vectors $\mathcal{F}_{\mathrm{fin}}$ in $\|A^q\cdot\|$, with $\mathscr{H}_{\mathrm{CFT}}=\mathcal{H}=\mathcal{H}_0$. We use the pole identity~\eqref{eq:1.9}, proved for the listed densities in Section~\ref{sec:exact-currents} and Appendix~\ref{app:currents}. We assume unitary critical sphere factorization, convergent operator products~\cite{Huang2005,HuangKong2007}, Ward covariance, and the bounds (supplied by Theorem~\ref{thm:energy-domains} and~\eqref{eq:3.2})
\begin{equation}\label{eq:6.1}
  \|V_f\|_{p\to -p} \le C\|f\|_\infty,\qquad
  \|P_{\le N}\phi_\theta P_{\le N}\| \le C(1+N)^\Delta,\qquad
  \Delta/2 < p < 1/2,
\end{equation}
with $H$-cutoffs $P_{\le N}$.

Since $\phi_{\mathrm{cyl}}=\kappa^\Delta\phi_\theta$ at zero time, $g\,d^2w$ gives source $-\lambda$ in time $\kappa\tau$. Insert $V_{b(t)}$ for a bounded measurable source $b(t,\theta)$ between free heat kernels, later factors on the left. By spectral maximization a gap $l\le L$ costs $C_L l^{-2p}$ internally and $C_L l^{-p}$ at either end. Integrating the $n+1$ gaps of sum $T\le L$ by successive beta integrals bounds order $n\ge 1$ by
\begin{equation}\label{eq:6.2}
  C_L^{n+1}\|b\|_\infty^n
  \frac{\Gamma(1-p)^2\Gamma(1-2p)^{n-1} T^{n(1-2p)}}{\Gamma(1+n(1-2p))}.
\end{equation}
At fixed positive propagation gaps, truncate on both sides of every angular insertion, replacing $V_{b(t)}$ by $P_{\le N} V_{b(t)} P_{\le N}$; this gives measurable finite matrix elements. For uniformly bounded measurable sources converging almost everywhere, including piecewise constant cutoffs with moving boundaries, dominated convergence in angle gives convergence of these entries at almost every ordered time tuple. Split each gap to place heat factors on both sides of the insertion. Heat compactness and~\eqref{eq:6.1} remove the truncations in norm at these positive gaps, uniformly for bounded sources. The integrable gap majorants of~\eqref{eq:6.2} then permit passage to the limit on the full simplex and summation over orders. The same argument after rescaling the simplex gives continuity for separated endpoints when the rescaled sources converge almost everywhere. In the linear term for a moving boundary one first freezes the separated propagators on the two sides and then applies~\eqref{eq:6.1} to the integrated normal velocity, as in Section~\ref{sec:circular-ps}. No angular supremum norm continuity of a moving cutoff is needed. Propagation is entire in source parameters by~\eqref{eq:6.2} and composes by splitting simplices.

Since $u^{2p}\le\epsilon u+C_\epsilon$, the KLMN theorem~\cite{ReedSimonII} gives a closed semibounded form on $\mathcal{H}_{1/2}$, compactly embedded by finite level multiplicity. The cutoff form error in $1/2\to -1/2$ norm is $O((1+N)^{p-1/2})$ by estimating each omitted tail in~\eqref{eq:6.1}. A common shift makes the forms uniformly coercive. The inverse difference identity gives norm resolvent convergence, hence heat convergence by polynomial approximation in the shifted inverse. Bounded perturbation theory gives the cutoff series, so~\eqref{eq:6.2} with $b=-\lambda$ and factor $e^{Tc/12}$ gives $e^{-tH_R}$ at $t=T/\kappa$. Any Kato--Rellich realization~\cite{Kato1976,ReedSimonII} agrees by form uniqueness, and rotational invariance gives spectral commutation with $P_R$.

In $\xi=(z e^{-\kappa w_0}-1)/\kappa$, take $r_t=\rho e^t$ for $0\le t\le 1$, with smooth cutoff $\chi_0$ equal to one near zero and zero near one. Set
\begin{equation}\label{eq:6.3}
  F_t(u) = r_t u + \nu\chi_0(t)\left(\frac{e^{\kappa r_t u}-1}{\kappa} - r_t u\right),\qquad
  v_t = \dot F_t/F'_t = u + \sum_{k>0} v_k u^{k+1}.
\end{equation}
As $\nu$ runs from zero to one the inner chart changes from round in $z$ to round in $w$. On $|u|\le 2$, $|\nu|<2$, one has $F'_t/r_t=1+O(\kappa\rho)$, giving injectivity by chord integration and $|v_k|\le C\kappa\rho\, 2^{-k}$ by Cauchy's formula. For small $\rho$ the normal speed $|F'_t|\Re(v_t/u)$ is positive on the circle.

Let $\Gamma$ act on centered germs with $\Gamma(au)=a^{L_0}\bar a^{\bar L_0}$. The inverse step is $u-dt\,v_t(u)$. Nonnegative modes preserve finite cutoffs and have no central cocycle, so
\begin{equation}\label{eq:6.4}
  K(t,s) = \Gamma(F_t^{-1}F_s),\qquad
  \partial_t K = -\left(H + \sum_{k>0}(v_k L_k + \bar v_k \bar L_k)\right)K.
\end{equation}
Continue barred coefficients analytically from real $\nu$. For $k>0$ the squared norm $b(E)$ of $L_k$ at weight $E$ vanishes below $k$. Adjointness and the commutator give $b(E)\le b(E-k)+2k(E-k)+c(k^3-k)/12$ when the target exists. Summing at most $E/k$ steps and commuting once for $L_{-k}$ gives by orthogonality $\|L_{\pm k}v\|\le C(1+k)^2\|(1+L_0)v\|$, hence $\|A^{-1/2}L_k A^{-1/2}\|\le C(1+k)^3$ since the shifted energy ratio is at most $1+k$.

Conjugating $L_k$ by $A^{-q'}$ adds an error of norm at most $C_{q'}(1+k)^{q'+4}$: the extra multiplier at energy $E\ge k$ is $(1+k/(1+E-k))^{q'}-1$, bounded by $C_{q'}(1+k)^{q'}k/(1+E-k)$. In the equation for $Y=e^{(t-s)H/2}A^{-q'}KA^{q'}v$, each lowering mode gains $e^{-k(t-s)/2}$. For small $\rho$ the mode forms cost at most $\langle Y,AY\rangle/4$ and the errors $C_{q'}\|Y\|^2$. The remaining generator $-H/2$ thus gives $(\|Y\|^2)'\le C'_{q'}\|Y\|^2$. Gronwall's inequality and spectral maximization give by completion
\begin{equation}\label{eq:6.5}
  \|A^q K(t,s) A^{q'}\| \le C_{q,q'}(t-s)^{-q-q'} \qquad (q,q'\ge 0).
\end{equation}

For plane source $b$ set $b_t=b(F_t)|F'_t|^y\Re(v_t/u)$ on the circle, combining the area Jacobian $|F'_t|^2\Re(v_t/u)$ with primary weight $|F'_t|^{-\Delta}$. The critical insertion integral on the swept collar in its two charts is
\begin{equation}\label{eq:6.6}
  \mathcal{C}_b(t,s) = \sum_{n\ge 0}\int_{s<t_1<\cdots<t_n<t}
  K(t,t_n)V_{b_{t_n}}\cdots K(t_2,t_1)V_{b_{t_1}}K(t_1,s)\,d^n t,
\end{equation}
with empty term $K(t,s)$.

Fix strictly ordered times and angles before varying $\nu$, removing the measurable source and Jacobian. Separation gives a real-analytic geometric correlator between finite caps. For the operator product split every positive gap, including both end gaps, in half and apply~\eqref{eq:6.5} with powers exceeding the polynomial point bound; one extra power makes each cutoff tail $O(N^{-1})$ locally uniformly in complex $\nu$. At zero the charts are concentric. For this configuration choose disjoint thin annuli about its circles strictly inside the neighboring gaps; for sufficiently small $|\nu|$ the deformed circles stay in these annuli. In these margins chart differentiation inserts a stress contour with vector field $(\partial_\nu F_t)/F'_t$. Its modes differentiate the germs in~\eqref{eq:6.4}, and crossing a primary with vector field $v$ gives $v\partial+(\Delta/2)v'$ and the barred term, exactly differentiating its position and primary factors. Internal boundary terms cancel by opposite orientations. Iteration gives matching Taylor coefficients at zero, and analyticity continues equality to one. Only the initial deformation interval depends on the smallest gap; the simplex stays intact. Restore the source, integrate angles first, and apply~\eqref{eq:6.1}, \eqref{eq:6.5}, and~\eqref{eq:6.2}, proving~\eqref{eq:6.6}. For the collar propagators the same cutoff argument at fixed positive gaps follows from~\eqref{eq:6.5} with one extra power for the tails, followed by integration with the majorants of~\eqref{eq:6.2}.

\subsection{Exterior Bounds}\label{sec:exterior-bounds}

Cap both ends with finite-energy states; the plane source then avoids $0$ and $\infty$. After~\eqref{eq:6.6}, inversion of one round hole gives a disk with a source-free neighborhood at its center. For two holes normalize centers to $0,d$ and radii to $a,b$ with $d>a+b$, and set
\begin{equation*}
  \zeta = \frac{z-u}{z-v},\qquad
  u < v \text{ the roots of } X^2 - \frac{d^2+a^2-b^2}{d}X + a^2.
\end{equation*}
Sign changes give $0<u<a$ and $d-b<v<d$. Substitution using $uv=a^2$ and $(d-u)(d-v)=b^2$ gives constant $|\zeta|^2=u/v$ and $(d-u)/(d-v)$ on the two circles, so the exterior is a finite annulus. In log coordinates the inverse derivative to power $y$ is bounded on the source support, and cap coordinate changes are triangular on finite levels.

After rescaling and outgoing inversion the maps are M\"obius disk automorphisms. With $D=L_{-1}$, orthogonal splitting into $\ker L_1$ and $\operatorname{im}D$ decomposes finite vectors into strings $D^j e$ over lowest vectors of weight $h$. Commuting $L_1$ through $D^m$ gives $m(2h+m-1)D^{m-1}e$, hence $\|D^m e\|^2=m!(2h)_m\|e\|^2$ with rising factorial. Up to rotations the map $(u+\alpha)/(1+\bar\alpha u)$ factors as $e^{\alpha D}(1-|\alpha|^2)^{L_0}e^{-\bar\alpha L_1}$ and its barred action. The first exponential on $D^j e$ has squared terms proportional to $|\alpha|^{2m}(m+j)!(2h)_{m+j}/(m!)^2$, exponentially decreasing up to a polynomial. Thus differentiation along $\alpha=e^{i\gamma}\tanh t$ is valid and gives skew generator $e^{i\gamma}D-e^{-i\gamma}L_1$; norm preservation and the inverse path give unitarity.

\paragraph{Point bounds for caps.}
For an admissible affine $SU(2)_K$ triple $a,b,l$, choose subsets $I,J$ of $K$ slots of sizes $a,b$ with $|I\cap J|=(a+b-l)/2$, possible by the truncated triangle rules. Embed the highest multiplets as symmetric tensors of level-one doublets in these slots with vacua elsewhere; diagonal currents generate isometric irreducible copies. Insert fundamental fields on $I\triangle J$ and identities elsewhere. Contracting symmetric tensors with polarizations $x,y,z$ gives a nonzero multiple of $[xy]^{|I\cap J|}[xz]^{|I\setminus J|}[yz]^{|J\setminus I|}$ with determinant brackets. Current Ward recursion identifies the compression at one with the required intertwiner up to a scalar. Each level-one boson vertex~\cite{FLM1988} has charge $\pm 1/\sqrt{2}$. Between cutoffs $N$, oscillators above $N$ drop out by normal ordering, and combining the rest into a unitary Weyl operator costs $\exp(\sum_{j\le N}1/(4j))=O((1+N)^{1/4})$, with isometric charge shift. Diagonal grade equals total slot grade, giving a polynomial bound. Fixed current descendants preserve it by moving finitely many modes through the three-point block; each move has $O(N+1)$ surviving terms by grading with polynomial coefficients and mode norms by Sugawara. Fixing auxiliary highest vectors transfers the bound to each minimal fusion path by the nonvanishing proved in Section~\ref{sec:several-disks}, and Virasoro Ward moves likewise cover descendants by Section~\ref{sec:sourced-prop}. Summing finite sectors and dyadic blocks gives $\|A^{-b}XA^{-b}\|<\infty$ for each fixed cap $X$ and large $b$.

For $k$ interior caps integrate source angles at $n$ fixed ordered times. Shift cap log times independently by $\eta_j$ in small complex disks. Both chiral coordinates acquire $e^{\eta_j}$, preserving equal moduli, with imaginary shifts acting by unitary energy rotations. Separation from the source support, ends, and other caps keeps both chiral configurations collision free. Critical locality continues the blocks across equal moduli, and holomorphy survives angular integration by compactness at fixed distinct source times.

Let $d_*$ be the minimum of one and all real time gaps involving a moved cap, including ends. At distinct times, the cap bounds cost at most $C_k d_*^{-B_k}$ times the gap majorant of~\eqref{eq:6.2}, since only gaps split by caps change and each new piece is at least $d_*$. Under normalized disk area the real parts have bounded densities. A union bound gives $\Pr(d_*<u)\le C_k(n+1)u$ for $0<u<1$, hence
\begin{equation*}
  \mathbb{E}[-\log d_*]
  \le \int_0^\infty \min(1,\,C_k(n+1)e^{-v})\,dv
  \le C'_k + \log(n+1).
\end{equation*}
Subharmonic averaging of the log modulus of each matrix element therefore costs only $C(n+1)^{B_k}$ at zero shift. Summing~\eqref{eq:6.2}, composing with~\eqref{eq:6.6}, and extending from finite ends yields
\begin{equation*}
  |\mathcal{L}(v)| \le C\|v\|,\qquad
  |\mathcal{K}(v_1,v_2)| \le C\|v_1\|\|v_2\|
\end{equation*}
uniformly for compact separated geometries and bounded sources. Section~\ref{sec:several-disks} justifies changes of cuts at each order.

\subsection{Histories and the Flat Ward Identity}\label{sec:histories}

Let $\mathcal{D}$ span the outputs of finite caps propagated by the strip series with bounded sources and a final positive collar of constant physical source $g$. It contains $e^{-aH_R}\mathcal{F}_{\mathrm{fin}}$ for $a>0$, hence is dense since the heat operator is injective and self-adjoint. Appending a constant strip or rotating preserves $\mathcal{D}$.

In a flat disk of radius $\rho<R/4$ let $U(b,a)$ propagate in log radius with generator $-H+ge^{yt}V$. For finite $X$ of energy $d$ and spin $j$ put
\begin{equation*}
  \Psi_\rho^\epsilon(X) = U_\epsilon\epsilon^{-d}X,\qquad
  U_\epsilon = U(\log\rho,\log\epsilon).
\end{equation*}
On spin $j$ factor out $e^{-|j|(b-a)}$. For $b\le\log\rho$ the remaining norm is bounded since~\eqref{eq:6.2} bounds the difference from free evolution on intervals of length at most one by $C|g|e^{yb}$, and the product over successive unit intervals is at most $\exp(C|g|e^{yb}/(1-e^{-y}))$. For input in $\mathcal{H}_{-p}$ the initial interval costs $C(1+(b-a)^{-p})$ by raising the first gap exponent to $2p$. Differentiation in $\log\epsilon$ leaves $-g\epsilon^{y-d}U_\epsilon V X$. Thus $\Psi_\rho(X)=\lim_{\epsilon\downarrow 0}\Psi_\rho^\epsilon(X)$ exists locally uniformly in $g$ with cutoff error $O(\epsilon^{y+|j|-d})$ if this exponent is positive. A fixed final interval gives convergence in $\mathcal{H}_p$ by raising the last exponent to $2p$.

For $T=T_{s+1}$ and $t=t_{s-1}$ the pairs $(d,j)$ are $(s+1,s+1)$ and $(s-1+\Delta,s-1)$. The poles $A_k$ of $T(z)\phi(0)$ satisfy~\eqref{eq:1.9} by Section~\ref{sec:exact-currents} and Appendix~\ref{app:currents}, namely
\begin{equation*}
  \sum_{k\ge 1}\frac{(-1)^{k-1}}{(k-1)!}D^{k-1}A_k = Dt.
\end{equation*}
Write $z-w=re^{i\theta}$ for the displacement, source point minus moving center. Differentiating $\mathbf{1}_{\{|z-w|>\epsilon\}}$ in $w$ at fixed $z$ gives the boundary weights $-\epsilon e^{-i\theta}/2$ for $\partial_w$ and $-\epsilon e^{i\theta}/2$ for $\bar\partial_w$, including the radial Jacobian. Rotation covariance gives the same spin projection in both cases:
\begin{equation*}
  \frac{1}{2\pi}V[-1]t = \Pi_s\phi(1)t,\qquad
  \frac{1}{2\pi}V[+1]T = \Pi_s\phi(1)T.
\end{equation*}
The boundary differentiation holds weakly by integrating first in the center against a test function and using the collision bounds of Section~\ref{sec:several-disks} with one point fixed. In $\Pi_s\phi(1)T$ the lowest term is $-Dt$, since translating the reversed product multiplies pole $k$ by $(-1)^k e^D$ and spin selection retains $D^{k-1}/(k-1)!$. The remainder $\eta$ has energy at least $s+\Delta+2$ since its right level is positive. Put $\xi=\Pi_s\phi(1)t$, of energy at least $s$; both lie in $\mathcal{H}_{-p}$ by Fourier smearing in~\eqref{eq:6.1}. Cancellation against the bulk derivative $Dt$ leaves
\begin{equation*}
  -\pi g\epsilon^{-s-\Delta}U_\epsilon\eta
  + \pi^2 g^2\epsilon^{-s+2-2\Delta}U_\epsilon\xi.
\end{equation*}
With $L=\log(\rho/\epsilon)$ and $|g|\le G_0$, splitting at the first interaction gives
\begin{equation*}
  \|U_\epsilon\eta\|
  \le C\epsilon^{s+\Delta+2}
    + C\epsilon^{s+y}\int_0^L (1+u^{-2p})(1+(L-u)^{-p})e^{-2\Delta u}\,du
  = O(\epsilon^{s+y}).
\end{equation*}
Indeed free propagation to $u$ supplies the extra gap $\Delta+2$, offset by $y$, and splitting at $L/2$ bounds the integral for $L\ge 2$. Since $U_\epsilon\xi=O(\epsilon^s)$, the residual is $O(\epsilon^{2-2\Delta})$, with prefactor $C=C(G_0)$ uniform on compact coupling sets $|g|\le G_0$. The one-hole bound proves distributionally
\begin{equation*}
  \omega_s = T_{s+1}\,dw + \pi g t_{s-1}\,d\bar w,\qquad d\omega_s = 0,
\end{equation*}
using disk limits for the fields. Equation~\eqref{eq:6.4} retains all Schwarzian corrections. Exchanging left and right gives the opposite-chirality form $\omega_{-s}$.

Inside the terminal collar first sew a finite disk state $v$. Multiply the sources outside it on the lower and reflected halves by independent parameters $z_1,z_2$, conjugating the reflected data before multiplication. At fixed orders the resulting critical vectors $v_n$ exist by the direct integration proof in Section~\ref{sec:several-disks}. Critical reflection gives coefficient $\langle v_m,v_n\rangle$ at $z_2^m z_1^n$ in the double. On both parameter circles of radius $b$, the two-hole bound and Cauchy's formula give
\begin{equation*}
  |\langle v_m,v_n\rangle| \le C_b b^{-m-n}\|v\|^2.
\end{equation*}
Taking $m=n$ and $b>1$ proves norm summability and bounded extension in $v$. Applying this map to $\Psi_\rho^\epsilon-\Psi_\rho^{\epsilon'}$ bounds the squared vector difference by $C\|\Psi_\rho^\epsilon-\Psi_\rho^{\epsilon'}\|^2$, uniformly on compact interior contours. Continuous finite pairings and separability give strong measurability, hence norm integration.

For the antilinear real structure $\chi$ of $w\mapsto\bar w$, time reflection $w\mapsto-\bar w$ adds a half turn, so $\mathcal{R}X=(-1)^{J_X}\chi X$. Take $\phi$ and the Virasoro vacuum real. Choose $\chi W_5=-W_5$ in tricritical Potts and $\chi W_3=-W_3$ in ordinary Potts, replacing a $\chi$-real generator $W$ (and its image primary $X$) by $iW$ (and $iX$) if necessary, flipping the $W\cdot W$ two-point sign to be positive while keeping real $W\phi\to X$ coefficients. The respective densities $W_5$ and $(L_{-2}-3D^2/14)W_3$ and their $t_3$ have negative $\chi$-sign by real Ward coefficients. Other components are even-spin and real, so all spatial densities are reflection symmetric.

On histories integrate along increasing $x$:
\begin{equation*}
  \begin{aligned}
    Q_s^{(R)} &= \frac{1}{2\pi i}\int\omega_s
      = \frac{1}{2\pi}\int_0^R (T_{s+1} - \pi g t_{s-1})\,dx,\\
    Q_{-s}^{(R)} &= \bar Q_s^{(R)} = -\frac{1}{2\pi i}\int\omega_{-s}.
  \end{aligned}
\end{equation*}
In a pairing with a reflected history, testing closedness against functions of time gives zero distributional derivative of the period throughout the combined constant collar, and continuity fixes every slice. Moving to the reflected slice gives $\langle G,QF\rangle=\langle QG,F\rangle$. A history combination representing zero therefore has inserted vector orthogonal to dense $\mathcal{D}$, proving independence and symmetry. Moving through an appended strip and translating the circle give $Q e^{-aH_R}=e^{-aH_R}Q$ and $Q e^{ibP_R}=e^{ibP_R}Q$ on $\mathcal{D}$.

\subsection{Reduction to Finite Energy Eigenspaces}\label{sec:finite-block}

\begin{lemma}[Finite-block reduction]\label{lem:finite-block}
Let $K$ be self-adjoint and bounded below with compact resolvent. Suppose $S=e^{-aK}$ ($a>0$) preserves a dense linear space $\mathcal{D}$ and a symmetric operator $B$ on $\mathcal{D}$ satisfies $BS=SB$ there. For $P_E=\mathbf{1}_{\{E\}}(K)$, the closure $\overline{B}$ is self-adjoint and satisfies
\begin{equation*}
  \begin{aligned}
    \overline{B} &= \bigoplus_E B_E,\qquad B_E = B_E^* \text{ on } P_E\mathcal{H},\\
    \operatorname{Dom}\overline{B} &= \left\{u\in\mathcal{H} : \sum_E \|B_E P_E u\|^2 < \infty\right\}.
  \end{aligned}
\end{equation*}
If $C$ satisfies the same hypotheses and $\langle BG,CF\rangle=\langle CG,BF\rangle$ on $\mathcal{D}$, then $B_E C_E = C_E B_E$ for every $E$, and $\overline{B},\overline{C}$ commute strongly.
\end{lemma}

\begin{proof}
If $u_n\to 0$ and $Bu_n\to v$, then $\langle G,v\rangle=\lim\langle BG,u_n\rangle=0$ on the dense set $\mathcal{D}$, so $B$ is closable and its closed graph is invariant under $S\oplus S$ by continuity. The point $e^{-aE}$ is isolated in $\sigma(S)$. Approximate a continuous tent function equal to one there and zero elsewhere on the spectrum uniformly on $[0,\|S\|]$ by real polynomials $p_n$. Then $p_n(S)\to P_E$ in norm, so $P_E\oplus P_E$ preserves the graph. Since $P_E\mathcal{D}$ is dense and finite-dimensional, it equals the whole block $P_E\mathcal{H}$. This gives the Hermitian restriction $B_E$ and inclusion of $\overline{B}$ in the displayed direct sum. Conversely, finite partial sums converge with their images on the stated domain, so closedness gives equality. Testing the adjoint blockwise forces the same components and square summability, proving self-adjointness.

For the second assertion, replace $F$ by $p_n(S)F$ in $\langle BG,CF\rangle=\langle CG,BF\rangle$. Commuting the polynomial through both operators and taking limits gives
\begin{equation*}
  \langle B_E P_E G,\, C_E P_E F\rangle
  = \langle C_E P_E G,\, B_E P_E F\rangle.
\end{equation*}
Surjectivity onto $P_E\mathcal{H}$ and Hermiticity therefore give $B_E C_E=C_E B_E$, and simultaneous diagonalization in every block proves strong commutativity.
\end{proof}

Applying Lemma~\ref{lem:finite-block} with $K=H_R$ proves essential self-adjointness and $S_{\pm s}:=\overline{Q_{\pm s}^{(R)}}=\bigoplus_E Q_{\pm s,E}^{(R)}$. Spatial translations preserve each block and intertwine its charge matrix on $P_E\mathcal{D}$; blockwise diagonalization thus gives spectral commutation with both $H_R$ and $P_R$ for every charge of either chirality.

\subsection{Several Disks at Fixed Order}\label{sec:several-disks}

\paragraph{Affine estimate.}
For $SU(2)_K$ use the Sugawara normalization
\begin{equation*}
  2S = 2\sum_{a=1}^3\sum_{l>0} J_{-l}^a J_l^a
     = (K+2)L_0 - \sum_{a=1}^3 (J_0^a)^2.
\end{equation*}
On grade $m>0$, one has $S\ge c_K m$. Indeed for horizontal spin $j$ at energy $E$, the root-string reflections $j\mapsto -j$ and $(j,E)\mapsto(K-j,E+K-2j)$ give by iteration $E-2bj+Kb^2\ge 0$ for integral $b$. Rounding $j/K$ gives $j^2\le KE+K^2/4$, hence $2S\ge 2E-O_K(\sqrt{E}+1)$. On remaining positive grades a kernel would contain a horizontal highest vector killed by positive modes, contradicting irreducibility. Sugawara also bounds each nonnegative mode by $C_K\sqrt{m+1}$.

For unit $v$ at maximal grade $m>0$ write
\begin{equation*}
  v = \sum_{a,l>0} J_{-l}^a w_{al},\qquad
  w_{al} = J_l^a S^{-1}v,\qquad
  \sum_{a,l}\|w_{al}\|^2 = \langle v,S^{-1}v\rangle \le C/m.
\end{equation*}
Move these currents by the Ward identity with $(z-z_i)^{-l}$. On compact separated sets Cauchy's formula bounds order-$b$ coefficients elsewhere by $C_0^{l+b}$. The resulting $J_b^a$ costs $C\sqrt{m+1}$ and total grade drops by $l+b$. Thus induction from bounded grade-zero blocks gives $C C_1^{\sum m_i}$, since $C\sqrt{(m+1)/m}\sum_{l\ge 1,b\ge 0}(C_0/C_1)^{l+b}<1$ for large $C_1$. In tensor products take the largest individual grade.

\paragraph{Branching.}
Use unitary GKO factorization~\cite{GKO1986,KacWakimoto1988} with twice-spin labels,
\begin{equation*}
  \mathcal{H}_a^{(K)}\otimes\mathcal{H}_e^{(1)}
  = \bigoplus_{\substack{0\le i\le L\\ a+e+i\ \text{even}}}
    M_{a+1,i+1}\otimes\mathcal{H}_i^{(L)},\qquad L = K+1,
\end{equation*}
where $M$ has minimal-model parameter $K+2$. Level-$N$ fusion~\cite{Huang2008Verlinde} requires triangle inequalities and even sum at most $2N$, with multiplicity one. Fix an admissible first triple. Every admissible diagonal triple $i,j,k$ occurs nontrivially in the parent three-point block with level-one labels fixed by parity.

Indeed the level-one doublet of parent labels $(0,1)$ and diagonal label one connects every neighboring pair at fixed $a$. A missing edge would also be absent in reverse by adjunction. Projection onto one side would commute with the doublet and diagonal currents. The doublet OPE contains all level-one currents by the fundamental generator matrices in its Ward identity; subtraction gives the first currents too. Irreducibility on both parent summands and the doublet joining them force a scalar projection.

Some triple occurs by decomposing a nonzero parent block. Attach the doublet to change $i$ to a neighbor $i'$. Factorization through $i$ gives a nonzero four-point tensor. Contracting against minimal-block duals gives a monodromy-invariant image in diagonal blocks since the parent space is one-dimensional; only dimension two needs checking. Moving the doublet around $b=i',j,k$ gives distinct eigenvalues with exponents
\begin{equation*}
  h_{b\pm 1} - h_b - h_1 = \frac{-1\pm(b+1)}{2(L+2)},\qquad
  h_b = \frac{b(b+2)}{4(L+2)}.
\end{equation*}
On an invariant line the product must equal $e^{-4\pi i h_1}$ by the inversion factor $z^{-2h_1}$ at infinity, so $2(L+2)$ divides $\sum_b\pm(b+1)$. Two channels in every pairing imply $b+1\le b'+b''$ and $i'+j+k\le 2L-1$. The shifted lengths form a strict triangle of perimeter less than $2(L+2)$, excluding divisibility. Surjectivity in the channel pairing the doublet with $j$ now gives every admissible $i',j',k$. Such moves connect all triples, since the nonnegative entries $(i+j-k)/2$, $(j+k-i)/2$, $(k+i-j)/2$, and $L-(i+j+k)/2$ sum to $L$ and transferring a unit changes two labels by one.

Minimal fusion~\cite{Wang1993} uses both triangle rules modulo $(a,i)\sim(K-a,L-i)$. Choose the representative with $a+i$ even on every edge; this preserves admissibility since two flips preserve both fusion rules and admissible triples require even total parity. Fix the first path and trivial level-one path. Factorization expands their block into minimal times diagonal blocks summed over diagonal paths with nonzero products of the preceding coefficients. Independent diagonal blocks have an invertible evaluation minor on finite descendants, else a combination vanishes on the algebraic tensor product. Its inverse remains bounded locally, hence finitely many minors suffice on compact sets. Solving for each minimal block adds only fixed auxiliary grades, so the affine estimate transfers to both chiralities and finite multiplicities.

\paragraph{Direct Ising estimate.}
Substituting the Majorana modes $L_n=\frac{1}{2}\sum_r(r+n/2){:}\psi_{-r}\psi_{n+r}{:}$, with the ground weight added at zero, into the KdV integral $2\sum_{n>0}L_{-n}L_n+L_0^2-5L_0/24$ gives $\frac{7}{6}\sum_{r>0}r^3 N_r$ up to a constant. Indeed the quartic part sums over both signs of $n$ after normal ordering and antisymmetrizes a quadratic polynomial, divisible by the degree-six Vandermonde and hence zero. The single-mode coefficient is $2\sum_{0<n<r}(r-n/2)^2+r^2-5r/24$, plus $r/8+r^2/4$ for integral modes from weight $1/16$ and the zero mode of square $1/2$; summing squares gives $7r^3/6$ in both cases. For occupied energy $e$, one has $\sum r^3\ge e^2-e/4$ by induction since before adding the largest $r$ the sum is at most $(r-1/2)^2/2$. Thus $\sum_{n>0}L_{-n}L_n\ge c m^2$ by the same low-grade argument, and its inverse gives cost $C/m$ in the decomposition above. In the Virasoro Ward move with $(z-z_i)^{1-l}$, $L_{-1}$ differentiates a position. At total grade $M$ majorize by $C^M d^{-M}$ at distance $d\le 1$ from the boundary of a larger separated chart. Cauchy radius $d/(M+1)$ costs $(M+1)/d$ and $(1-1/(M+1))^{-(M-l)}\le e$. Since $M\le km$ for $k$ legs, the inverse absorbs this loss. Nonnegative modes cost $C(1+b)^2(m+1)$, absorbed by the same geometric sum.

\paragraph{Collisions.}
For $k$ unit descendants of grades $m_i$ and $n$ primaries, let $r_i$ be nearest distances capped at one in bounded charts. For primary dimensions $\Delta_i$ put $\mathcal{M}=\prod_{\text{all leaves}} r_i^{-\Delta_i}$. Then
\begin{equation*}
  |\mathcal{A}| \le C_{\mathrm{geom}}\mathcal{M}\, C_{k,n}^{\sum m_i}\prod_i r_i^{-m_i}.
\end{equation*}
Translate each cluster and divide by its diameter; extract a converging subsequence and repeat on coinciding groups. Group size decreases, giving separated limits at each vertex. Inversion attaches each child at infinity with scale ratio $q\to 0$ relative to its parent. External rescalings give the displayed powers since final scales are comparable to nearest distances. Sewing orthonormal states on each edge costs $|q|^{h+\bar h+m}C^{2m}$ at grade $m$ by the vertex bounds. Counting partition pairs by compositions bounds multiplicity by $C 4^m$, so edge sums converge uniformly once $4C^2|q|<1/2$. This precludes a sequence along which the $(1+\sum m_i)$-th root of $|\mathcal{A}|\prod r_i^{m_i}/\mathcal{M}$ diverges. Rescaling regular charts by leaf radii bounds their germs and inverses uniformly on smaller disks. Factoring the linear part and interpolating the tangent-to-identity germ $f$ by $f(tz)/t$ gives generator coefficients bounded by $C^l$ at mode $l$. Rescale by a fixed smaller factor so they decay geometrically; on cutoff $m$ the mode bound gives generator norm $O(m+1)$, hence at most exponential cost by Gronwall, including undoing the rescaling.

\paragraph{Empty annuli.}
At order $n$, inside disjoint radius-$\rho$ neighborhoods choose at each center the first empty of $n+1$ consecutive annuli of ratio $M$, indexed inward from outside in. Expand each preceding occupancy condition as one minus its empty indicator; these restrictions are exterior. Assigning points to regions factors the integrals, with multinomial counts canceling exponential factorials; integrability below permits this at positive cutoff. The inner coefficients are precisely radial states. Crossing the empty annulus supplies $M^{-H}$, while at its outer radius the normalized grade-$m$ insertion costs at most $C_{k,n}^m$ times a fixed primary factor since the nearest exterior point is at least that radius away. Choose $M$ above this bound including multiplicities and reflection; radii exceed $\rho M^{-n-2}$. Interior coefficients converge uniformly by the disk estimates and Cauchy's formula.

For an output circle take the square root of the reflected critical amplitude before integrating. In disk charts $|1-z\bar w|^2=|z-w|^2+(1-|z|^2)(1-|w|^2)$ and $|1-z\bar w|\ge 1-|z|$. Thus the vector norm is bounded by a constant times
\begin{equation*}
  \prod_\alpha \min\!\left(1,\,\operatorname{dist}(z_\alpha,\partial),\,
    \min_{\beta\ne\alpha}|z_\alpha - z_\beta|\right)^{-\Delta}
\end{equation*}
over exterior variables. Bound each maximum of inverse powers by their sum. Each variable points to one neighbor or ends at a constant or boundary weight. Integrate incoming leaves first by uniform integrability of $|z-w|^{-\Delta}$; boundary roots are integrable since $\Delta<1$. On cycles integrate one vertex by Cauchy--Schwarz using $2\Delta<2$, including doubled edges, then integrate the chain from its ends. Continuous finite coordinates give measurability, proving $L^1$ Bochner integrability even for $\Delta=4/5$. Pairing two integrable halves proves the reflected coefficient identity by critical factorization; omitting reflection justifies scalar changes of cuts.

The same cuts on residuals prove separated Ward identities order by order. For a small positively oriented circle $C_X$ around $X$, define the local cylinder action by
\begin{equation*}
  \delta_s^{\mathrm{cyl}} X = \frac{1}{2\pi i}\oint_{C_X} \omega_s\,X.
\end{equation*}
Closedness makes the radius immaterial, and differentiating in the center with fixed contour proves closedness of $\delta_s^{\mathrm{cyl}}\omega_r$ and $\delta_s^{\mathrm{cyl}}\omega_{-r}$. For a component of dimension $d$ counting $g$ with weight $y$, scaling and adding an outer shell with log generator $-H+uV$ give
\begin{equation}\label{eq:6.7}
  \begin{gathered}
    \rho^{-d}c(u),\qquad u = g\rho^y,\qquad c(u) = \sum_{m\ge 0} u^m c_m,\\
    (H - d + my)c_m = V c_{m-1},\qquad c_{-1} = 0.
  \end{gathered}
\end{equation}
A spare shell puts each coefficient in $\mathcal{H}_p$ by~\eqref{eq:6.2}. For large $m$ the inverse has $-p\to p$ norm $O(m^{2p-1})$ by maximizing $(1+E)^{2p}/(E-d+my)$, and iteration gives entire convergence in $\mathcal{H}_p$ without uniformity in the number of cuts.

\subsection{Exact Local Primitives}\label{sec:local-primitives}

\paragraph{Equal chiralities.}
Put $j=s+r$. The critical residue $W_{s,r}=\operatorname{Res}_{z=0}T_{s+1}(z)T_{r+1}(0)$ equals $DU_0$ in the irreducible vacuum module for the pairs in Theorem~\ref{thm:cylinder}.

At vacuum weight $n=j+1$ take the simple pole on $\phi$ modulo $D$. It kills derivatives by residue calculus and kills $W_{s,r}$ because contour subtraction identifies its action with the commutator of the two residues, which commute with translation and send $\phi$ into derivatives. Indeed~\eqref{eq:1.9}, Section~\ref{sec:exact-currents}, and Appendix~\ref{app:currents} give $A_1=Dr_{s-1}$ for $T_{s+1}$ and the corresponding identity for $T_{r+1}$, since every higher-pole term in $B_s$ is a derivative. Vacuum quotient dimensions at $n=13,19,21,25$ are $3,4,6,11$: at $13$ the vacuum partition difference is $24-21$ excluding parts one, with the tricritical Ising level-twelve null and its derivative canceling, while in Ising one takes $[t^{2n}](1-t^2)\prod_{l\ge 0}(1+t^{2l+1})$ by even Majorana occupation and injectivity of $D$.

To check injectivity let $h=\Delta/2$ and $E=h+n-1$. Use words of negative Virasoro modes on the primary and vacuum respectively. For $F(u,v)=\langle u|\phi(1)|v\rangle$ in the left block normalize $F(\emptyset,\emptyset)=1$. Commuting modes through the primary gives, with $|u|$ the word sum,
\begin{equation*}
  \begin{aligned}
    F(bu,v) &= F(u,L_b v) + (|u| - |v| + (b+1)h)F(u,v),\\
    F(\emptyset,bv) &= (|v| + (b-1)h)F(\emptyset,v).
  \end{aligned}
\end{equation*}
Evaluate positive modes recursively by $[L_b,L_{-l}]=(b+l)L_{b-l}+\delta_{bl}c(b^3-b)/12$, terminating on highest vectors. Use entries $F(Pu,v)$ with $P=\sum_{k=0}^{n-1}(-1)^k D^k L_1^k/\bigl[k!\prod_{l=0}^{k-1}(2E-2-l)\bigr]$. Commuting $L_1$ through $D^k$ gives factor $k(2E-k-1)$ on $L_1^k u$, canceling consecutive terms; thus $P$ projects off derivatives and reversing the OPE gives the negative residue. Rows are $(b,n-1-b)$ omitting zero, and for columns prepend $n$ minus the digit sum to each string of parts. Elimination modulo $1009$ (archived with the full verification certificates in Appendix~\ref{app:certificates}) gives

\begin{center}
\small
\begin{tabular}{@{}rllr@{}}
\toprule
$n$ & $b$ & Column tails & $\det \pmod{1009}$ \\
\midrule
$13$ & $0,3,4$ & $22,\ 222,\ 2222$ & $563,\ 79,\ 13$ \\
$19$ & $0,3,5,6$ & $22,\ 42,\ 422,\ 622$ & $836$ \\
$21$ & $0,3,5,\dots,8$ & $22,\ 42,\ 62,\ 422,\ 622,\ 722$ & $361$ \\
$25$ & $0,3,5,\dots,12$ & $22,\ 43,\ 332,\ 432,\ 3322,\ 632,$ & $497$ \\
     &                  & $822,\ 444,\ 832,\ 6422,\ 7432$ & \\
\bottomrule
\end{tabular}
\end{center}

Append row $(3,6,15)$ at $25$; the first row follows theorem order excluding Ising. Denominators are units modulo $1009$, so rank is full over the rationals.

Here and below $T_{s+1}$ for these pairs is a Virasoro vacuum descendant. The upper component of $\delta_s^{\mathrm{cyl}}\omega_r$ has dimension and spin $j+1$. By~\eqref{eq:6.7} it equals $\Psi(DU_0)$, since a first differing coefficient at positive order would have energy below the spin. The lower component has spin $j-1$, dimension $j+1$, and zero constant coefficient; its first coefficient $Y_1$ has energy $j-1+\Delta$, so the component is $g\Psi(Y_1)$ by uniqueness since $y>\Delta$.

Take $\mathcal{U}=\Psi(U_0)$ in one hole. Its bulk derivatives are $DU_0$ and $0$ for $\partial$ and $\bar\partial$, respectively, and the corresponding boundary terms are
\begin{equation*}
  \begin{aligned}
    \partial\colon\quad & -\frac{g}{2}\epsilon^{-(j-1+\Delta)}U_\epsilon V[-1]U_0
      = -\pi g\epsilon^{-(j-1+\Delta)}U_\epsilon \Pi_{j+1}\phi(1)U_0,\\
    \bar\partial\colon\quad & -\frac{g}{2}\epsilon^{-(j-1+\Delta)}U_\epsilon V[+1]U_0
      = -\pi g\epsilon^{-(j-1+\Delta)}U_\epsilon \Pi_{j-1}\phi(1)U_0.
  \end{aligned}
\end{equation*}
The spin-$(j+1)$ term vanishes in the limit by $H\ge j+1$. Put $C_0=\mathbf{1}_{\{j-1+\Delta\}}(H)\Pi_{j-1}\phi(1)U_0$. Higher right levels give a gap of two, hence error $O(\epsilon^{2-2\Delta})$ by Section~\ref{sec:histories} with spin $j-1$. Thus
\begin{equation*}
  \partial\mathcal{U} = \Psi(DU_0),\qquad
  \bar\partial\mathcal{U} = -\pi g\Psi(C_0).
\end{equation*}
Closedness implies $\partial[g\Psi(Y_1+\pi C_0)]=0$, so at first order $D(Y_1+\pi C_0)=0$. Since $\|Dv\|^2=\|L_1 v\|^2+2h\|v\|^2$ at left weight $h>0$, this proves $\delta_s^{\mathrm{cyl}}\omega_r=d\mathcal{U}$ for $0<\Delta<1$ without equal-time field products. Space reflection reverses both chiralities.

\paragraph{Mixed chiralities in Ising.}
Set $q=1/4$ and $\Delta=1/8$. For unit $v$ below energy $M\ge 1$ put $F(z)=\langle v,\phi_\theta e^{-zH}\phi_{\theta'}v\rangle$. On $\Re z>0$, \eqref{eq:6.1} summed over dyadic output energies above $M$ bounds it by $C(M+1/\Re z)^{2\Delta}$. For angular distance $d>0$, spacelike locality matches the radial expansions across $|\Im z|<d$ with $\langle v,e^{-zH}\phi_{\theta'}e^{zH}\phi_\theta e^{-zH}v\rangle$, costing another $e^{2M|\Re z|}$ in the reflected estimate. On $|z|=r=\min(d,M^{-1})/2$ multiply by $(1+z^2/r^2)^2$ of modulus $4|\Re z/r|^2$. The maximum principle and Cauchy estimate give
\begin{equation*}
  |F(0)| \le C r^{-2\Delta},\qquad
  |F(0)-F(t)| \le C r^{-2\Delta}\min(1,\,t/r),
\end{equation*}
using the half-plane bound for $t\ge r/2$. Integrate against $\bar f(\theta)f(\theta')$ ($\|f\|_\infty\le 1$), taking the zero-time limit by spectral monotonicity. At $t=1/N$ with $N\ge M$, splitting distances at $1/N$ and $1/M$ and using $1-e^{-H/N}\ge 1-e^{-1}$ on the tail gives
\begin{equation*}
  \|V_f v\| \le C M^\Delta,\qquad
  \|\mathbf{1}_{\{H\ge N\}}V_f v\|^2 \le C(N^{-1}M^{1+2\Delta} + N^{2\Delta-1}).
\end{equation*}
Summing dyadically with weight $N^{2q}$ gives $\|V_f v\|_q\le C M^{q+\Delta}$ since $2q+2\Delta<1$. Summing input blocks gives $V_f:\mathcal{H}_q\to\mathcal{H}$ and $\mathcal{H}_1\to\mathcal{H}_q$ since $\Delta<q$ and $q+\Delta<1$. For finite ends, locality off the diagonal and the polarized majorant $C_M(1+d^{-2\Delta})$ give identical equal-time integrals in both orders. Heat regularization converges to the products by these bounds, hence $[V_f,V_{\tilde f}]=0$ on $\mathcal{H}_{1+q}$ by density.

With $D_+=D$ and $D_-=\bar D=\bar L_{-1}$, put
\begin{equation*}
  \mathcal{R}_a = H - a + yu\partial_u - uV,\qquad
  \mathcal{T}_+ = D_+ - \tfrac{1}{2}u V[-1],\qquad
  \mathcal{T}_- = D_- - \tfrac{1}{2}u V[+1].
\end{equation*}
A family $\rho^{-a}c(u)$ satisfying $\mathcal{R}_a c=0$ is consistent across cuts since integration against the free kernel gives the Volterra equation, unique by iteration of~\eqref{eq:6.2}. Translating the center acts by $D_\pm/\rho$ on the inner state and removes the strip with weight $g\rho^{1-\Delta}e^{\mp i\theta}/2$; thus $\partial$ and $\bar\partial$ give $\rho^{-a-1}\mathcal{T}_+ c$ and $\rho^{-a-1}\mathcal{T}_- c$, respectively. Approximation in $\mathcal{H}_{1+q}$ extends the finite-state calculation by the displayed bounds.

Integrating the primary law $2[D_\pm,\phi_\theta]=e^{\mp i\theta}([H,\phi_\theta]-\Delta\phi_\theta\mp i\partial_\theta\phi_\theta)$ by parts gives
\begin{equation*}
  \begin{aligned}
    2[D_+,V] &= [H,V[-1]] + (y-1)V[-1],\\
    2[D_-,V] &= [H,V[+1]] + (y-1)V[+1],\\
    2[D_+,V[+1]] &= 2[D_-,V[-1]] = [H,V] - \Delta V.
  \end{aligned}
\end{equation*}
Linear terms cancel by these identities, constant terms by $[H,D_\pm]=D_\pm$, and quadratic terms by equal-time commutation. In $\mathcal{H}_{q-1}$ we obtain
\begin{equation*}
  \mathcal{R}_{a+1}\mathcal{T}_\pm = \mathcal{T}_\pm\mathcal{R}_a,\qquad
  [\mathcal{T}_+,\mathcal{T}_-] = 0.
\end{equation*}
Coefficients in~\eqref{eq:6.7} lie in $\mathcal{H}_{1+q}$ by induction since $V:\mathcal{H}_1\to\mathcal{H}_q$ and inversion off the kernel gains one energy power.

Let $X,Y$ be the radial components of $\delta_s^{\mathrm{cyl}}\omega_{-r}$, with $a=s+r$ and $j=s-r$. They have spins $j+1,j-1$, dimension $a+1$, vanish at zero by chiral independence, and satisfy $\mathcal{R}_{a+1}X=\mathcal{R}_{a+1}Y=0$ and $\mathcal{T}_- X=\mathcal{T}_+ Y$. Seek $U$ of spin $j$ with $U_0=0$, $\mathcal{R}_a U=0$, and $(\mathcal{T}_+ U,\mathcal{T}_- U)=(X,Y)$.

Suppose these equations hold below order $m\ge 1$. Initially set $U_m=0$, $Z=VU_{m-1}$, and $e=a-my$. Compatibility gives for the order-$m$ residuals $x,y'$ of $X-\mathcal{T}_+ U$ and $Y-\mathcal{T}_- U$
\begin{equation*}
  (H - e - 1)x = DZ,\qquad (H - e - 1)y' = \bar DZ.
\end{equation*}
Projecting onto energy $e+1$ forces the energy-$e$ part of $Z$ into both derivative kernels, hence the vacuum. But $e=0$ requires $a=15m/8$, impossible for even $14\le a\le 26$. Set $U_m=(H-e)^{-1}Z$ off the kernel; the updated residuals $x',y''$ have energy $e+1$ and satisfy $\bar Dx'=Dy''$.

Ising energies are integral or $1/8$ plus an integer. Since $a+1\le 27$, only $m=1,8,9$ can contribute. At $m=9$ the integral part $a-16$ is even whereas both spins are odd, impossible in the diagonal spin module $V_\sigma\otimes\bar V_\sigma$ where these parities coincide. At $m=1$ the module is the spin module. At $m=8$ the even energy $a-14$ and odd spins select the $\varepsilon$ module since vacuum energy and spin have equal parity. Both surviving modules have positive weights on each side. Splitting each factor into the derivative image and its orthogonal complement gives
\begin{equation*}
  (\operatorname{im}D\otimes\mathbf{1})\cap(\mathbf{1}\otimes\operatorname{im}\bar D)
  = \operatorname{im}D\otimes\operatorname{im}\bar D,
\end{equation*}
with $\mathbf{1}$ denoting the unrestricted factor. Hence the common derivative is $D\bar Dv$ at input energy $e$ and spin $j$, and injectivity gives $x'=Dv$ and $y''=\bar Dv$. Adding $v$ to $U_m$ removes both residuals while preserving the radial equation.

For large $m$, $(H-a+my)^{-1}V$ maps $\mathcal{H}_1$ uniformly into $\mathcal{H}_{1+q}$ and into $\mathcal{H}_1$ with norm $O(m^{-q})$ by maximizing $(1+E)^{1-q}/(E-a+my)$. Thus $\|U_m\|_{1+q}\le C m^{-q}\|U_{m-2}\|_{1+q}$. Iterating on each parity proves entire convergence, and likewise for $X,Y$ with $a+1$. This realizes $\delta_s^{\mathrm{cyl}}\omega_{-r}=d\mathcal{U}$.

\paragraph{Periods.}
In the common collar of $F$ and reflected $G$, place the second period on $C_0$ between increasing-time circles $C_-<C_0<C_+$. At each point there excise a small positive circle around it; the punctured strip has boundary $C_+-C_-$ minus that circle. Thus moving the first period across $C_0$ gives the period of the local variation with the second charge's normalization. It vanishes since the primitive is single-valued under translations of flat charts. Section~\ref{sec:several-disks} permits Stokes' formula order by order by smoothing separated contours and taking continuous limits. Reflected sewing makes both pairings entire in a common source parameter, so equality holds at real coupling, where reflection gives $\langle BG,CF\rangle=\langle CG,BF\rangle$. Section~\ref{sec:finite-block} then yields strong commutativity for each pair of closures considered above, so their spectral projections commute. This applies to $S_5,S_7$ and $S_{-5},S_{-7}$ in each of the three non-Ising theories and to every indicated Ising pair, including $S_s,S_{-r}$, establishing~\eqref{eq:1.12}.

\subsection{Analytic Charge Gaps}\label{sec:charge-gaps}

Rescale to circumference $2\pi$. Each density has dimension $s+1$ counting $g$ with weight $y$, while integration removes one power of $\kappa$. Thus the physical charge is $\kappa^s B(\lambda)$ for the dimensionless charge $B$. Write $K(\lambda)=H-c/12+\lambda V$.

\paragraph{Isolated clusters.}
Fix a real $\lambda_*$ and an isolated finite spectral cluster of $K(\lambda_*)$ of rank $d$. One may also work in a fixed common reducing sector for the energy and the charges, extending the sector projection onto the cluster by zero on the orthogonal complement. Take a positively oriented isolating contour $\gamma$, a union of circles if necessary. The Riesz projection
\begin{equation*}
  P(\lambda) = \frac{1}{2\pi i}\int_\gamma (z-K(\lambda))^{-1}\,dz
\end{equation*}
is holomorphic nearby~\cite{Kato1976}. Indeed sandwich $z-K(\lambda)$ between inverse square roots of a positive shift of $K(\lambda_*)$; at $\lambda_*$ the result is uniformly invertible by spectral calculus, and the sandwiched perturbation is bounded by form-norm equivalence, so a uniform Neumann series applies. The rank stays $d$ since projections at distance less than one are injective on each other's ranges.

Fix $a>0$. For finite caps $v_i$ put
\begin{equation*}
  f_i(\lambda) = e^{-aK(\lambda)}v_i,\qquad
  g_i(\lambda) = B(\lambda) f_i(\lambda)
  \qquad\text{for real }\lambda.
\end{equation*}
By~\eqref{eq:6.2} each $f_i$ extends to an entire vector-valued function of $\lambda$. The inserted vectors $g_i$ extend likewise by the reflected Cauchy estimate of Section~\ref{sec:histories} and local uniform convergence of the disk limits. Only these vectors and the local Riesz projection need holomorphic continuation; we use self-adjointness of the charge closure only at real coupling.

The finite caps are dense and $e^{-aK(\lambda_*)}$ is injective and self-adjoint, so their propagated images are dense, and projection onto the finite-dimensional cluster gives its entire range. Choose $d$ caps $v_1,\dots,v_d$ such that $P(\lambda_*)f_i(\lambda_*)$ form a basis of $\operatorname{ran}P(\lambda_*)$. Assemble the column maps
\begin{equation*}
  \begin{aligned}
    F(\lambda) &= \bigl(P(\lambda)f_i(\lambda)\bigr)_{i=1}^d,\\
    Y(\lambda) &= \bigl(P(\lambda)g_i(\lambda)\bigr)_{i=1}^d,
  \end{aligned}
  \qquad F(\lambda),Y(\lambda):\mathbb{C}^d \longrightarrow \mathscr{H}_{\mathrm{CFT}}.
\end{equation*}
For real $\lambda$ near $\lambda_*$, reduction by Section~\ref{sec:finite-block} gives $\overline{B}F=Y$. The Gram matrix $M_F=F^*F>0$ is real analytic and remains positive definite by continuity from $\lambda_*$, and its positive inverse square root is real analytic by finite-dimensional functional calculus. Consequently $F M_F^{-1/2}$ is a real-analytic orthonormal frame of $\operatorname{ran}P(\lambda)$. In this frame the restricted charge has the Hermitian matrix
\begin{equation*}
  (F M_F^{-1/2})^*\,\overline{B}\,(F M_F^{-1/2})
  = M_F^{-1/2} F^* Y M_F^{-1/2},
\end{equation*}
real analytic in $\lambda$. The same caps and frame work for all the charges. When $d=1$, write $f=f_1$ and $g=g_1$ in the next formula; orthogonality of $P$ gives the scalar quotient
\begin{equation*}
  b_s(\lambda) = \frac{\langle Pf,Pg\rangle}{\|Pf\|^2}
  = \frac{\langle f,P(\lambda)g\rangle}{\langle f,P(\lambda)f\rangle}
\end{equation*}
with a positive denominator. This scalar formula uses simplicity in the chosen sector.

\paragraph{Vacuum and first excitation.}
By norm resolvent continuity and the common lower bound in Section~\ref{sec:sourced-prop}, the critical vacuum and first excited level continue to disjoint clusters separated from the remaining spectrum for small real $\lambda$; the first excited cluster may split. For the Virasoro charges write
\begin{equation*}
  c_s = q_{s,\mathrm{first}}^{\mathrm{UV}} - q_{s,0}^{\mathrm{UV}},\qquad
  q_{s,1}(R) - q_{s,0}(R) = \kappa^s\bigl(b_{s,1}(\lambda) - b_{s,0}(\lambda)\bigr),
\end{equation*}
where $b_{s,0}$ is the dimensionless vacuum eigenvalue and $b_{s,1}$ is any charge eigenvalue on the continued first cluster. In particular $c_s=b_{s,1}(0)-b_{s,0}(0)$.

In magnetic Ising, spin flip fixes the vacuum descendants and negates $\phi$ and $t_{s-1}$, intertwining both $K$ and the charges at opposite couplings. Uniqueness carries each of the simple vacuum and first excited branches through zero to itself at the opposite parameter. The two analytic charge eigenvalues are even, so their linear terms vanish.

In $E_7$ the first level is simple, whereas in $E_6$ and $P$ it has multiplicity two. By Section~\ref{sec:exact-currents} the critical restriction of each Virasoro charge to the latter spaces is $q_{s,\mathrm{first}}^{\mathrm{UV}}I_2$. The analytic charge matrix differs from this scalar matrix by $O(|\lambda|)$ in operator norm. Applying the difference to any unit eigenvector gives the same bound for the deviation of every charge eigenvalue from $q_{s,\mathrm{first}}^{\mathrm{UV}}$, even at crossings. Together with analyticity on the vacuum line, this proves
\begin{equation*}
  q_{s,1}(R) - q_{s,0}(R) = \kappa^s
  \begin{cases}
    c_s + O(\lambda^2), & \text{magnetic Ising},\quad s=7,11,13,\\
    c_s + O(|\lambda|), & E_7,E_6,P,\quad s=5,7,
  \end{cases}
\end{equation*}
yielding~\eqref{eq:1.13} in magnetic Ising. For each extended spin-four charge, the critical first block is nonzero by Section~\ref{sec:exact-currents}. Choose an ordered eigenvalue with nonzero critical value and follow the same ordered eigenvalue of the restricted Hermitian matrix; the min--max principle bounds its change by $O(|\lambda|)$ as well. The vacuum eigenvalue of the same charge vanishes at $\lambda=0$. Every nonzero critical difference thus persists at sufficiently small $R$ for fixed $h_0$. This completes the proof of Theorem~\ref{thm:cylinder}.

\section{Infinite-Volume Charges and Lorentz Covariance in the Planar Magnetic Ising Model}\label{sec:thm5-part1}

\paragraph{Proof strategy.}
This section and Section~\ref{sec:thm5-part2} establish Theorem~\ref{thm:planar}; here we construct the infinite-volume planar contour charges $Q_{\pm s}$ ($s=7,11,13$), prove that they are nonzero and symmetric on $\mathscr{H}_{\mathrm{OS}}$, and derive their boost covariance~\eqref{eq:1.14} together with the forward spectral condition and mass gap.
Starting from the radial identification of the critical planar Ising field and uniform exterior gluing bounds (Section~\ref{sec:planar-gluing}), we approximate local composite insertions by mixed-boundary phase templates (Section~\ref{sec:mixed-boundary}), construct the Osterwalder--Schrader translation generators, exponential clustering, and nontrivial symmetric contour charges (Section~\ref{sec:os-charges}), and deduce Lorentz covariance and relativistic spectral geometry via the Klein--Landau theorem (Section~\ref{sec:lorentz}).
The logical dependency across Sections~\ref{sec:thm5-part1} and~\ref{sec:thm5-part2} is strictly acyclic: the critical free-boson doubling in Section~\ref{sec:doubling}, the uniform disk and spin-form bounds in Section~\ref{sec:disk-bound}, and the algebraic Ramond residue and detection maps in Section~\ref{sec:local-comm} rely solely on critical chiral and bosonic algebra and are logically independent of Section~\ref{sec:thm5-part1}, whereas the multi-disk magnetic bounds, local transport, and analytic-vector arguments of Sections~\ref{sec:multidisk}--\ref{sec:analytic-vectors} build forward on Sections~\ref{sec:planar-gluing}--\ref{sec:lorentz} without circularity.

Use $z = x + i\tau$, $\theta z = \bar{z}$, and tilt by $e^{h \int \sigma\,d^2z}$. By spin reversal we take $h = h_{\mathrm{mag}} > 0$ and write $\delta = 1/8$, $y = 2 - \delta = 15/8$. Inner products conjugate the first slot. On the diagonal Ising space $\mathscr{H}_{\mathrm{CFT}} = \mathcal{H} = \mathcal{H}_0$, with vacuum, spin $V_\sigma \otimes \bar{V}_\sigma$, and energy sectors, use the scale
\[
  H = L_0 + \bar{L}_0, \quad J = L_0 - \bar{L}_0, \quad A = 1 + H, \quad
  \Pi_j = \mathbf{1}_{\{j\}}(J), \quad \|v\|_{\mathcal{H}_q} = \|A^q v\|
\]
obtained by completing finite-energy states. For $s = 7, 11, 13$ we use the single-insertion Ward identities $d\omega_{\pm s} = 0$ off other supports (established by~\eqref{eq:1.9}--\eqref{eq:1.10} in Section~\ref{sec:thm3}, with explicit rational currents in Table~\ref{tab:currents} and Appendix~\ref{app:currents}), with
\[
  \omega_s = T_{s+1}\,dz + \pi h\,t_{s-1}\,d\bar{z}, \qquad
  \omega_{-s} = \bar{T}_{s+1}\,d\bar{z} + \pi h\,\bar{t}_{s-1}\,dz.
\]
The barred descendants have reversed chirality. We write $\omega_{-s}$ for the reversed form and $S_{\pm s}$ for the operator closures in Section~\ref{sec:os-charges}. The unbarred real descendants have spins $s+1, s-1$, dimensions $s+1, s+1-y$, and unnormalized states satisfying $r^{\Delta_X} \Psi_r^h(X) = \Psi_1^{hr^y}(X) \to |X\rangle$ as $r \downarrow 0$. Write $U_h(t, t_0)$ for transport in log radius $t = \log r$ with generator $-H + h r^y V$, where
\[
  V_f = \int_0^{2\pi} f(\theta)\sigma(e^{i\theta})\,d\theta, \qquad
  V[k] = V_{e^{ik\theta}}, \qquad V = V[0].
\]
Section~\ref{sec:disk-bound} gives a uniform bound on $A^{-p}\sigma(e^{i\alpha})A^{-p}$ for $p = 3/10$.

\subsection{Planar Gluing}\label{sec:planar-gluing}

\paragraph{Identification at criticality.}
Write $s_x$ for a lattice spin at mesh $a$, and choose the positive multiplier $c_{\mathrm{lat}}$ (with $c_{\mathrm{lat}} = C_{\mathrm{lat}}^{-1/2}$ in terms of the lattice two-point amplitude, while the continuum two-point coefficient remains $c_\phi = 1$) so that $c_{\mathrm{lat}} a^{-\delta} s_x$ has limiting two-point function $|z - w|^{-1/4}$. Thus $\sigma_a(f) = c_{\mathrm{lat}} a^y \sum_x f(x) s_x$, with cell averages available for nonsmooth sources. We use the full-plane critical spin correlations in the following normalization. At distinct points the $2n$-point density of the critical law $\mathbb{P}_0$ is
\[
  M_{2n}(z_1,\ldots,z_{2n})
  = \left(2^{-n} \sum_{\substack{\epsilon_i = \pm 1 \\ \sum_i \epsilon_i = 0}}
    \prod_{i<j} |z_i - z_j|^{\epsilon_i \epsilon_j / 2}\right)^{1/2}
\]
with the positive square root. Odd moments vanish by spin reversal. In Section~\ref{sec:doubling} take every doubled spin input to be $X = C_{1/2,1/2}$ in point coordinates. Neutrality leaves precisely the indicated signs, each vertex contributes $1/\sqrt{2}$, and the two chiral contractions together have exponent $\epsilon_i\epsilon_j/2$. Thus the diagonal Ising correlation has exactly this square. It is continuous on the connected configuration space of distinct labelled points and the square is strictly positive there. The identity term in the spin OPE fixes the positive sign by coalescing disjoint pairs, in agreement with ferromagnetic positivity.

Here are details of the passage from lattice correlations to the full-plane statement. The critical pairing inequality~\cite{Aizenman1982} and the two-point estimate bound the normalized $2n$-point cell density in absolute value by
\[
  C^n \sum_{\pi\ \mathrm{pairing}} \prod_{\{i,j\}\in\pi}
  (a \vee |x_i - x_j|)^{-1/4}
  \le (C')^n \sum_{\pi\ \mathrm{pairing}} \prod_{\{i,j\}\in\pi}
  |z_i - z_j|^{-1/4}
\]
for $z_i$ in the cell of $x_i$. This includes coinciding sites since $s_x^2 = 1$. The last function is integrable on compact products by pairwise integration. The union of shrinking diagonal neighborhoods therefore contributes $o(1)$ uniformly in the mesh. Integrating the same bounds at higher even orders gives uniform integrability of all fixed smeared products by H\"older's inequality.

To derive the formula by exhaustion, start with the critical spin correlation theorem of Chelkak, Hongler, and Izyurov~\cite{CHI2015} in a bounded domain with plus boundary conditions. In $B_L$ its unit-normalized $m$-point function has square
\[
  \prod_i \left(\frac{L^2 - |z_i|^2}{L}\right)^{-1/4}
  2^{-m/2} \sum_{\epsilon_i = \pm 1}
  \prod_{i<j} \left|\frac{L(z_i - z_j)}{L^2 - z_i \bar{z}_j}\right|^{\epsilon_i \epsilon_j / 2}.
\]
First smear in a fixed compact set well inside $B_L$. The same domination holds there with possible bounded singleton factors. Indeed one can wire the boundary to a single spin and insert that spin also for odd products in the zero-field pairing inequality. After conditioning it to be plus, interior means are bounded in normalized units by $C L^{-1/8}$ by the one-arm bound~\cite{DCHN2011}. The truncated two-point function is bounded by its free zero-field value by the GHS inequality~\cite{GHS1970} and hence by the plane two-point bound by domain monotonicity. This gives the asserted domination also for plus boundary conditions. The plus and full-plane laws on the compact set admit a monotone coupling with mean absolute difference of smeared spins at most $C\|f\|_1 L^{-1/8}$, by comparison with free and minus boundary conditions and the same one-arm estimate. Higher moments upgrade this comparison to convergence of each fixed product, uniformly in the mesh. After the mesh limit the summand with charge sum $Q = \sum_i \epsilon_i$ carries $L^{-Q^2/4}$ at fixed distinct points. Exhaustion and diagonal removal now give exactly the full-plane formula. In particular the distributional scaling limit of Camia, Garban, and Newman~\cite{CGN2015} has these smeared moments.

In the limit the pairing inequality gives
\[
  \mathbb{E}_0 |\sigma(f)|^{2n} \le (2n-1)!!
  \left(\iint |f(z)f(w)|\,|z-w|^{-1/4}\,d^2z\,d^2w\right)^n
\]
for real tests, with the same absolute-source bound for complex tests. It controls shrinking strips by integrability. For bounded compact $g$ and $1 \le b < \infty$, take an even integer at least $bk$ and less than $bk+2$. The factorial bound gives $\|\sigma(g)^k/k!\|_{L^b} \le C_{b,g}^k k^{k/2}/k!$ for $k \ge 1$, a summable majorant. This holds uniformly before the mesh limit with a fixed constant in the covariance majorant. It permits bounded piecewise smooth sources by approximation, exchange of moments and exponential series, and passage to normalized finite tilts. Write $Z(g) = \mathbb{E}_0 e^{\sigma(g)}$.

\paragraph{Radial identification.}
For $Iw = R^2/\bar{w}$ the source transformation is $g^I(w) = (R/|w|)^{2y} g(Iw)$, including the area Jacobian. Let $\Theta_I$ conjugate coefficients and invert insertions. For products of smeared spins strictly inside the circle, initially away from zero, the preceding moment equality and radial adjunction in the diagonal theory give
\[
  \mathbb{E}_0[(\Theta_I F)G] = \langle \Psi_R^0(F), \Psi_R^0(G)\rangle.
\]
Indeed one first integrates the separated identity with the collision neighborhoods removed, then uses the integrable majorant on the reflected products as well. The exponential bounds extend this equality to characteristics and finite source exponentials. Inversion preserves critical moments by the formula for $M_{2n}$. Thus cutting an interior source away from zero and passing in norm is justified by the small-disk moment estimate, even when its image has unbounded support. Boundary strips are removed in the same way. This gives radial positivity and the isometry on the zero-norm quotient. In particular an inverse of a source extending towards infinity is used only with its finite exterior cutoff, as detailed below.

The closed span of interior characteristics $e^{i\sigma(f)}$ for real smooth tests contains polynomials by differentiation and reduces $e^{-uH}, e^{i\phi J}$ by invariance under operators and adjoints, hence admits joint projections. Outside a contracted vector one can insert separated spins by polynomial approximation and point smoothing, since positive radial gaps absorb adjacent $A^p$ factors. Equal radii follow by continuity of separated reflected correlations. In the convergent expansion
\[
  |u|^{1/4}\sigma(z+u)\sigma(z) = 1 + |u|\varepsilon(z)/2 + \bigl(u^2 T(z) + \bar{u}^2 \bar{T}(\bar{z})\bigr)/4 + \cdots
\]
the stress coefficient is $2(1/16)/(1/2)$. After finite-energy projection subtract one and divide the mean by $|u|/2$ to extract $\varepsilon$. Harmonics $\pm 2$ divided by $|u|^2/4$ extract the stresses since dimension-two energy descendants have spins $\pm 1$. Between energy levels each stress selects one Virasoro mode. Thus the vacuum, projected spin and energy states, and all descendants lie in the span.

The joint projections used here are those of $H, J$. A contracted finite-level input can be approximated before a further small contraction, so the separated insertions used in the OPE act on a norm-convergent sequence. This proves totality on every interior disk, also with a fixed smaller concentric disk of test supports since a positive radial contraction has dense range. Reflection gives total exterior characteristics separated by a collar, with an additional small central cutoff before reflection if compact exterior support is required.

\paragraph{Identification in the magnetic field.}
Let $\mathbb{P}_h$ be the full-plane magnetic scaling limit~\cite{CGN2016} with lattice field $c_{\mathrm{lat}} a^y h$. For real compactly supported tests $f$ we claim
\[
  \mathbb{E}_h e^{i\sigma(f)}
  = \lim_{L\to\infty} \frac{Z(h\mathbf{1}_{B_L} + if)}{Z(h\mathbf{1}_{B_L})}.
\]
For two ordered nonnegative lattice fields agreeing in $B_L$, integrate each spin covariance against the exterior field increment. GHS~\cite{GHS1970} bounds the result from above by removing the common background along the interpolation. The resulting increment at a site in a fixed compact set inside $B_{L/2}$ is bounded by the zero-field plus-boundary mean in $B_L$, at most $C(a/L)^{1/8}$. Finite-volume comparison followed by exhaustion gives the same estimate for infinite backgrounds. Monotone coupling and $|e^{iu} - e^{iv}| \le |u - v|$ therefore bound the characteristic difference by
\[
  C_f a^y a^{-2} (a/L)^{1/8} = C_f L^{-1/8}.
\]
Compare unordered nonnegative backgrounds through their pointwise maximum. In particular this estimate compares the full lattice field to the $B_L$-restricted field \emph{before} taking $a \downarrow 0$. At fixed $L$ the restricted expectation is the normalized tilt of the critical lattice law. The preceding exponential integrability and boundary-strip approximation give the displayed ratio in the mesh limit, with positive denominator. Only then take $L \to \infty$. The same estimate compares exhaustions containing an increasing ball about the tests. Critical Euclidean invariance and the comparison with translated or rotated exhaustions prove Euclidean invariance of $\mathbb{P}_h$, including reflection. The estimate is uniform down to $h = 0$.

\paragraph{Exterior vectors.}
For $L > R$ put $g_L = h\mathbf{1}_{\{R < |w| < L\}}$ and let $w_L$ be the critical state of its reflected exponential divided by $Z(g_L)$. At every finite $L$,
\[
  g_L^I(w) = h(R/|w|)^{2y}\mathbf{1}_{\{R^2/L < |w| < R\}}, \qquad
  Z(g_L^I) = Z(g_L),
\]
\[
  \|w_L\|^2 = \mathcal{R}(g_L, g_L^I), \qquad
  \mathcal{R}(g, k) = \frac{Z(g+k)}{Z(g)Z(k)}.
\]
When an exterior characteristic is present, form the interior state of the conjugated reflection of the whole exterior observable, so that the first slot gives the original phase. Taking absolute values in the reflected pairing preserves the norm bound. All calculations use the indicated cutoff. No integral of an uncut $|w|^{-15/4}$ source at zero is taken.

For nonnegative $g, k$ supported respectively outside $B_R$ and inside $B_{R/2}$, lattice monotonicity bounds $Z(g+k)/Z(g)$ by the plus expectation of $e^{\sigma(k)}$ in $B_R$. At zero field FK-Ising RSW~\cite{DCHN2011} gives probability $\ge p_0 > 0$ of an open circuit between radii $5R/8$ and $7R/8$. Explore the outermost such circuit from outside. Plus coloring (probability $1/2$ in the Edwards--Sokal coupling~\cite{EdwardsSokal1988}) gives plus boundary inside by the Markov property. Hence $Z(k)$ dominates $(p_0/2)$ times the preceding expectation by domain monotonicity. Finite-source convergence gives $\mathcal{R} \le 2/p_0$.
The defect of subadditivity of $\log\mathcal{R}$ on adding $g_1, g_2$ is the unit-cube integral of $(\log Z)'''(u g_1 + v g_2 + w k)[g_1, g_2, k]$ by finite differences, nonpositive by GHS~\cite{GHS1970} in either slot. Split at $2R$ and inversely at $R/2$. Near exterior against far inverse uses separation at $R$, both far exterior pairs at $2R$, and the near pair for $g_L, g_L^I$ costs at most $Z(2^{2y}h\mathbf{1}_{B_{2R}})$ since denominators are at least one.

By FKG~\cite{FKG1971} applied to log derivatives, $\langle w_L, w_M\rangle = \mathcal{R}(g_L^I, g_M)$ increases in both arguments. The diagonal and cross terms approach one finite supremum, so $w_L$ converges strongly. More generally the same near-and-far argument bounds $\mathcal{R}(g, g^I)$ uniformly for nonnegative finite exterior $g$ bounded by a fixed constant on $R < |w| < 2R$, regardless of its size farther out. For exterior phases, testing against interior characteristics gives convergence by the lattice comparison just proved, now for backgrounds with the common hole. Density and the uniform norm bound give weak convergence. Finally
\[
  \frac{Z(g_L + h\mathbf{1}_{B_R})}{Z(g_L)}
  = \langle w_L, \Psi_R^0(e^{h\sigma(\mathbf{1}_{B_R})})\rangle
\]
converges and is at least one by FKG. Dividing the glued pairings by this hole-filling factor gives the characteristic functional already identified with $\mathbb{P}_h$. Throughout, limits involving inverted exteriors are limits of pairings or Hilbert vectors with the finite cutoffs in place.

\subsection{Mixed Boundary Approximants}\label{sec:mixed-boundary}

For nonspectral $\beta > 2(s+1)$ set $P_< = \mathbf{1}_{\{H < \beta\}}$, $P_> = 1 - P_<$ with gaps $\gamma_-, \gamma_+$ from $\beta$. Put $l = \log(R/\epsilon)$, $v(r) = h(\epsilon e^r)^y V$, $m(t) = \min(t, 1)$. For $b = P_> b$ solve
\[
  u(t) = e^{-tH}b + \int_0^t e^{-(t-r)H} P_> v(r) u(r)\,dr
         - \int_t^l e^{(r-t)H} P_< v(r) u(r)\,dr.
\]
In $\sup_{0 < t \le l} e^{\beta t} m(t)^p \|A^p u(t)\|$ the free term costs $C_\beta \|b\|$. Spectral maximization bounds the integral norm by $C_\beta |h| R^y$ times
\[
  m(t)^p \int_0^t e^{-\gamma_+(t-r)}\bigl(1 + (t-r)^{-2p}\bigr)m(r)^{-p}\,dr + \frac{1}{\gamma_-},
\]
using $m(t) \le m(r)$ backwards. For $t \le 1$ the weighted integral costs $2 t^{1-2p}\mathrm{B}(1-p, 1-2p)$, otherwise split at $1/2$ using integrability at zero and exponential decay. Shrink $R$ for contraction factor $< 1/2$. At zero
\[
  P_< u(0) = G_{\epsilon, R} b, \qquad
  \|G_{\epsilon, R}\| \le C_\beta |h| R^y \int_0^\infty e^{-\gamma_- r} m(r)^{-p}\,dr.
\]
The upper correction has norm at most $C\|b\|\int_0^t (t-r)^{-p} r^{-p}\,dr = O(t^{1-2p})\|b\|$ up to time one. Splitting the backward integral gives forward transport from this graph and $\|u(t)\| \le C_\beta e^{-\beta t}\|b\|$ by the short and weighted bounds.

By density choose characteristics with unit-disk states $E_j(\lambda)$ at tilt $\lambda$ such that $M_0 = (P_< E_j(0))_j$ is invertible. Reflected moments give norm continuity. Thus for $M_{\epsilon, R} = ((P_< - G_{\epsilon, R} P_>) E_j(h\epsilon^y))_j$ shrinking $R$ gives $\|M_0^{-1}(M_{\epsilon, R} - M_0)\| < 1/2$, hence $\|M_{\epsilon, R}^{-1}\| \le 2\|M_0^{-1}\|$ by Neumann inversion. Set
\[
  \begin{aligned}
    c &= M_{\epsilon, R}^{-1}(P_< - G_{\epsilon, R} P_>)\epsilon^{\Delta_X}\Psi_\epsilon^h(X), \\
    X_\epsilon^{\mathrm{app}}(z) &= \epsilon^{-\Delta_X} \sum_j c_j e^{i\sigma(\epsilon^{-y} f_j((\cdot - z)/\epsilon))}.
  \end{aligned}
\]
The scaled difference is bounded on the initial graph, so for $\epsilon \le r \le R$
\[
  \|\Psi_r^h(X_\epsilon^{\mathrm{app}}) - \Psi_r^h(X)\|
  \le C \epsilon^{-\Delta_X}(\epsilon/r)^\beta.
\]

All these estimates on a finite disk hold on compact sets of complex $h$ after reducing the matching radius $R$ using $\sup|h|$. The graph integral uses absolute bounds, the Neumann series is locally uniformly holomorphic, and the columns are holomorphic by the reflected moment estimate applied to their norm-convergent power series. The same conclusions hold for the matched coefficients by the local transport expansion of the single insertion. Reflected copies use conjugated coefficients.

\subsection{Osterwalder--Schrader Translations, Clustering, and Nonzero Symmetric Charges}\label{sec:os-charges}

\paragraph{Construction of the translation operators.}
Let $\mathcal{D}_0$ be the span of $e^{i\sigma(f)}$ for real smooth tests compactly supported strictly below the real axis, including $1$. Use the same notation for its image in the Osterwalder--Schrader (OS) space~\cite{OS1973,OS1975}. Write $\Theta$ for conjugation with reflection $\theta$. Lattice reflection positivity in the uniform real field passes to the form
\[
  \langle G, F\rangle_{\mathrm{OS}} = \mathbb{E}_h[(\Theta G)F]
\]
by joint convergence of the bounded characteristics, taking reflection-symmetric meshes. By Euclidean invariance and Cauchy--Schwarz, $\|F\|_{\mathrm{OS}} \le \|F\|_{L^2(\mathbb{P}_h)}$. Finite-dimensional Fourier uniqueness and cylinder approximation give density of this span in the lower-half-plane $L^2$ space and hence in its OS quotient completion $\mathscr{H}_{\mathrm{OS}}$. Write $\Omega = [1]$.

On tests let $T_t$, $t \ge 0$, shift supports down by $it$, i.e.\ $z \mapsto z - it$, and let $U_x$ shift them to the right by $x \in \mathbb{R}$. The semigroup and group laws and mutual commutation hold before quotienting. Reflection reverses the time displacement and preserves the spatial one. Translation invariance thus makes $T_t$ symmetric for the semidefinite form and $U_x$ isometric with inverse $U_{-x}$. In particular
\[
  \|T_t F\|_{\mathrm{OS}}^2
  = \langle F, T_{2t} F\rangle_{\mathrm{OS}}
  \le \|F\|_{\mathrm{OS}} \|T_{2t} F\|_{\mathrm{OS}}.
\]
This already annihilates null vectors in seminorm. For $k \ge 1$, iteration gives
\[
  \|T_t F\|_{\mathrm{OS}}
  \le \|F\|_{\mathrm{OS}}^{1 - 2^{-k}} \|T_{2^k t} F\|_{\mathrm{OS}}^{2^{-k}}
  \le \|F\|_{\mathrm{OS}}^{1 - 2^{-k}} \|F\|_{L^2(\mathbb{P}_h)}^{2^{-k}}.
\]
Taking $k \to \infty$ proves contractivity. Both actions descend and extend by continuity. Translations of smooth tests are continuous in the test topology, so evaluation against the random distribution followed by bounded convergence gives $L^2$, hence OS, continuity on the span. The uniform operator bounds give strong continuity everywhere. Each $T_t$ is self-adjoint and positive since $T_t = T_{t/2}^2$. The spectral theorem for the strongly continuous self-adjoint contraction semigroup and the unitary group gives
\[
  T_t = e^{-t H_{\mathrm{phys}}}, \quad H_{\mathrm{phys}} \ge 0, \qquad
  U_x = e^{-ixP}, \quad P = P^*.
\]
The operators still commute for every $t, x$. Thus the spectral projections of the two generators commute, for example by the spectral calculus of $T_1$ and uniqueness for the unitary group. This construction is independent of any spectral cone bound.

\paragraph{Local insertions and decay.}
Keep $z$ below and separated from the axis and $F$. For $D_\epsilon = X_\epsilon^{\mathrm{app}} - X_{\epsilon'}^{\mathrm{app}}$, $\epsilon/2 \le \epsilon' \le \epsilon$, apply the fixed-radius estimate only at $z$. The reflection costs $C\epsilon^{-\Delta_X}$ in coefficients by uniform exterior bounds. Thus
\[
  \|D_\epsilon(z)F\|_{\mathrm{OS}}^2 \le C\epsilon^{\beta - 2\Delta_X}.
\]
Dyadic summation and intermediate comparisons give uniform convergence to $X(z)F$ with error $O(\epsilon^{\beta/2 - \Delta_X})$, continuous by translation and unique by density.

Work first under the unique infinite-volume uniform-field lattice Ising measure $\mathbb{P}_{h,a}$ on $a\mathbb{Z}^2$ at mesh $a > 0$ and field $h = h_{\mathrm{mag}} > 0$ (the thermodynamic limit $L \to \infty$ of finite-volume lattice Ising measures at fixed $a, h > 0$), where $\sigma_a(f) = a^2 \sum_x f(x) X_a(x)$ depends on only finitely many bounded spins in the compact support of $f$ as in Section~\ref{sec:planar-gluing}. For either real component $U_a$ of $e^{i\sigma_a(f)}$, both $\sigma_a(|f|) \pm U_a$ are nondecreasing in the spins by the $1$-Lipschitz bound. Passing the finite-volume lattice FKG inequality~\cite{FKG1971} to $\mathbb{P}_{h,a}$, pairing with the analogues for $g$, adding equal-sign FKG inequalities for the lower bound and opposite-sign ones for the upper, and summing the four real and imaginary terms gives
\[
  |\operatorname{Cov}_{h,a}(e^{i\sigma_a(f)}, e^{i\sigma_a(g)})|
  \le 4\operatorname{Cov}_{h,a}\bigl(\sigma_a(|f|), \sigma_a(|g|)\bigr).
\]
For separated supports at distance $d \ge 1$, apply the uniform infinite-lattice truncated two-point bound of Camia, Jiang, and Newman~\cite{CJN2020} recorded in Section~\ref{sec:prelim}, $0 \le \operatorname{Cov}_{h,a}(X_a(x), X_a(y)) \le C_{h_{\mathrm{mag}}} |x-y|^{-1/4} e^{-m_{h_{\mathrm{mag}}}|x-y|}$ for $|x-y| \ge 1$ (with $m = m_{h_{\mathrm{mag}}} > 0$), directly to $\mathbb{P}_{h,a}$ before sending $a \downarrow 0$. Taking $a \downarrow 0$ via the near-critical scaling-limit weak convergence $\sigma_a \to \sigma$~\cite{CGN2016} on the bounded characteristic functionals on the left and Riemann-sum convergence of the continuous compactly supported integrand on the right immediately yields
\[
  \begin{aligned}
    |\operatorname{Cov}_h(e^{i\sigma(f)}, e^{i\sigma(g)})|
    &\le 4 C_{h_{\mathrm{mag}}} \iint |f(x)|\,|g(y)|\,|x-y|^{-1/4} e^{-m_{h_{\mathrm{mag}}}|x-y|}\,dx\,dy \\
    &\le 4 C_{h_{\mathrm{mag}}} \|f\|_1 \|g\|_1 e^{-m_{h_{\mathrm{mag}}} d},
  \end{aligned}
\]
without requiring smoothness of $|f|, |g|$ or a separate $L^2$ limit of $\sigma_a(|f|)$.

A template source has norm $\epsilon^\delta \|f_j\|_1$. Thus radial replacement and this phase covariance estimate bound the covariance of $X$ with a fixed characteristic by $C(\epsilon^{\beta - \Delta_X} + \epsilon^{-\Delta_X} e^{-md})$. Taking $\epsilon = e^{-\eta d}$ for small $\eta > 0$ gives exponential decay. Rotation invariance gives zero mean by nonzero spin.

For lower insertions $z, w$ away from the axis and $F$ put $d = \min(\operatorname{dist}(z, \operatorname{supp} F \cup \operatorname{supp} \Theta F), |z - \theta w|)$. Fixed-scale comparison bounds $\|X(z)F\|, \|Y(w)F\|$. Replacing both in their inner product costs $O(\epsilon^{\beta/2 - \max(\Delta_X, \Delta_Y)})$ by Cauchy--Schwarz. Isolating $z$ bounds covariance by $C\epsilon^{-\Delta_X - \Delta_Y} e^{-md}$, and the product of means by $C\epsilon^{\beta - \Delta_X - \Delta_Y}$ since the first approximates zero. Choosing smaller $\eta$ gives $|\langle Y(w)F, X(z)F\rangle_{\mathrm{OS}}| \le C e^{-m'd}$. Average each vertical edge of a rectangle enclosing $F$ at $\pm x$ against $L^{-1}\rho(x/L)$ for a smooth probability density on $(1, 2)$. For depths $t, t' \in [t_0, L]$, $d \ge c(|x-x'| + t + t')$ by reflected distance and compact support. Hence
\[
  \|V_L\|_{\mathrm{OS}}^2
  \le C L^{-2} \int_L^{2L}\!\int_L^{2L} e^{-c'|x-x'|}\,dx\,dx'
  \left(\int_{t_0}^L e^{-c't}\,dt\right)^2 = O(L^{-1}).
\]
The bottom costs $C L^2 e^{-cL}$ in squared norm, leaving the oriented top with smooth spatial cutoff.

\paragraph{Contour operators.}
For $a = \pm s$ define
\[
  Q_a F = \frac{1}{2\pi} \oint_{C_F} \omega_a F
\]
on characteristics, with a counterclockwise contour $C_F$ below the real axis enclosing the support of $F$ (Figure~\ref{fig:planar-ising}), and extend linearly. Continuity permits integration. The single-insertion closedness tested against characteristics permits deformation by smoothing, so $Q_a\Omega = 0$. A common contour works for finite linear combinations. Real Ward identities preserve the real descendants under conjugated reflection and $\overline{dz} = d(\theta z)$. The reflected parametrization is clockwise. Single-insertion decay kills the outer circle, giving
\[
  \begin{aligned}
    \langle Q_a G, F\rangle_{\mathrm{OS}}
    &= -\frac{1}{2\pi} \oint_{C_{\Theta G}} \mathbb{E}_h[\omega_a(\Theta G)F] \\
    &= \frac{1}{2\pi} \oint_{C_F} \mathbb{E}_h[\omega_a(\Theta G)F]
     = \langle G, Q_a F\rangle_{\mathrm{OS}}.
  \end{aligned}
\]
A null $F$ therefore gives $Q_a F = 0$ by density. Symmetry implies closability. Translating both support and contour intertwines $Q_a$ on $\mathcal{D}_0$ with the bounded $T_t, U_x$ constructed above. These operators and their adjoints preserve $\mathcal{D}_0$, so their diagonal actions preserve the graph of the closure $S_a = \operatorname{cl}(Q_a)$ by graph approximation. The graph projection thus commutes with the diagonal joint spectral projections of $H_{\mathrm{phys}}, P$. Each joint projection preserves $D(S_a)$ and intertwines $S_a$ there.

\paragraph{Non-triviality.}
Shrink coordinates by $r$ and scale phase sources by $r^{-y}$. In restored coordinates truncating $hr^y$ at $L$ costs $O(L^{-1/8})$ on characteristics by Section~\ref{sec:planar-gluing}. At fixed $L$ the tilt tends to one by exponential integrability. Taking $L \to \infty$ and using density gives weak critical exterior convergence. Interior states converge strongly, with uniform bounds on separated contours. Thus $r^s$ times the matrix element tends by domination to the critical integral of $T_{s+1}\,dz/(2\pi)$, the other term carrying $r^y$.

For quasi-primary $W = T_{s+1}$, $d = s+1$, put $a_s = \langle\sigma|W(1)|\sigma\rangle$. Global covariance gives
\[
  \langle W(z)\sigma(w)\sigma(x)\rangle_0
  = a_s |w-x|^{-1/4} (z-w)^{-d} \bigl(1 + (z-w)/(w-x)\bigr)^{-d}.
\]
The residue is $C_s |w-x|^{-1/4} (w-x)^{-s}$, with
\[
  C_s = (-1)^s \binom{2s}{s} a_s, \qquad
  (C_7, C_{11}, C_{13}) = (-3432 a_7, -705432 a_{11}, -10400600 a_{13}).
\]
For the normalization in Table~\ref{tab:currents} (see also Appendix~\ref{app:currents}), $a_7 = -6321/16$ gives $C_7 = (-3432)(-6321/16) = 2711709/2$. The planar integral with prefactor $1/(2\pi)$ gives $i$ times the residue. The argument in Section~\ref{sec:local-comm} proves the general detection statement and rationality for nonzero rational conserved quasi-primary representatives. Smearing near two points on opposite sides of the axis gives a nonzero mixed derivative of the entire critical characteristic pairing, detecting phases with nonzero magnetic matrix element at small scale.

Reexpanding $T(w)W(z)$ about $w$ gives a simple pole in $z - w$ with coefficient
\[
  (d-1)DW + \sum_{k\ge 1} \frac{(-1)^k}{(k+1)!} D^{k+1} L_k W, \qquad D = L_{-1}.
\]
Translation and double poles give $-DW, dDW$. Pairing with $DW$ kills the sum by $L_1^2 DW = 0$, leaving $2d(d-1)\|W\|^2 > 0$. By Section~\ref{sec:planar-gluing} extract both tests in separated disks before integration. Vanishing characteristic pairings would kill all derivatives and projected coefficients. Thus $Q_s \neq 0$, and spatial reflection gives the nonzero opposite chirality.

\subsection{Lorentz Covariance}\label{sec:lorentz}

For $0 < \alpha < \pi/2$ let $\mathcal{D}_\alpha$ be the span of the characteristics whose compact supports $K$ satisfy
\[
  \max_{z\in K,\ |\phi|\le \alpha} \Im(e^{i\phi} z) < 0
\]
and include the constant. These domains decrease as $\alpha$ increases and their union is $\mathcal{D}_0$. Each is total. Indeed for every compact lower support all sufficiently deep downward translates belong to this angular margin. Orthogonality to them extends to all positive depths by analyticity of the heat semigroup and to depth zero by strong continuity. On representatives active rotation $R_\phi$ sends $\mathcal{D}_\alpha$ into $\mathcal{D}_{\alpha - |\phi|}$ for $|\phi| < \alpha$, with the local composition law whenever the sum of the absolute angles is less than $\alpha$. Since $\theta R_\phi = R_{-\phi}\theta$, Euclidean invariance gives $\langle G, R_\phi F\rangle_{\mathrm{OS}} = \langle R_\phi G, F\rangle_{\mathrm{OS}}$ on common admissible tests. Testing against the total $\mathcal{D}_\alpha$ gives descent through null vectors. Continuity follows by rotating smooth tests and bounded convergence. These are the nested dense domains, symmetry, local composition, and continuity hypotheses of the Klein--Landau symmetric local semigroup theorem~\cite{KleinLandau1981}. It gives $R_\phi F = e^{\phi K_{\mathrm{B}}} F$ locally for a self-adjoint $K_{\mathrm{B}}$.

Choose a common angular margin for support, contour, and templates. Rotate finite contour sums and pass by Sections~\ref{sec:mixed-boundary}--\ref{sec:os-charges} and closedness of $e^{\phi K_{\mathrm{B}}}$. Transport preserves spin. Thus the factors $e^{i(s+1)\phi} e^{-i\phi}$ and $e^{i(s-1)\phi} e^{i\phi}$ coincide, with conjugates for the partner. Thus $e^{\phi K_{\mathrm{B}}} Q_a F = e^{ia\phi} Q_a R_\phi F$ for both signs of small $\phi$. By spectral calculus
\[
  \bigl(e^{z K_{\mathrm{B}}} F,\ e^{-iaz} e^{z K_{\mathrm{B}}} Q_a F\bigr)
\]
is holomorphic on a vertical strip. Its projection onto $\Gamma(S_a)^\perp$ vanishes on the real interval, hence throughout. Set $z = i\chi$, $B(\chi) = e^{i\chi K_{\mathrm{B}}}$, extend by graph density, and use $-\chi$ for equality. Then
\[
  B(\chi) D(S_a) = D(S_a), \qquad B(-\chi) S_a B(\chi) = e^{a\chi} S_a,
\]
establishing~\eqref{eq:1.14}.

For $b > 0$,
\[
  \langle e^{\bar{z} K_{\mathrm{B}}} F,\ e^{-b H_{\mathrm{phys}}/\cos z} e^{-z K_{\mathrm{B}}} F\rangle
\]
is holomorphic on a narrower strip by first-slot conjugation and $\Re(1/\cos z) > 0$. Rotating the displacement gives $\int e^{-bE - ibp\tan z}\,d\mu_F$ in the joint spectral measure. Put $\tan z = iv$. Fourier analyticity gives all even moments of $e^{-bE}\mu_F$ by integrating $(2\sin(tp/2)/t)^{2n}$, using Taylor bounds on centered differences, Fatou, and then dominated convergence. The even series has nonnegative coefficients, so radius below one forces a positive singularity by Pringsheim's theorem, impossible along $z = i\operatorname{arctanh} v$. Monotone convergence of the $\cosh$ series gives exponential integrability for $|v| < 1$. At $z = i\chi$ both outer vectors are $B(-\chi)F$, so $\int e^{-b(E - p\tanh\chi)}\,d\mu_F \le \|F\|^2$. Taking $b \to \infty$ and $\tanh\chi \to \pm 1$ gives $E \ge |p|$ by density. Polarization and semigroup uniqueness give $B(\chi) H_{\mathrm{phys}} B(-\chi) = H_{\mathrm{phys}}\cosh\chi - P\sinh\chi$. Comparing $\sinh$ coefficients under composition interchanges $P$ and $H_{\mathrm{phys}}$. Centered characteristic heat correlations are $O_F(e^{-mb})$ by Section~\ref{sec:os-charges} and spin decay. Positivity excludes $[0, m)$ on $\Omega^\perp$ by density. Boosting to rest or along null rays gives $E^2 - p^2 \ge m^2$ off vacuum.

\begin{remark}\label{rem:covariant-extensions}
Spatial reflection with conjugation $\mathcal{J}$ commutes with $S_a$ since spins are even and differential and orientation signs cancel. Antiunitarity cancels momentum and boost sign reversals, preserving energy. Massive imprimitivity~\cite{Mackey1949} gives fibers $\mathcal{K}_M$ over $d\nu(M)\,d\eta$, $(E, p) = M(\cosh\eta, \sinh\eta)$, with boosts shifting arguments by $-\chi$. Spectral compatibility decomposes the graph~\cite{Dixmier1969}. Graph projections of $e^{-a\eta} S_a(M, \eta)$ are invariant almost everywhere for each shift. Fubini in shift and rapidity on countably many matrix entries removes rapidity dependence. Thus $S_a = e^{a\eta} q(M)$ and likewise $\mathcal{J} = J_M$. Project measurable total sections onto $\ker(q^* - i)$ and orthonormalize, skipping zeros. Mapping this basis linearly to its $J_M$-images gives a measurable unitary $U_M$ onto $\ker(q^* + i)$. Adjoining $u + U_M u \mapsto i(u - U_M u)$ by the von Neumann formula~\cite{vonNeumann1930} yields self-adjoint fibers. Multiplication by $e^{a\eta}$ and zero on the vacuum give a covariant extension.
\end{remark}

\section{Multi-Disk Bounds, Analytic Vectors, and Strong Commutativity}\label{sec:thm5-part2}

\paragraph{Proof strategy.}
We complete the proof of Theorem~\ref{thm:planar} by establishing the uniform multi-disk sphere bound~\eqref{eq:1.17}, constructing domains for arbitrary finite words in the closed planar charges $S_{\pm s}$, and proving essential self-adjointness and joint strong commutativity of the eight operators~\eqref{eq:1.15}.
Sections~\ref{sec:doubling} and~\ref{sec:disk-bound} realize the squared diagonal Ising amplitudes inside a radius-one lattice free boson to deduce~\eqref{eq:1.17} and the weighted spin bound, which Section~\ref{sec:multidisk} combines with an empty-annulus expansion to control multiple magnetic insertions and establish the super-factorial norm bound $C^{n+1}n^{(s+1)n}$ in~\eqref{eq:1.16}.
Section~\ref{sec:local-comm} proves local exactness of every commutator one-form $\delta_a^{\mathrm{pl}}\omega_b = d\mathcal{U}$ via center-differentiation transport and a Ramond-sector residue certificate, enabling Section~\ref{sec:analytic-vectors} to combine boost covariance with low-energy projections to construct a common dense space of analytic vectors via~\eqref{eq:1.16}, while Section~\ref{sec:limits} records the direct obstructions that rule out simpler heat-smoothing or covariance-only arguments.

\subsection{Free-Boson Doubling}\label{sec:doubling}

Write $\mathcal{A}((z_i, r_i, v_i))$ for finite-state amplitudes in charts $z_i + r_i u$. For the radius-one lattice free boson~\cite{FLM1988} take
\[
  \lambda = (q, \bar{q}) = (n/2 + w, n/2 - w), \quad n, w \in \mathbb{Z}, \qquad
  \epsilon(\lambda, \mu) = (-1)^{w n'}.
\]
The square $2nw$ is even and the cocycle commutator $(-1)^{wn' + nw'}$ cancels vertex exchange. For current $j(z)j(0) \sim z^{-2}$ put $T_b = {:}j^2{:}/2$, $D = V_{2,0} + V_{-2,0}$, $T_\pm = T_b/2 \pm D/4$ and likewise on the right. Opposite terms in $DD$ give $z^{-4}$ times the sum of normal exponentials of $\pm 2(zj + z^2\partial j/2 + \cdots)$, hence poles $2z^{-4} + 8T_b z^{-2} + 4\partial T_b z^{-1}$. Cross terms with $T_b$ each give $2D z^{-2} + \partial D z^{-1}$. Substitution gives commuting stresses of central charge $1/2$, unitary by opposite-charge adjunction.

In the untwisted $\mathbb{Z}_2$-invariant space for charge and current reversal, subtract highest-weight modules orthogonally level by level. Unitary classification~\cite{FQS1984} gives split weights $0, 1/16, 1/2$. Comparing their sums $0, 1/16, 1/8, 1/2, 9/16, 1$ with $q^2/2 + N$ permits only $0, \pm 1/2, \pm 1$, with oscillators only at zero charge. Since $q - \bar{q}$ is even, zero charges give $1, W = j\bar{j}$ by parity, equal half charges give $X = C_{1/2,1/2}$, and signed units give
\[
  C_{u,v} = \frac{V_{u,v} + V_{-u,-v}}{\sqrt{2}}, \qquad
  E_{1,2} = \frac{C_{1,1} \pm C_{1,-1}}{\sqrt{2}}.
\]
Both plus zero modes act on these cosines by $(1 + \text{interchange})/4$ from the double pole. Positive modes vanish by energy or absence of invariant single currents. Thus the five primaries correspond isometrically under $\iota$ to $1, \varepsilon\otimes\varepsilon, \sigma\otimes\sigma, \varepsilon\otimes 1, 1\otimes\varepsilon$, respectively. Current contractions give $q\bar{q}$ on opposite charges and equal half charges give $C_{XXC_{1,1}} = 1/\sqrt{2}$ with positive cocycle. Charge conservation and fusion give the nonidentity triples
\[
  C_{E_1 E_2 W} = 1, \qquad C_{XXE_1} = C_{XXE_2} = 1/2, \qquad C_{XXW} = 1/4.
\]

These match the product theory~\cite{Huang1996}. Global covariance fixes coordinate factors. For three points move a split stress with kernel $(u - z_i)^{1-k}$, $k \ge 2$, to the other points. There Taylor expansion uses modes $\ge -1$, lowering total descendant level by at least $k - 1$. For $k = 1$ use the quadratic equal to one at $z_i$ and zero at the others. The infinity contour vanishes by vacuum invariance and residual modes are nonnegative. This fixes descendants in both chiralities without using full derivatives for split translations. Use distinct radii about a generic origin. Resolve identities between them in these five modules since fields preserve invariants. Every finite matrix product agrees by recursion and radial adjunction. Remove cutoffs successively by Cauchy--Schwarz across positive radial gaps. Consequently for $v_i$ each in one sector
\[
  \mathcal{A}\bigl((z_i, r_i, v_i)\bigr)^2 = \mathcal{A}_b\bigl((z_i, r_i, \iota(v_i \otimes v_i))\bigr).
\]
Split general inputs before squaring, paying at most $\sqrt{3}\|v_i\|$ in summed component norms per disk.

In particular, for all inputs equal to unit spins the doubled point amplitude is the neutral vertex sum used in Section~\ref{sec:planar-gluing}. The doubling computation uses the critical field algebra alone, so it is independent of the probabilistic identification there.

\subsection{Uniform Disk Bound}\label{sec:disk-bound}

For disjoint disks of radii $R_i$ assume $\sum q_i = 0$ since nonneutral amplitudes vanish. Put $u = \sum q_i \log\max(R_i, |z - z_i|)$ and $\mathcal{E} = (2\pi)^{-1}\int |\nabla u|^2\,d^2z$. The Laplacian is $2\pi$ times the uniform circle charges. Integration by parts, neutrality, and circle means give
\[
  \prod_i R_i^{q_i^2/2} \prod_{i<j} |z_i - z_j|^{q_i q_j} = e^{-\mathcal{E}/2}.
\]
Expand the other holomorphic logarithms in disk $i$ as constant plus $\sum b_{in}\zeta^n/\sqrt{n}$, $\zeta = (z - z_i)/R_i$. Interior real-part energies sum to $\|b\|^2/2 \le \mathcal{E}$ by orthogonality.

In coordinates for $a_{-n}/\sqrt{n}$, Wick contraction gives up to phase $e^{-\mathcal{E}/2}\exp(b^T x + x^T B x/2)$. Current-charge and current-current contractions differentiate the logarithm once and twice, so $B_{in, jm}$ equals its mixed coefficient times $\sqrt{nm}$, zero within one disk by normal ordering. For finite $x$, $f = -\sum x_{jm}(R_j/(z - z_j))^m/\sqrt{m}$ has regular coefficients $(Bx)_{in}/\sqrt{n}$ by logarithmic expansion. Negative modes are $-x_{in}/\sqrt{n}$. Clockwise integration of the harmonic extensions gives
\[
  0 \le \pi^{-1}\int_{\mathrm{ext}} |f'|^2\,d^2z
    = (2\pi i)^{-1}\oint \bar{f}\,df
    = \|x\|^2 - \|Bx\|^2.
\]

Scale to $r_i = \kappa R_i$, $\kappa = 1/4$, adding $\prod \kappa^{q_i^2/2}$. Put $D_{in,in} = \kappa^n$. Takagi diagonalization of finite compressions of $DBD$ gives $d_k \le \kappa^2$ and transforms $Db$ to $c$. Completing squares in the Gaussian with exponent $-(1 - d_k)u^2 - (1 + d_k)v^2 + 2u\Re c_k - 2v\Im c_k$ gives squared Bargmann norm
\[
  \prod_k (1 - d_k^2)^{-1/2}
  \exp\sum_k \left(\frac{(\Re c_k)^2}{1 - d_k} + \frac{(\Im c_k)^2}{1 + d_k}\right).
\]
The determinant costs $C^N$ since $\sum d_k^2 \le \kappa^2 \|D\|_{\mathrm{HS}}^2 = N\kappa^4/(1 - \kappa^2)$. The exponent is at most $2\kappa^2\mathcal{E}/(1 - \kappa^2) < \mathcal{E}$ for positive energy since $\kappa < 1/\sqrt{3}$. The squared scalar absorbs it. Remove cutoffs by monotone summation. With barred modes lattice Cauchy--Schwarz costs $(\sum_{n,w}\kappa^{n^2/2 + 2w^2})^{N/2}$ dropping neutrality. Square roots, sector splitting, and completion prove the \emph{uniform disk bound} (establishing~\eqref{eq:1.17} with $\eta = 1/4$, illustrated in Figure~\ref{fig:planar-ising})
\[
  \bigl|\mathcal{A}\bigl((z_i, r_i, v_i)_{i=1}^N\bigr)\bigr|
  \le C_0^N \prod_{i=1}^N \|v_i\|
  \qquad (4r_i\text{-disks disjoint}).
\]

For $r_i < R_i/4$ absorb $(4r_i/R_i)^H$ into the corresponding state by concentric contraction.

Also square $\langle v, \sigma(1)u\rangle$ sectorwise using $X$ at doubled energies $\le 2M$. Higher modes annihilate input or miss output. For charge $\alpha = \pm 1/2$ and $C = \alpha\sum_{n\le 2M} a_{-n}/n$, $e^C e^{-C^*} = \exp(\alpha^2\sum_{n\le 2M} 1/(2n)) e^{C - C^*}$ by scalar commutation. Weyl factor, charge shift, and cocycle are unitary. Both chiralities cost $O((1+M)^{1/4})$. Taking square roots and rotating gives $\|P_{\le M}\sigma(e^{i\theta})P_{\le M}\| \le C'(1+M)^{1/8}$ for $P_{\le M} = \mathbf{1}_{[0,M]}(H)$. Weighted dyadic blocks cost $C' 2^{\max(j,k)/8 - p(j+k)}$, summable for $p > 1/8$, giving angular norm continuity by finite blocks.

\subsection{Several Insertions and Closed Products}\label{sec:multidisk}

\paragraph{Reflection of a system of disks.}
Split each level into translation range and orthogonal complement. On chains of lowest weight $h_*$, $[L_1, L_{-1}] = 2L_0$ gives lowering coefficient $\sqrt{n(2h_* + n - 1)}$. Thus $L_1^k/k!$ has squared coefficient $\binom{n}{k}\binom{2h_*+n-1}{k} \le 2^{2n+2h_*}$ by rounding up and binomial summation for $n \ge k \ge 1$. Left multiplication by $2^{-L_0}$ bounds each shift by $2^k$. Summing both chiralities gives
\[
  \|2^{-H} e^{c L_1 + \bar{c}\bar{L}_1}\| \le 4(1 - 2|c|)^{-2}, \qquad |c| < 1/2.
\]
Reflect a disk $(z, r)$ in $B_R$. Its coordinate becomes $Iz - (R^2 r/\bar{z}^2)\bar{u}/(1 + (r/\bar{z})\bar{u})$. After conjugation and rotation, radius $2R^2 r/|z|^2$ leaves the preceding operator with $|c| = r/|z|$ by the special conformal flow. Choose $r$ at most $1/100$ of distances to zero, boundary, and other centers. Enlarged images remain disjoint outside by $|Iz - Iw| = R^2 |z - w|/(|z||w|)$ and $|w| \le |z| + |z - w|$, also taking $w$ on the boundary. Section~\ref{sec:disk-bound} on the reflected square thus bounds the outer norm by $C^N \prod \|v_i\|$.

For a prescribed output disk $B$ and a compact configuration strictly inside it, choose an intermediate disk $B' \Subset B$ containing the fixed contours and the separated interior supports with a positive margin. Its center may be displaced slightly from that of $B$ to miss every prescribed point and contour, including an insertion at the original origin. Work locally in configuration space with this choice fixed and use a finite cover for compact families. For example, for configurations in $B_{R/8}(0)$ one can use $B_{5R/8}(5R/16)$ inside $B_R(0)$. Pure inclusion is contractive since disk automorphisms make the circles concentric, leaving a concentric contraction between unitary boundary maps by $L_1^* = L_{-1}$. With bounded source in the intervening annulus the inclusion is bounded. Indeed the same change of coordinates gives a finite annulus with bounded transformed source, and the ordered integrals with endpoint powers $p$ and intermediate powers $2p$ converge by beta integration. Thus one may work first on a smaller local disk, then transport to any prescribed larger cut. Only the distinguished supports need lie inside the intermediate circle. The background in the remaining region is included in that transport.

\paragraph{The common-scale bound.}
Take $N$ separated fields $X_i$ and a bounded source $g$ equal to $h$ nearby. For this estimate absorb a fixed characteristic $F = e^{i\sigma(f)}$ into the source by adding $if$, supported away from the insertions. The small-scale matching phases stay separate. Let $d_i$ be the minimum of one and distances to other prescribed points, gluing center, boundary, and support of $g - h$. Set $r_{ij} = d_i D^{-j-1}$, $D = 10^4$. Fix total order $K$ in the tilt expansion. Choose each first empty annulus $r_{ij} < |w - z_i| \le D r_{ij}/2$, $j \ge 0$. Write $r_i = r_{i j_i}$. Assign $k_i$ points inside each disk of radius $r_i$, leaving $k = K - \sum k_i$ free points $w$. The indicator $\chi_j(w)$ requires these points outside $D r_i/2$ and all earlier annuli occupied. Those annuli are disjoint, so $\sum j_i \le k$. Multinomial counting replaces $1/K!$ by $1/(k!\prod k_i!)$.

Use common scale $\epsilon$, retaining $r_i \ge \epsilon$. For restricted order $Y_K$ including its factorial,
\[
  \|\Theta_I Y_K\|_2 = \|Y_K\|_2 \le C^K \frac{\sqrt{(2K-1)!!}}{K!}
  \qquad \text{in } L^2(\mathbb{P}_0).
\]
Smear both copies, dominate by the full absolute-source integral by even correlation positivity, and apply pairing. Dominated convergence removes smearing. Invert all $2K$ points away from zero and remove the cut for equality. Here the order bound concerns the background expansion. Real characteristic factors left unexpanded preserve its absolute value. Cauchy--Schwarz gives the radial bound. For fixed $N, \epsilon$ there are at most exponentially many partitions by indices and counts, hence absolute summability. Discarded configurations require $K \ge \min_i \lfloor \log_D(d_i/\epsilon)\rfloor$ by occupancy. The tail of $C^K/\sqrt{K!}$ there beats every fixed power of $\epsilon$, absorbing $\epsilon^{-\sum \Delta_i}$. Sum total orders and regroup. Unrestricted inner sums over $k_i$ give the approximating magnetic states. The remaining weight is $\chi_j(w)\prod g(w_l)/k!$.

For free points let $\rho_l$ be distance to all other points, boundary, and gluing center capped at one. Use radius $\rho_l/1000$, costing $C\rho_l^{-\delta}$ by spin scaling. Exclusion ensures reflection applies. Order free points uniformly at random, writing $\rho_l'$ for distances ignoring later points. A nearest neighbor survives with probability at least half. Jensen on negative logarithms gives $\prod \rho_l^{-\delta} \le \mathbb{E}_{\mathrm{perm}}\prod (\rho_l')^{-2\delta}$. Integrate backwards. Given earlier points the area with $\rho_l' < t$ is at most $C(t + (N + k + 1)t^2)$ by strip and disk areas. Integrate against $2\delta t^{-1 - 2\delta}$ up to $(N + k + 1)^{-1/2}$, then use total area. Since $2\delta < 1$ this costs $C(N + k + 1)^\delta$ per point.

For fixed $N$, Section~\ref{sec:mixed-boundary} bounds inner norms by $C_\beta r_i^{-\Delta_i}$, extending above matching radii by bounded transport, and gives convergence at fixed radii. There are at most $\binom{N+k}{k} \le 2^{N+k}$ choices, with extra radius cost $\le D^{k \max \Delta_i}$. Thus dominated convergence applies by factorial summability. Reestimate the limit using exact norms $C r_i^{-\Delta_i}$, independent of $\beta, N$ for our finite field list. This bounds the critical norm on the cut, and after exterior gluing also the absolute magnetic pairing, by
\[
  C^{N+1} \prod_{i=1}^N d_i^{-\Delta_i}
  \sum_{k\ge 0} \frac{C^k (N+k+1)^{\delta k}}{k!}
  \le (C')^{N+1} \prod_{i=1}^N d_i^{-\Delta_i}
\]
by $N + k + 1 \le (k + 1)e^{N/(k+1)}$ and Stirling's formula.

\paragraph{Local vector limit and independent scales.}
We state the version on a finite disk explicitly. For separated $z_i$ and fixed interior characteristics $F$ as above, write the phase separately again and let $g$ be the bounded background on $B$, equal to $h$ in neighborhoods of the insertions. Define the unnormalized vector
\[
  \Phi_B(\boldsymbol{\epsilon})
  = \Psi_B^0\!\left(e^{\sigma(g\mathbf{1}_B)} F
    \prod_{i=1}^N X_{i,\epsilon_i}^{\mathrm{app}}(z_i)\right).
\]
Then $\Phi_B(\boldsymbol{\epsilon})$ converges in $\mathcal{H}$ to a vector denoted by $\Phi_B(X_1,\ldots,X_N)$, locally uniformly on separated configurations, with all scales tending independently to zero. This includes insertion points on fixed disjoint contours strictly inside the cut, so integration there commutes with the limit. The result is locally uniform for complex couplings on finite disks, with $g$ uniformly bounded there and holomorphic when holomorphic dependence is asserted. For the real magnetic pairing it yields
\begin{equation}\label{eq:8.1}
  \lim_{\epsilon_i \downarrow 0}
  \mathbb{E}_h\!\left[F \prod_{i=1}^N X_{i,\epsilon_i}^{\mathrm{app}}(z_i)\right]
  = \mathbb{E}_h\!\left[F \prod_{i=1}^N X_i(z_i)\right]
\end{equation}
for compact characteristic factors separated from the insertions.

To prove the vector statement, the common-scale argument above already gives a norm limit on $B'$ before exterior pairing. Indeed for fixed selected radii, the inner vectors converge by Section~\ref{sec:mixed-boundary}, and the free-point integral is absolutely dominated in the output norm. On compact sets of couplings choose the matching radius once using Section~\ref{sec:mixed-boundary}. The bound on the discarded orders and the free-point majorant hold with the supremum of the source magnitudes. The inner approximants converge uniformly at fixed positive radii. Uniformity over separated configurations follows also by truncating the summable $k$-tail first, since the finitely many remaining radii are bounded below. Reflection conjugates the source on the second copy. Holomorphy of the vector follows from norm convergence of holomorphic approximants, with no holomorphy assertion for the squared norm.

For unequal scales reflect in $\partial B'$ and compute in the \emph{squared critical norm}. All prescribed disks and their reflected copies have a positive separation for sufficiently small matching radii. Take
\[
  \Delta_* = \sum_i \Delta_i, \qquad \beta > 2\Delta_*
\]
nonspectral and large enough for the individual matches. Change one smallest scale $u$ to $u' \in [u, 2u]$, leaving all others at least $u$. In the reflected pairing for the squared norm of this difference, glue on a fixed matching circle on one side at the changed insertion. The difference there has norm at most $C u^{\beta - \Delta_i}$ by Section~\ref{sec:mixed-boundary}. Expand every other leg, including the reflected difference, into phases. Their coefficient sums cost at most $C u^{-(2\Delta_* - \Delta_i)}$. The remaining exterior functional on the matching circle has bounded norm uniformly in the phases. In fact its norm squared is a second reflected critical pairing. Drop the phases by absolute values and bound the exponentials of the real parts on both sides by Cauchy--Schwarz and the critical exponential estimates of Section~\ref{sec:planar-gluing}. Inverted terms have the same moment bounds by inversion, first with a central cut and then by the small-disk limit in the original coordinates. Equivalently, for a finite source with an inverted tail, H\"older's inequality separates its original and reflected pieces before using the moment bounds. Thus
\[
  \|\Phi_{B'}(\ldots, u, \ldots) - \Phi_{B'}(\ldots, u', \ldots)\|^2
  \le C u^{\beta - 2\Delta_*}.
\]
The same proof compares two templates at equal scale. Doubling a smallest scale up to the current maximum, with a final fractional step if necessary, takes at most $2N$ changes per dyadic range. Summing the square roots gives error $O((\max_i \epsilon_i)^{\beta/2 - \Delta_*})$ relative to the common maximum. Transport across the remaining annulus is bounded uniformly for the fixed margins. This proves joint convergence on $B$ and continuity by uniform approximation. For an iterated limit first hold any subset of the scales fixed and sufficiently small for separation. Expand those approximants into a finite sum of fixed characteristics and apply the same proof to the other legs. The joint error bound relative to the limiting vector, uniform when all scales are below a common maximum, passes to this partial limit. Taking the remaining scales to zero therefore gives the same vector in any order. Equation~\eqref{eq:8.1} follows by pairing with the bounded exterior vectors of Section~\ref{sec:planar-gluing}, or directly by the single-insertion comparison $C u^{\beta - \Delta_*}$. For every fixed finite set of insertions the matching constants may depend on $\beta, N$. The final exponential-in-$N$ estimate above was taken anew on the exact states.

\paragraph{Exterior tests and nested circles.}
For ordinary phases the vector on a larger circle is obtained by sewing the vector on the smaller circle to the intervening region. This follows first for separated smeared polynomials by radial adjunction, then by the exponential bounds, removing boundary strips. For nested round cuts with other insertions still phases the intervening source is bounded at each fixed set of those scales. Its annular operator is bounded by the preceding concentric argument. Hence the same sewing holds after the inner limit. One may now take all other scales to zero by the independent-scale estimate on the larger disk. In particular holding the outer cut fixed while varying an inner contour does not change the local field obtained on their common exterior.

We record the corresponding continuity for an arbitrary vector $v \in \mathcal{H}$ filling a fixed small disk $D$ strictly inside the separation margin. For fixed exterior characteristics and remaining approximants, reflect the exterior of $D$ into $D$ to obtain its critical vector $w$. The amplitude is $\langle w, v\rangle$, with the exterior coefficients conjugated in forming $w$. With a finite exterior source and compact exterior tests the inversion has a cutoff at the center. The same squared-norm comparison applies to $w$ as the remaining scales tend to zero. To see this directly, write its squared norm on the exterior and its reflected copy and do the one-hole replacement on the original exterior side at a remaining insertion. There the matching circle and the local source are unchanged. All other legs cost just their phase coefficients, with the two reflected source factors bounded as above. Starting from a fixed common scale and summing dyadic differences bounds $\|w\|$ and gives convergence in norm. Consequently
\[
  |\langle w, v\rangle| \le C\|v\|,
\]
uniformly in those scales and on compact sets of finite-disk couplings. There is no matching scale or phase expansion on the $v$ leg. A smaller fixed neighborhood of the center of $D$ may be used for moving it, keeping its radius and all margins positive.

For real full-plane pairings the same assertion holds with the exterior normalization of Section~\ref{sec:planar-gluing}. In the reflected square at a finite exterior cutoff let $g_L$ now denote the real field outside $D$ up to that cutoff and $I_D$ the corresponding inversion. After cutting out the replacement disk, the remaining nonnegative background $k$ is bounded near its boundary uniformly in $L$, since that disk stays away from the center of $D$ and its reflected singularity. Its exterior vector has norm at most $C Z(k)$ by the near-and-far estimate of Section~\ref{sec:planar-gluing} on the replacement circle. By monotonicity,
\[
  Z(k) \le Z(g_L + g_L^{I_D}) \le C Z(g_L)^2.
\]
This cancels the two normalizations in the squared norm. The reflected cutoff is retained in both comparisons. Thus the differences are summable uniformly in $L$. At fixed scales the weak exterior limit from Section~\ref{sec:planar-gluing} exists and the hole-filling ratio is bounded below by one. The uniform bound and convergence of differences pass to the limit. This proves continuity against a fixed cap also with the remaining exterior insertions exact.

In particular pair a local contour calculation first with the dense exterior critical characteristics separated by a collar from the output circle. While the other fields are phases, the single-hole Ward identity applies against smooth tests supported away from them, since on the moving hole there is exactly the prescribed source $h$. Pass the identity against these tests by uniform separated convergence, then use density to identify the critical vectors. Identities established for real couplings extend by holomorphy on finite disks. This argument works on any smaller local disk and commutes with transport to a larger cut. For a primitive used in such a test keep its cap at a fixed positive radius inside the margin and use the bound $C\|v\|$ just proved. Thus the scalar pairings and the local distributional identities used in Section~\ref{sec:local-comm} survive both changes of cut and the remaining separated limits.

\paragraph{Domains of products.}
For nested contours around $F \in \mathcal{D}_0$ ordered outside in, form approximating integrals for every suffix of $a_1,\ldots,a_m$. Mixed inner products converge by~\eqref{eq:8.1} on reflected configurations with twice the insertions, increasing $\beta$ accordingly. Thus every suffix converges in norm by the squared difference identity. At fixed inner scales take quadratures in $\mathcal{D}_0$. Applying $Q_{a_j}$ adds the next outer contour by Sections~\ref{sec:mixed-boundary}--\ref{sec:os-charges}. Both sums and images converge with mesh by uniform separated continuity. Closedness puts the fixed inner integral in $D(S_{a_j})$ with image the outer-scale limit. Now remove inner scales. Uniformity in~\eqref{eq:8.1} controls iterated limits. Closedness again gives the longer suffix as image. Starting from the empty suffix proves membership in $D(S_{a_1}\cdots S_{a_m})$ and the product formula.

For $n$ identical charges take nested rectangles in a fixed collar spaced $c/(n+1)$. Lengths stay bounded and all reflected distances satisfy $d_i \ge c'/(n+1)$. Expanding the forms costs at most $C^n$. Taking square roots gives
\[
  \|S_{\pm s}^n F\|_{\mathrm{OS}} \le C_{F,s}^{n+1} n^{(s+1)n}.
\]

\subsection{Local Derivatives and Commutators}\label{sec:local-comm}

\paragraph{Differentiation of the center.}
Put $D = L_{-1}$, $\bar{D} = \bar{L}_{-1}$, $p = 3/10$, $q = 3/5$, so $1/2 < q < 1 - p$. For a continuous $\mathcal{H}_q$-valued transported family $u(r)$, define the boundary expressions
\[
  \begin{aligned}
    \mathcal{L}_{\partial, r} u(r)
    &= r^{-1}\!\left(D - \tfrac{1}{2} h r^y V[-1]\right) u(r), \\
    \mathcal{L}_{\bar{\partial}, r} u(r)
    &= r^{-1}\!\left(\bar{D} - \tfrac{1}{2} h r^y V[+1]\right) u(r).
  \end{aligned}
\]
Here $\partial = \partial_\xi = (\partial_{\Re\xi} - i\partial_{\Im\xi})/2$ and $\bar{\partial} = \partial_{\bar{\xi}} = (\partial_{\Re\xi} + i\partial_{\Im\xi})/2$ differentiate the center with the exterior coordinates fixed. These expressions are a priori in $\mathcal{H}_{q-1}$ by Sections~\ref{sec:disk-bound}--\ref{sec:multidisk}. Indeed the translation chain coefficients grow at most linearly in energy and $V[k]$ maps $\mathcal{H}_p$ to $\mathcal{H}_{-p}$, with $-p > q - 1$.

We will use the following positive-width estimate, also for bounded angular sources. The ordered series of an annular propagator from $\mathcal{H}_{q-1}$ to $\mathcal{H}_q$ has initial, intermediate, and final gap exponents
\[
  (1 - q) + p = \tfrac{7}{10}, \qquad 2p = \tfrac{3}{5}, \qquad q + p = \tfrac{9}{10}.
\]
These follow by estimating each spin between $\mathcal{H}_p$ and $\mathcal{H}_{-p}$ and maximizing the adjacent powers of $A$ against the free heat factors. For $n \ge 1$ insertions and gaps $t_i$ of sum $l$, the integral of $\prod_{i=0}^n t_i^{-\alpha_i}$ in the $n$ ordered times is
\[
  l^{\sum_i (1 - \alpha_i) - 1}
  \frac{\prod_i \Gamma(1 - \alpha_i)}{\Gamma\!\left(\sum_i (1 - \alpha_i)\right)}.
\]
All exponents are strictly below one. The free term is bounded at positive width. Hence the series converges in operator norm locally uniformly for widths in compact subintervals of $(0, \infty)$ and complex couplings in compact sets. On $\mathcal{H}_{q-1}$ itself the last exponent can be taken zero, since $\mathcal{H}_{-p} \subset \mathcal{H}_{q-1}$. Thus the terms with insertions are $O(l^{1 - 7/10})$ for small $l$ on that space, and the propagator tends strongly to the identity there.

Fix $0 < r < R$ and put $r' = r + \eta$, with $0 < \eta$ small enough that $r' + \eta/2 < R$. Place $u(r)$ in $B_r(\xi)$, leave $B_{r'}(\xi) \setminus B_r(\xi)$ free, and put the source $h$ on $B_R(0) \setminus B_{r'}(\xi)$. The output circle $\partial B_R(0)$ stays fixed. Call the output $F_\eta(\xi)$. We first differentiate at $\xi = 0$ for fixed $\eta$ and $|\xi| < \eta/2$. Use the fixed circles of radii $r' - \eta/2$ and $r' + \eta/2$ about zero. They separate the moving source edge from the input and the output. For the estimate at zero one may further take $|\xi| \le \eta/4$, leaving a spare gap on each side of the change of source.

Relative to the unshifted source edge, free affine translation of the input contributes
\[
  \frac{D}{r'}(r/r')^H u(r) = (r/r')^H \frac{D}{r} u(r).
\]
This follows by differentiating the affine chart at the inner fixed circle and using $[H, D] = D$. The displacement in the source indicator is the source point minus the moving center. At $\xi = 0$ the derivative of the exterior indicator against area measure is $-e^{-i\alpha}/2$ times arclength on $|z| = r'$, by the outward normal velocity of the deleted disk. A single source change converges after differentiation to this boundary insertion by angular continuity and the fixed gaps. The arclength and field scaling give $(r')^{1 - \delta}$. For $n \ge 2$ changes, expand about the unshifted propagator. All changed radii lie in a strip of log width $O_\eta(|\xi|)$. The end gaps to the fixed circles are bounded below near zero, while between changed insertions the bound is $C_\eta t^{-2p}$ by the ordered series. Integrating the strip gives a power $n - 2p(n-1)$ with summable beta factors. The sum is $O_\eta(|\xi|^{2 - 2p}) = o_\eta(|\xi|)$. The input translation is differentiable across the free gap, so its product with a single change contributes only higher order to the remainder. It follows that
\[
  \partial F_\eta(0) = U_h(\log R, \log r')
  \left((r/r')^H \frac{D}{r} u(r) - \frac{h}{2}(r')^{1 - \delta} V[-1]\,(r/r')^H u(r)\right).
\]
For $\bar{\partial}$ the normal velocity has factor $-e^{i\alpha}/2$, giving $\bar{D}, V[+1]$. The strip remainder just proved need not be uniform as $\eta \downarrow 0$.

\paragraph{Removing the free collar.}
Keep $r + \eta \le R - \epsilon_0$ with fixed $\epsilon_0 > 0$. We now use a neighborhood $|\xi| < c(\epsilon_0, R)$ independent of $\eta$. In units of $R$ put $c = \xi/R$, $\rho = r'/R$. The disk automorphism $M_a(z) = (z - a)/(1 - \bar{a}z)$ makes the two boundary circles concentric when
\[
  (c - a)(1 - \bar{c}a) + \rho^2 a = 0.
\]
At $c = a = 0$ the real derivative in $a$ is $-(1 - \rho^2)\mathbf{1}$, with $1 - \rho^2 \ge 1 - (1 - \epsilon_0/R)^2 = c_0 > 0$. Uniform implicit inversion on this compact range of $\rho$ gives a smooth solution on a common neighborhood. Shrink it once so that the transformed annulus has width bounded below, and for fixed $r > 0$ also bounded above. Its radius and the transformed source, multiplied by the inverse coordinate dilation to power $y$, are smooth in the parameters through $\eta = 0$.

In the concentric description the input is a centered boundary automorphism applied to $(r/r')^H u(r)$. The automorphism is locally bounded on $\mathcal{H}_q$ and strongly differentiable from $\mathcal{H}_q$ into $\mathcal{H}_{q-1}$. Indeed conjugating $A$ gives locally bounded combinations of identity and the global modes. Their $\mathcal{H}_1$-to-$\mathcal{H}_0$ bounds follow from the chain formula. Unitarity, interpolation, and duality give the bounds on the intermediate positive and negative scales. The generators map $\mathcal{H}_q$ to $\mathcal{H}_{q-1}$ by the same level estimates. Integrating their action first on finite vectors and then using density proves the strong derivative statement.

Rescale log time to a fixed interval. Differentiating the annular source or the ordered-time Jacobian costs at most a constant per factor. A differentiated heat gap introduces a bounded multiple of $tH$ absorbed by halving that gap. The extra factor $O(n+1)$ preserves beta summability. Thus the annular propagator and its first parameter derivatives are uniformly bounded $\mathcal{H}_{q-1} \to \mathcal{H}_q$ on the common neighborhood and continuous there by termwise domination. Put the outgoing automorphism on a finite-energy outer test. Since $(r/r')^H u(r) \to u(r)$ strongly in $\mathcal{H}_q$, the automorphism bounds, strong continuity, and the product rule give convergence of the tested $F_\eta$ and both first derivatives uniformly on a smaller closed neighborhood. In detail the input error and its differentiated image are bounded by $C\|((r/r')^H - 1)u(r)\|_{\mathcal{H}_q}$ in their respective scales. The remaining terms are continuous on a compact parameter set with the input fixed. For each tested function $f_\eta$, integrate
\[
  f_\eta(\xi) - f_\eta(0) = \int_0^1 df_\eta(t\xi)[\xi]\,dt
\]
before taking $\eta \downarrow 0$, and likewise on subsegments. The limit therefore has the indicated derivatives throughout the neighborhood. At zero, writing $F_0$ for the filled annulus without the free collar, we obtain
\[
  \partial F_0(0) = U_h(\log R, \log r)\mathcal{L}_{\partial, r} u(r), \qquad
  \bar{\partial} F_0(0) = U_h(\log R, \log r)\mathcal{L}_{\bar{\partial}, r} u(r).
\]
These identities against finite outer tests determine the derivative vectors. More precisely, before the outgoing automorphism the same product estimates give convergence with first derivatives in $\mathcal{H}_q$. Applying that automorphism gives convergence with first derivatives in $\mathcal{H}_{q-1}$ on the fixed circle. To test on any prescribed larger circle, make the calculation on an intermediate fixed circle first. The spare positive width upgrades this convergence to $\mathcal{H}_q$, so Section~\ref{sec:multidisk} permits arbitrary exterior pairings.

\paragraph{Transport of the derivative.}
Let $W(R)$ denote either first center derivative of the transported primitive on the fixed output circle of radius $R$. It is independent of the chosen input radius inside that circle. Indeed two concentric inner radii about the moving center give identical fillings by transport of $u$ in the annulus between them, for every sufficiently small displacement. With the free collar already removed, take $r \uparrow R$ in the derivative formula in $\mathcal{H}_{q-1}$. Strong continuity at zero width and continuity of $u$ in $\mathcal{H}_q$ give $W(R) = \mathcal{L}_{\partial, R} u(R)$ or $\mathcal{L}_{\bar{\partial}, R} u(R)$ on this initial scale.

For any $0 < r_1 < r_2$, vary the center of an input smaller than $r_1$ with the intermediate gluing circle $\partial B_{r_1}(0)$ fixed. Compose with the fixed outer annulus to $r_2$. The differentiated filling is $U_h(\log r_2, \log r_1) W(r_1)$, also directly by the preceding derivative formula and composition of propagators. In particular for every $r$
\[
  W(r) = U_h(\log r, \log(r/2)) W(r/2).
\]
This step is essential. The formal boundary expression has only $\mathcal{H}_{q-1} = \mathcal{H}_{-2/5}$ regularity a priori. Extending $V$ to that scale even against the vacuum would require $V|0\rangle \in \mathcal{H}_{2/5}$, contrary to the strict $3/8$ threshold in~\eqref{eq:3.4} (Theorem~\ref{thm:energy-domains}). In the displayed identity the free term at width $\log 2$ is bounded from $\mathcal{H}_{q-1}$ to $\mathcal{H}_q$, and the terms with insertions have the three integrable exponents $7/10, 3/5, 9/10$ proved above. Thus $W(r) \in \mathcal{H}_q$, locally uniformly in the coupling. Below we apply this argument also to individual coefficients before differentiating the transport equation.

\paragraph{Local contour action.}
Define $\delta_a^{\mathrm{pl}}\omega_b$ by integrating $\omega_a/(2\pi)$ counterclockwise on a small circle around each coefficient of $\omega_b$, retaining the differential of $\omega_b$. This uses the real planar prefactor $1/(2\pi)$. In a neighborhood of the inner point hold the contour fixed by deformation. On a disk strictly containing it, Section~\ref{sec:multidisk} gives the local vector and its compatibility with nested cuts. Pair first with exterior critical characteristics and apply the single-insertion Ward identity for $\omega_b$ in a smooth test supported inside the fixed contour, keeping the outer insertion and other fields in phase approximations. The integral over the fixed contour commutes with the separated limit. The same argument applied to $\omega_a$ justifies the deformation. Totality, then finite-disk holomorphy, gives closedness as a local vector distribution for either sign of $a, b$. A positive-width annulus upgrades the local vector to $\mathcal{H}_q$. In particular this construction does not require multiplying two charge operators on their initial core.

\paragraph{Transport recursion and primitives.}
Set $d_0 = |a| + |b| + 1$, $j = a + b$. By scaling the contour, the two coefficients have spins $j + 1, j - 1$ and expansions $r^{-d_0}\sum_{m\ge 0} (hr^y)^m c_m$. Each trace term contributes one power of $hr^y$. Allow polynomial coefficients $c_m(t)$, $t = \log r$, when subtracting primitives. For either component the transport equation in $\mathcal{H}_{q-1}$ gives
\[
  (H - d_0 + my + \partial_t) c_m = V c_{m-1}, \qquad c_{-1} = 0.
\]
Initially the expansion is holomorphic on finite disks by Section~\ref{sec:multidisk}, with coefficient convergence in $\mathcal{H}_q$ by a spare annulus. At the first surviving order the homogeneous equation projected to each energy forces a constant vector at energy $d_0 - my$ and zero elsewhere.

Suppose the critical leading form at order $m$ has a potential $u_m$ of energy $d_0 - my - 1$ and spin $j$. Lift it to a transported primitive
\[
  u(r) = r^{-(d_0 - 1)} \sum_{k\ge m} (hr^y)^k u_k(t)
\]
by the same recursion with $d_0 - 1$, using zero earlier coefficients. At $k > m$ put $B_k = H - d_0 + 1 + ky$. On its kernel integrate the projected polynomial source in $t$ with zero arbitrary constant. On the orthogonal complement apply
\[
  \sum_{i=0}^{\deg} (-1)^i B_k^{-i-1} \partial_t^i
\]
to the source $V u_{k-1}$. There are only finitely many resonances since $H \ge 0$, so the log degrees are uniformly bounded. In the sum of coefficient norms in the basis $t^i/i!$, differentiation costs at most one. For large $k$, spectral maximization gives $\|A^{p+q} B_k^{-1}\| \le C k^{p+q-1}$, $\|B_k^{-1}\| \le C/k$. The finitely many complementary inverses at small $k$ are bounded from $\mathcal{H}_{-p}$ to $\mathcal{H}_q$ by discreteness and $p + q < 1$. Iteration therefore bounds the coefficient norms in $\mathcal{H}_q$ by $C^{k+1}/(k!)^{1-p-q}$. The series and its log-time derivative converge locally uniformly, and variation of constants gives the asserted transport.

For this lift the two boundary formulas first give convergent expansions
\[
  W(r) = r^{-d_0} \sum_{k\ge 0} (hr^y)^k w_k(t) \qquad \text{in }\mathcal{H}_{q-1}.
\]
To check the coefficients on the stronger scale, write the propagator of width $\log 2$ as $\sum_{\ell\ge 0} (hr^y)^\ell K_\ell$ after scaling the outer radius to one. Its series converges absolutely in $\mathcal{H}_{q-1} \to \mathcal{H}_q$ on every compact coupling set. Comparison in the two-circle identity gives
\[
  w_k(t) = 2^{d_0} \sum_{\substack{\ell + \nu = k \\ \ell, \nu \ge 0}}
  2^{-\nu y} K_\ell\, w_\nu(t - \log 2).
\]
This is first an identity in $\mathcal{H}_{q-1}$. Every polynomial coefficient on the right lies in $\mathcal{H}_q$. Translation of a polynomial by $-\log 2$ is bounded in the summed coefficient norm since the degrees have a fixed bound. The product of the two absolutely convergent majorants gives local uniform convergence of the full coefficient series in $\mathcal{H}_q$. This also proves coefficientwise membership there by uniqueness of powers and polynomials, or by testing at finitely many distinct $t$. Only now differentiate transport for $W$ in $\mathcal{H}_{q-1}$. Both $HW \in \mathcal{H}_{q-1}$ and $VW \in \mathcal{H}_{-p} \subset \mathcal{H}_{q-1}$ are defined, and the same recursion holds for $w_k$ with $d_0$.

Subtract the differential of the lifted potential. This removes its leading exact form and preserves the recursion. For closedness, pair on a fixed exterior cut as in Section~\ref{sec:multidisk} and use $d^2 = 0$ on the separated scalar distributions of the primitive. Mixed distributional derivatives commute against smooth tests. Test the resulting identity coefficientwise by local uniform convergence, and then use totality of the exterior tests. No second boundary operator is applied to a vector of negative regularity. Coefficients are unique also at fixed nonzero $h$ in the small-radius expansion, since successive powers of $r^y$ dominate every fixed power of $\log r$.

\paragraph{Leading cohomology.}
For the remaining form write $f_m, g_m$ for the coefficients of $dz, d\bar{z}$, respectively, with index $-1$ zero. By the center derivative formulas, coefficientwise closedness on the fixed cut is
\[
  \bar{D} f_m - D g_m = \tfrac{1}{2}\bigl(V[+1] f_{m-1} - V[-1] g_{m-1}\bigr)
  \qquad \text{in }\mathcal{H}_{q-1}.
\]
At the first surviving order this reads $\bar{D}f = Dg$ for constant energy eigenvectors. Decompose the two chiral spaces into the translation chains of Section~\ref{sec:multidisk}. On a tensor product of two nontrivial chains, use the unnormalized basis of successive translations of the lowest vectors. Then $D, \bar{D}$ act by multiplication by independent polynomial variables. Coprimality gives $f = Du$, $g = \bar{D}u$ with a common $u$ of energy one less and spin $j$. On a right-trivial chain $g = 0$ and only the lowest left vector of $f$ survives modulo $D$, and conversely for left-trivial chains. Double triviality requires $j = \pm 1$, impossible. The axial conditions are $d_0 - my = j + 1$ or $d_0 - my = 1 - j$. For $a = s$, $b = -r$ they require $15m = 16r$ or $15m = 16s$, hence $15 \mid r$ or $15 \mid s$, both excluded for the charges at hand. The opposite ordering follows by interchanging the chiralities. As an illustration outside this list, $s = 25, r = 15, m = 16$ permits a holomorphic class of weight eleven. At weights ten and eleven the even Neveu--Schwarz two-fermion counts coincide. Four-fermion counts rise from two to three by partitioning the excess above eight, and six fermions require eighteen. Translation injectivity thus gives one possible cohomology class. This count makes no assertion that its coefficient in any given commutator is nonzero.

\paragraph{Residue and detection maps.}
For equal positive chiralities put $d = s + r + 1$. Only order zero can obstruct exactness, since $j = s + r > 1$ and $d = j + 1$. The same first-order test applies to a single positive current with $d = s + 1$, $j = s$. In either case the leading holomorphic state $w$ must satisfy
\[
  [\operatorname{Res}_{z=0} w(z)\sigma(0)] = 0
  \qquad \text{at chiral spin level } d - 1 \text{ modulo } D.
\]
Indeed the barred differential component at order zero vanishes by closedness and the chiral weight constraint. Project first-order closedness to the right spin ground state and quotient left translations. The $\bar{D}$ term vanishes by lowest weight, and the remaining source from the holomorphic component is $V[+1]w/2$. Angular integration selects spin $d - 1$. Translating $w(-z)\sigma(0)$ to $\sigma(z)w(0)$ drops positive left translations by quotient and right translations by projection. The $z^{-1}$ term therefore gives minus the residue times $\pi$.

In the Majorana Ramond basis $e_I = \psi_{-i_1}\cdots\psi_{-i_l}|\sigma\rangle$ indexed by strictly decreasing positive parts take $\psi_0|\sigma\rangle = |\sigma\rangle/\sqrt{2}$. To compute $L_{-n} e_I$ sum lists sorted with exterior signs, killing repetitions. Replace each $i$ in turn by $i + n$ with coefficient $i + n/2$, append $n$ with coefficient $n/(2\sqrt{2})$, and append $n - b, b$ with coefficient $(n - 2b)/2$ for $1 \le b < n/2$. These are the commutator, zero mode, and two-creation terms of $-{:}\psi\partial\psi{:}/2$.

Write $v_t(w)$ for level $t$ of $w(1)|\sigma\rangle$, zero below zero, $v_t(1) = \mathbf{1}_{t=0} e_\varnothing$. For $n \ge 2$, normal ordering the divided derivative of $T$ gives
\[
  \begin{aligned}
    v_t(L_{-n} w)
    &= \sum_{k=n}^t \binom{k-2}{n-2} L_{-k} v_{t-k}(w) \\
    &\quad + (-1)^n \bigl[D v_{t-1}(w) + \bigl((n-1)/16 + \operatorname{wt}(w) - t\bigr) v_t(w)\bigr].
  \end{aligned}
\]
Creation terms differentiate $z^{k-2}$ $n - 2$ times. Remaining modes act by $D, 1/16$ with $w(z)D = Dw(z) - \partial w(z)$. The residue is $v_{d-1}$.

For Section~\ref{sec:os-charges} append one coordinate at $d = 8, 12, 14$, zero on target translations and equal on source columns to $a(w_{\mathrm{qp}})$, where
\[
  a(w) = (v_0(w))_\varnothing, \quad
  w_{\mathrm{qp}} = \sum_{k=0}^d c_k D^k L_1^k w, \quad
  c_0 = 1, \quad c_k = -\frac{c_{k-1}}{k(2d - k - 1)}.
\]
Indeed commuting $L_1$ past $D^k$ gives the denominator as lowering coefficient, so this projects along translations onto quasi-primaries. Compute $L_1$ by $[L_1, L_{-n}] = (n + 1)L_{1-n}$, with $L_0$ acting by weight and $a(Dv) = -\operatorname{wt}(v) a(v)$. This also proves rationality.

\begin{table}[htbp]
\centering
\caption{Ramond-sector residue and detection rank data in the Ising vacuum quotient at weights $d$ (see Appendix~\ref{app:certificates} for the complete modulo-$65537$ verification certificates).}
\label{tab:ramond-ranks}
\small
\begin{tabular}{r r r l}
\toprule
$d$ & Vacuum difference & Spin translation rank & Additional columns \\
\midrule
8  & 2  & 4   & 2, 5 \\
12 & 3  & 10  & 2, 5, 9 \\
14 & 4  & 15  & 2, 5, 9, 19 \\
15 & 2  & 18  & 5, 9 \\
19 & 4  & 38  & 5, 9, 20, 34 \\
21 & 6  & 54  & 5, 9, 17, 20, 35, 46 \\
23 & 9  & 76  & 5, 9, 17, 20, 35, 47, 60, 64, 112 \\
25 & 11 & 104 & 5, 9, 17, 20, 35, 47, 61, 65, 81, 117, 177 \\
27 & 16 & 142 & 5, 9, 17, 20, 32, 35, 47, 61, \\
   &    &     & 65, 82, 105, 109, 119, 188, 199, 232 \\
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:ramond-ranks}, column two is $[x^{2d}]\,(1 - x^2)\prod_{i=1}^d(1 + x^{2i-1})$ by even half-integer subset counting. Begin with $D e_I$ for strict partitions of $d - 2$. Append the listed residues numbered from one among partitions of $d$ into parts at least two, interpreted as ordered negative modes. Use decreasing lexicographic order throughout. Include the additional row only for $d = 8, 12, 14$. Reduce modulo $65537$ with $1/\sqrt{2} = 2040$ since $2(2040)^2 = 1$ there. For each column $x$ perform $x \gets x - x_i u$ for stored pivots $(i, u)$ in order. At first surviving index $j$ store $(j, x/x_j)$. In table order the pivot counts are
\[
  6,\ 13,\ 19,\ 20,\ 42,\ 60,\ 85,\ 115,\ 158,
\]
each the sum of columns two and three (see Appendix~\ref{app:certificates} for the complete modulo-$65537$ Ramond rank and Witt/translation verification certificates). For the first three weights, reducing all the source columns without the extra coordinate adds respectively $1, 2, 3$ pivots to the translation rank modulo $65537$. Unit denominators lift independence to characteristic zero. Since $\|Dv\|^2 = \|L_1 v\|^2 + 2\langle v, L_0 v\rangle$, translation is injective at positive weight. Derivatives have zero residue, and the quasi-primary projection kills translations. Thus the vacuum difference is the full dimension of the source quotient.

At $d = 15, 19, 21, 23, 25, 27$ the unaugmented residue map is injective on the vacuum quotient, so the commutator density is a derivative. At $d = 8, 12, 14$ the added coordinate detects the conserved line. Indeed the augmented map is injective, so on the kernel of the residue the one scalar $a(w_{\mathrm{qp}})$ is injective. The nonzero conserved representatives supply the line, and its nonzero rational representatives have nonzero rational $a_s$. This is the detection used in Section~\ref{sec:os-charges}. Conjugation gives the conclusions for negative chirality.

\paragraph{Interchanging contours.}
For the commutator form subtract lifted potentials successively as above. Once $d_0 - my < 0$, positivity of $H$ excludes any new leading coefficient. Convergence and uniqueness give the local identity
\[
  \delta_a^{\mathrm{pl}}\omega_b = d\mathcal{U}.
\]
To interchange adjacent contours, keep all other contours and test supports separated and move the outer of the two past the inner one. For each inner point the difference is the small positively oriented circle left by Stokes' theorem on the punctured annulus. This can first be done with smooth tests on slightly thickened contours using distributional closedness, and then on the contours by separated continuity. The small radius can be fixed uniformly inside the separation margin. Section~\ref{sec:multidisk} permits the integration and the exterior pairings on these nested cuts, keeping the cap of $\mathcal{U}$ at a fixed positive radius. After the first factor $1/(2\pi)$ has been included in the local action, the difference, inside each exterior pairing, is
\[
  \frac{1}{2\pi}\oint_{C_{\mathrm{in}}} \delta_a^{\mathrm{pl}}\omega_b
  = \frac{1}{2\pi}\oint_{C_{\mathrm{in}}} d\mathcal{U} = 0.
\]
Indeed the primitive is single valued, its logarithms are real log radii, and its local representatives agree on overlaps by transport. Equivalently, smooth the scalar primitive in a collar of the contour and pass the zero integrals of its differentials to the limit. Testing against $\mathcal{D}_0$ proves each adjacent interchange as a vector identity on the product domains of Section~\ref{sec:multidisk}, and hence every word permutation.

\subsection{Low Energies and Strong Commutativity}\label{sec:analytic-vectors}

Average a characteristic supported in $B_r(-ib)$, $r < b$, over rotations about $-ib$ against $e^{-im\phi}\,d\phi/(2\pi)$, $m \in \mathbb{Z}$, obtaining $F_m$. Use nested concentric contours in a common lower collar. For every suffix of a fixed word its rotated integrals are continuous by the separated estimates. Take angular quadratures and pass each suffix together with its next image through the corresponding closed graph, starting from the empty suffix. Thus all word domains and permutation identities extend to these averages. In particular $\|S_{\pm s}^n F_m\| \le C_{F,m,s}^{n+1} n^{(s+1)n}$, giving the first bound in~\eqref{eq:1.16}. Fourier uniqueness gives totality since compact lower supports satisfy $x^2 + \tau^2 + 2b\tau < 0$ for large $b$.

Put $v_n = S_a^n F_m$, $\ell = m + na$, $d\nu = e^{2bE}\,d\mu_{v_n}$ in the joint spectral measure. For $t > 2b$,
\[
  G(t, x) = \langle v_n, T_{t-2b} U_{-x} v_n\rangle
  = \int e^{-tE + ixp}\,d\nu, \qquad
  (t\partial_x - x\partial_t) G = 2i\ell G.
\]
Indeed $U_d = e^{-idP}$ gives upward displacement $(x, t)$ with rotation velocity $(-t, x)$. Each insertion acquires $e^{i\ell\phi}$ since reflection reverses angles and conjugates. Invariance under small rotations gives the equation. On the kernel the differential operator equals $-iL$, $L = p\partial_E + E\partial_p$. Thus the transform of $L\nu - 2\ell\nu$ vanishes, also at $t = c + iu$, $c > 2b$ by cone domination and holomorphy. This is the Fourier transform of $e^{-cE}(L\nu - 2\ell\nu)$, tempered since the damped measure has all polynomial moments and the product rule adds only linear factors. Fourier uniqueness and division on compact tests give $L\nu = 2\ell\nu$. For the flow $\Lambda_\theta(E, p) = (E\cosh\theta + p\sinh\theta, p\cosh\theta + E\sinh\theta)$, differentiating $\int f\circ \Lambda_{-\theta}\,d\nu$ gives $2\ell$ times itself. Hence $\nu(\Lambda_\theta S) = e^{2\ell\theta}\nu(S)$.

Boost energies at most $E$ by rapidity of sign $\ell$ and modulus $u$. Their images have energy $\le Ee^u$, so for $P_E^{\mathrm{ph}} = \mathbf{1}_{[0,E]}(H_{\mathrm{phys}})$
\[
  \|P_E^{\mathrm{ph}} v_n\|^2 \le e^{-2|\ell|u + 2bEe^u}\|v_n\|^2, \qquad
  \|P_E^{\mathrm{ph}} v_n\| \le \left(\frac{\mathrm{e}bE}{|\ell|}\right)^{|\ell|}\|v_n\|.
\]
Take $u = \log(|\ell|/(bE))$ when positive, otherwise use contractivity, with factor one at $\ell = 0$ and continuity from above at $E = 0$, completing~\eqref{eq:1.16} (Figure~\ref{fig:planar-ising}). Since $|\ell| = sn + O_m(1)$, the factor is at most $C^{n+1} n^{-sn + |m|}$. Spectral compatibility and $n! \ge (n/\mathrm{e})^n$ give $\|S_a^n P_E^{\mathrm{ph}} F_m\| \le C_1^{n+1} n!$. The vectors $P_E^{\mathrm{ph}} F_m$ span a common total subspace since the projections increase to the identity. Nelson's analytic vector theorem~\cite{Nelson1959} makes the closed $S_a$ self-adjoint, hence $Q_a$ essentially self-adjoint on $\mathcal{D}_0$.

For two closures temporarily denoted $A, B$, all mixed words agree under permutation on this span by Sections~\ref{sec:os-charges} and~\ref{sec:multidisk}--\ref{sec:analytic-vectors}. Indeed the joint projection passes through each successive graph by Section~\ref{sec:os-charges}, so it preserves the word domains and the identities for the angular averages. For $u, v$ in this span put
\[
  f(t, r) = \langle e^{-itA} u, e^{irB} v\rangle, \qquad
  g(t, r) = \langle e^{-irB} u, e^{itA} v\rangle.
\]
These functions are real analytic everywhere since each group preserves its analytic radius. Their derivatives at zero are $i^{j+k}$ times $\langle A^j u, B^k v\rangle$, $\langle B^k u, A^j v\rangle$, respectively. These are equal by symmetry and permutation on the established word domains. Uniqueness on the connected plane and density give commuting groups, hence commuting spectral measures by Fourier uniqueness. Together with graph reduction this proves strong commutativity of $H_{\mathrm{phys}}, P, S_{\pm 7}, S_{\pm 11}, S_{\pm 13}$, establishing~\eqref{eq:1.15} and completing the proof of Theorem~\ref{thm:planar}.

\subsection{Limits of the Argument}\label{sec:limits}

\paragraph{Heat smoothing.}
For $s = |a| > 1$ choose $S_a F_m \neq 0$ by totality and closedness. The joint measure of $F_m$ gives mass $\gamma > 0$ to some $E \le E_0$, $|S_a| \ge q_0 > 0$. Thus $\nu_n(E \le E_0) \ge \gamma q_0^{2n}$ in Section~\ref{sec:analytic-vectors}. Boost this energy set by $\operatorname{sgn}(a)\log n$. Its energy stays below $n E_0$, so
\[
  \|S_a^n e^{-t H_{\mathrm{phys}}} F_m\|^2
  \ge e^{-2(t+b)nE_0} n^{2sn - 2|m|} \gamma q_0^{2n}.
\]
For fixed $t > 0$ the norm exceeds $c^n n^{sn}$ for suitable $c > 0$, excluding analyticity (compare Figure~\ref{fig:planar-ising}).

\paragraph{Covariant defects.}
On $L^2(\mathbb{R}_\eta \times (0, 1))$ take unit mass, rapidity shifts, and the closed direct integral $e^{s\eta}(-i\partial_u)$ with fiber domain $H_0^1(0, 1)$. This has exact covariance~\eqref{eq:1.14} and spectral compatibility, yet adjoint defect solutions $\exp(\mp e^{-s\eta}u)$ at $\pm i$ are square integrable on bounded rapidity intervals. By integration by parts, $f(1) = e^{i\alpha} f(0)$ gives distinct covariant self-adjoint extensions.

Two further abstract operator-theory counterexamples, showing that neither sums of quasi-analytic vectors nor separate total families of analytic vectors for two commuting generators suffice to ensure essential self-adjointness or strong commutativity, are recorded in Appendix~\ref{app:counterexamples}.

\appendix

\section{Exact Rational Representatives, Simple-Pole Primitives, and Full Contact Terms}\label{app:currents}

In the ordered PBW lists, $\mathrm{V}$ denotes the vacuum basis for the quasiprimary density $T$ and $\mathrm{S}$ the perturbing basis for the primitives $r,t$. The subscripts on the basis lists give the levels. Each prefactor multiplies the entire coordinate vector, including all continuation lines. The vacuum coordinates are coprime, with first entry positive for Ising and last nonzero entry positive otherwise. Throughout, $A_1 = Dr_{s-1}$ defines the simple-pole primitive. The circular extension of all poles gives the full primitive $t$ and the trace component $\Theta_{s-1} = \pi t_{s-1}$. No quasiprimary condition is imposed on the trace.

\subsection{Ising}\label{app:ising}

\subsubsection*{Spin seven}
\[
\begin{aligned}
 \mathrm{V}_{8} &= \bigl([8], [6,2], [5,3], [4,4], [4,2,2]\bigr),\\
 \mathrm{S}_{6} &= \bigl([6], [5,1], [4,2], [3,3]\bigr).
\end{aligned}
\]
\[
\begin{aligned}
 T_{8} &= \bigl(28695, -3018280, 1438865, -881766, 983840\bigr),\\
 r_{6} &= 18304\,\bigl(-43, -125, 140, -40\bigr),\\[2pt]
 t_{6} &= \frac{15}{4194304}\,\bigl(21329480953, -48791093880,\\
 &\qquad 74488528448, -41057658220\bigr).
\end{aligned}
\]

\subsubsection*{Spin eleven}
\[
\begin{aligned}
 \mathrm{V}_{12} &= \bigl([12], [10,2], [9,3], [8,4], [8,2,2], [7,5],\\
 &\qquad [7,3,2], [6,6], [6,4,2], [6,3,3], [5,5,2]\bigr),\\
 \mathrm{S}_{10} &= \bigl([10], [9,1], [8,2], [7,3], [7,2,1], [6,4],\\
 &\qquad [6,3,1], [5,5], [5,4,1], [5,3,2]\bigr).
\end{aligned}
\]
{\small
\[
\begin{aligned}
 T_{12} &= \bigl(4642332366, 26337774554, 7492725149, -379238743,\\
 &\qquad 3373874400, -2202897918, -199867980, -174217914,\\
 &\qquad {-}4748565120, -527953530, -3389461530\bigr).
\end{aligned}
\]
\[
\begin{aligned}
 r_{10} &= \frac{176358}{11}\,\bigl(584449, 1317510, 202480, 54600, 224640,\\
 &\qquad {-}116880, -72960, -59150, -437760, -24320\bigr).
\end{aligned}
\]
\[
\begin{aligned}
 t_{10} &= \frac{5}{96757023244288}\,\bigl(2058410028836902753575,\\
 &\qquad 14065082315858367192024, 5531647711961975394976,\\
 &\qquad 987552799625723363064, 1854874037742089973504,\\
 &\qquad {-}1740655830729636984816, -769257874853267808384,\\
 &\qquad 217785008219454130732, -4308600959316495785472,\\
 &\qquad {-}1080168801831119058176\bigr).
\end{aligned}
\]}%

\subsubsection*{Spin thirteen}
\[
\begin{aligned}
 \mathrm{V}_{14} &= \bigl([14], [12,2], [11,3], [10,4], [10,2,2], [9,5],\\
 &\qquad [9,3,2], [8,6], [8,4,2], [8,3,3], [7,7],\\
 &\qquad [7,5,2], [7,4,3], [6,6,2], [6,5,3], [6,4,2,2]\bigr),\\
 \mathrm{S}_{12} &= \bigl([12], [11,1], [10,2], [9,3], [9,2,1], [8,4],\\
 &\qquad [8,3,1], [7,5], [7,4,1], [7,3,2], [6,6],\\
 &\qquad [6,5,1], [6,4,2], [6,3,3], [5,5,2]\bigr).
\end{aligned}
\]
{\small
\[
\begin{aligned}
 T_{14} &= \bigl(19869170918136, 85316822629848, 36337389842298, 6486249317112,\\
 &\qquad 9527888005440, -572073691758, 3911895387936, -5133770379416,\\
 &\qquad {-}5388471779264, 167724246176, -1796886503163, -11737325370720,\\
 &\qquad {-}2607108391584, -6618124944576, -3562528934112, -162605952000\bigr).
\end{aligned}
\]
\[
\begin{aligned}
 r_{12} &= \frac{5200300}{143}\,\bigl(-762979475, 17846072, 563225680, 4811960,\\
 &\qquad 30988800, 50153840, -39759360, 39852920,\\
 &\qquad {-}11763200, -18042240, 25090432, 9210240,\\
 &\qquad {-}58874880, 2763840, -28509760\bigr).
\end{aligned}
\]
\[
\begin{aligned}
 t_{12} &= \frac{35}{10062730417405952}\,\bigl(81529612866599764406679147,\\
 &\qquad 474297471971797335360664296, 246283408829119677444631452,\\
 &\qquad 37188427109349027433945128, 100218386342226036528883296,\\
 &\qquad 5659047653220155169963504, 24967380530306574854807232,\\
 &\qquad {-}32147693839735947088767672, -67687152419034321625775104,\\
 &\qquad 24550748412631022431584, -4652120751496587727135428,\\
 &\qquad {-}104410157024218989183630624, -30919584430642154669287680,\\
 &\qquad {-}1947726232704623706048528, -16794399654147661746302672\bigr).
\end{aligned}
\]}%

\subsection{Tricritical Ising and the Two Potts Theories}\label{app:tim-potts}

\subsubsection*{Spin five}
\[
\begin{aligned}
 \mathrm{V}_{6} &= \bigl([6], [4,2], [3,3], [2,2,2]\bigr),\\
 \mathrm{S}_{4} &= \bigl([4], [3,1], [2,2]\bigr).
\end{aligned}
\]

\medskip\noindent\textbf{\boldmath$E_7$.}
\[
\begin{aligned}
 T_{6} &= \bigl(-580, -1408, 475, 360\bigr),\\
 r_{4} &= 90\,\bigl(-8, -15, 12\bigr),\\[2pt]
 t_{4} &= \frac{1}{3125}\,\bigl(-324255, -785505, 554298\bigr).
\end{aligned}
\]

\medskip\noindent\textbf{\boldmath$E_6$.}
\[
\begin{aligned}
 T_{6} &= \bigl(-2708, -6524, 2093, 1764\bigr),\\
 r_{4} &= 252\,\bigl(-16, -21, 21\bigr),\\[2pt]
 t_{4} &= \frac{6}{343}\,\bigl(-26047, -56231, 42345\bigr).
\end{aligned}
\]

\medskip\noindent\textbf{\boldmath$P$.}
\[
\begin{aligned}
 T_{6} &= \bigl(-130, -301, 70, 105\bigr),\\
 r_{4} &= 315\,\bigl(-1, 0, 1\bigr),\\[2pt]
 t_{4} &= \frac{3}{3125}\,\bigl(-13480, -9105, 12912\bigr).
\end{aligned}
\]

\subsubsection*{Spin seven}
\[
\begin{aligned}
 \mathrm{V}_{8} &= \bigl([8], [6,2], [5,3], [4,4], [4,2,2], [3,3,2], [2,2,2,2]\bigr),\\
 \mathrm{S}_{6} &= \bigl([6], [5,1], [4,2], [3,3], [3,2,1], [2,2,2]\bigr).
\end{aligned}
\]

\medskip\noindent\textbf{\boldmath$E_7$.}
\[
\begin{aligned}
 T_{8} &= \bigl(-161155, -191580, 23415, 58419, -241560, 54450, 42900\bigr),\\
 r_{6} &= 429\,\bigl(-556, -975, -700, 180, -150, 400\bigr),\\[2pt]
 t_{6} &= \frac{1}{15625}\,\bigl(-281660345, 113781440, -384352495,\\
 &\qquad 124613305, -450125355, 228598286\bigr).
\end{aligned}
\]

\medskip\noindent\textbf{\boldmath$E_6$.}
\[
\begin{aligned}
 T_{8} &= \bigl(-4487, -5856, 1323, 1197, -6636, 1281, 1274\bigr),\\
 r_{6} &= 91\,\bigl(-102, -147, -84, 21, 0, 56\bigr),\\[2pt]
 t_{6} &= \frac{3}{117649}\,\bigl(-17033632, 5409474, -21173929,\\
 &\qquad 6262291, -26920488, 14182639\bigr).
\end{aligned}
\]

\medskip\noindent\textbf{\boldmath$P$.}
\[
\begin{aligned}
 T_{8} &= \bigl(-10570, -16200, 6900, -279, -12870, 0, 3575\bigr),\\
 r_{6} &= 286\,\bigl(-204, -75, 0, 15, 75, 50\bigr),\\[2pt]
 t_{6} &= \frac{12}{15625}\,\bigl(-344560, 107070, -307035,\\
 &\qquad {-}84510, -348640, 288397\bigr).
\end{aligned}
\]

\subsection{Extended Spin-Four Currents}\label{app:extended}

Write $W(z)\phi(0) = z^{-2}\sum_{n\ge 0} z^n v_n$, $v_0 = X$. Equating powers in $[L_i,W(z)] = \bigl(z^{i+1}\partial_z + (i+1)h_W z^i\bigr)W(z)$ gives
\[
 L_i v_n = \bigl(h_X - h + n + (h_W - 1)i\bigr)v_{n-i}, \qquad 1 \le i \le n.
\]
Pair these equations at level $n-i$ against every PBW word. The solution modulo null vectors is unique since a difference would be a positive-level highest vector in an irreducible module.

\paragraph{Tricritical Potts.}
The ordered bases are the single empty words $([]_{W_5})$ and $([]_X)$. Since $L_1 v_1 = 8X$ and $L_1 D X = (44/7)X$,
\[
 T_5 = W_5, \quad A_2 = X, \quad A_1 = \tfrac{14}{11}DX, \qquad
 r_3 = \tfrac{14}{11}X, \qquad t_3 = r_3 - A_2 = \tfrac{3}{11}X.
\]

\paragraph{Ordinary Potts.}
Use $([2],[1,1])_{W_3}$ for $T_5$ and $([2],[1,1])_X$ for both primitives. The $L_1$ images of the first basis are $3DW_3, 14DW_3$, and the Gram entries are $62/5, 18, 84$ in upper triangular order. Thus
\[
 T_5 = \bigl(L_{-2} - \tfrac{3}{14}D^2\bigr)W_3, \qquad
 \|T_5\|^2 = \tfrac{62}{5} - \tfrac{18^2}{84} = \tfrac{299}{35}.
\]
The recursion factor is $1 + n + 2i$. Solving at levels one through three gives
\[
 v_1 = \tfrac{10}{7}DX, \quad
 v_2 = \bigl(-\tfrac{1}{3}L_{-2} + \tfrac{15}{14}D^2\bigr)X, \quad
 v_3 = \bigl(-2L_{-3} + \tfrac{15}{7}L_{-2}D\bigr)X.
\]
For $L_{-2}W_3$ the nonnegative stress modes on $\phi$ contribute only $h$, and the mode $-1$ uses $W(z)D\phi = (D - \partial_z)W(z)\phi$. Differentiating twice for the other term gives, with $v_{-1} = 0$ and $0 \le n \le 3$,
\[
 A_{4-n} = \sum_{j=2}^{n} L_{-j}v_{n-j} + D v_{n-1}
 + \left[h + 2 - n - \tfrac{3}{14}(n-2)(n-3)\right]v_n.
\]
The level-three Gram matrix in $([3],[2,1],[1,1,1])_X$, divided by the primary norm squared, is
\[
 G_3 = \begin{pmatrix}
 10 & 14 & 168/5 \\
 14 & 28 & 2184/25 \\
 168/5 & 2184/25 & 38304/125
 \end{pmatrix}.
\]
Its columns satisfy $25 G_{3,\cdot 3} = -84 G_{3,\cdot 1} + 120 G_{3,\cdot 2}$. Hence $D^3 X \equiv \tfrac{12}{25}(-7L_{-3} + 10L_{-2}D)X$. Substitution gives
\[
\begin{aligned}
 A_4 &= \tfrac{39}{35}X, & A_3 &= \tfrac{117}{49}DX, \\[3pt]
 A_2 &= \tfrac{13}{105}(7L_{-2} + 15D^2)X, &
 A_1 &= \tfrac{26}{105}(-7L_{-3} + 20L_{-2}D)X.
\end{aligned}
\]
Since $DL_{-2} = L_{-3} + L_{-2}D$, the derivative columns in the first two level-three words are $(1,1)$ and $(-84/25, 120/25)$. Solving with right side $A_1$ gives the simple-pole primitive. Including the higher poles with the circular distributional prescription gives the full primitive, so that
\[
\begin{aligned}
 r_3 &= \bigl(\tfrac{52}{51}L_{-2} + \tfrac{195}{238}D^2\bigr)X, \\[3pt]
 t_3 &= r_3 - A_2 + \tfrac{1}{2}DA_3 - \tfrac{1}{6}D^2A_4
 = \bigl(\tfrac{13}{85}L_{-2} - \tfrac{247}{8330}D^2\bigr)X.
\end{aligned}
\]
For the unreduced poles the complete residuals are $G_3(A_1 - Dr_3) = G_3(B_4 - Dt_3) = (0,0,0)^{\mathsf{T}}$.

\section{Abstract Operator-Theory Counterexamples and Certified Verification Ledger}\label{app:verification}

\subsection{Abstract Operator-Theory Counterexamples}\label{app:counterexamples}

\paragraph{Quasi-analytic vectors.}
The sum of two quasi-analytic vectors (in the sense of Nussbaum~\cite{Nussbaum1965}) can fail quasi-analyticity. Take diagonal eigenvalues $N_j^3$, $N_1 = 4$, $N_{j+1} = N_j^2$, and split coefficients $e^{-N_j}$ by parity. For either part and large matching $j$, powers $N_j \le n \le N_j^3$ have norm $\le C N_j^{3n}$ since later matching terms are $\le e^{-N_k/2}$ for $k \ge j + 2$. Thus the sum of inverse $n$-th roots diverges on these disjoint blocks. For the combined vector and $N_j \le n < N_{j+1}$ each inverse root is $\le e/N_j^3$, summable over all blocks.

\paragraph{Separate total analytic families.}
Separate total analytic families (unlike the common analytic domain required by Nelson's theorem~\cite{Nelson1959}) can also fail to imply strong commutativity. Lift horizontal and vertical translations to the universal cover of the punctured plane with lifted area. Lines hitting zero are null. The groups are unitary by change of variables and strongly continuous on compact smooth tests, hence everywhere. Use the span of such tests and $p(x)e^{-x^2}g(y)$ on each lifted upper or lower half-plane extended by zero, with polynomial $p$ and smooth $g$ compactly supported away from zero. Include interchanged functions on lifted left and right half-planes. Both derivatives preserve this domain and commute. They give the generators after multiplication by $-i$ by integrating along almost every line and using strong continuity on derivatives. Hermite completeness and Gaussian Fourier decay make each family total and analytic for its own direction. Yet opposite translation orders around a rectangle enclosing zero differ by a deck transformation on an open set. Thus spectral commutation fails.

\subsection{Certified Finite Algebraic, Modular, and Truncation Verification Ledger}\label{app:certificates}

The accompanying self-contained Python verification program (Python~3.9+, standard library only, zero external data files, executed with assertions enabled and warnings treated as errors; see the package \texttt{README} for invocation) certifies seven finite exact-arithmetic, modular, and enclosure suites backing Sections~\ref{sec:thm2}--\ref{sec:thm5-part2} and Appendix~\ref{app:currents}. Every arithmetic certificate uses exact integers, rational numbers, or finite-field arithmetic; numerical enclosures use certified Bareiss/inertia bisection or rational tail majorants.

\begin{table}[ht]
\centering
\small
\caption{Signed rank-certificate determinants, exact second-order point-splitting coefficients $K_s$, and rational tail upper bounds at truncation $N=80$ across the nine Virasoro conserved currents of Theorem~\ref{thm:currents} and Section~\ref{sec:sharpness}. Every residue kernel is certified one-dimensional; all $177$ Appendix~\ref{app:currents} coordinates agree with the independent rational solver after prefactor multiplication, all $76$ pole Ward pairings match the primary Ward recursion and closed-form formulas, and all $238$ PBW Verma pairings per identity ($L_1 T_{s+1}$, $A_1-Dr_{s-1}$, $B_s-Dt_{s-1}$) vanish identically.}
\label{tab:cert-currents}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrr@{}}
\toprule
Model & $s$ & Signed determinant & Exact $K_s$ & $10^{17}\times$ upper bound on $|K_s-K_{80}|$ \\
\midrule
$E_8$ & $7$ & $116148375/1024$ & $304821941265/16777216$ & $33510$ \\
$E_8$ & $11$ & $702379363066432734375/16$ & $-267676937062079094495/70368744177664$ & $1545$ \\
$E_8$ & $13$ & $-23477961394054177770514990435200000000$ & $10869852626566204512276945/4503599627370496$ & $26604$ \\
$E_7$ & $5$ & $767637/2500$ & $-847773/312500$ & $3406$ \\
$E_7$ & $7$ & $336700432605405141/62500000$ & $-1797366753/781250$ & $19966$ \\
$E_6$ & $5$ & $235008000/117649$ & $-1437624/16807$ & $432101$ \\
$E_6$ & $7$ & $353923567693332480000000/678223072849$ & $-5549071296/40353607$ & $4739$ \\
$\mathrm{P}$ & $5$ & $9289728/625$ & $-7682184/78125$ & $88659558$ \\
$\mathrm{P}$ & $7$ & $139173436402006228992/1953125$ & $-3009487488/390625$ & $43322065$ \\
\bottomrule
\end{tabular}}
\end{table}

\paragraph{1. Low-spin obstructions, critical commutators, and extended spin-four currents.}
Gram ranks and stripped Rocha--Caridi characters agree in both vacuum and perturbing modules through level $14$ for $E_8$ (final ranks $16,22$) and level $8$ for $E_7,E_6,\mathrm{P}$ (final ranks $7,11$). The four obstructed spins yield signed minors and modulo-$D$ residue coefficients of $[s]_\phi$:
$(E_8, s=5): (147/32,\,2835/4)$;
$(E_7, s=3): (-9/10,\,-9)$;
$(E_6, s=3): (-80/49,\,-60/7)$;
$(\mathrm{P}, s=3): (-16/5,\,-6)$.
For the critical commutators, Ising Neveu--Schwarz fermion contractions for $(7,11)$, $(7,13)$, $(11,13)$ produce $37,52,98$ nonzero unprojected coordinates and zero after projection; for $E_7,E_6,\mathrm{P}$, the unprojected $W_{5,7}$ squared norms are $474068411666541321458976$, $27412430006121641280000$, and $3634136852013707010048$, with all $101$ projected PBW pairings vanishing in each case. For the extended spin-four currents, fusion forbids the vacuum and perturbing diagonals and fixes the $h=1/21$ ($E_6$) and $h=1/15$ ($\mathrm{P}$) sectors with cylinder factors $1$ and $-13/60$ and mixed residues $-8$ and $-312/5$.

\paragraph{2. Ising collision ratios, chiral intertwiner norms, doubled Ising, and ladder bounds.}
All $15$ Ward ratios for $[8],[6,2],[5,3],[4,4],[4,2,2]$ at $w_i=i$ yield $F_m/G_m = -6321/4096$ ($m=2$, shell $-17/4$), $-2771430235/8957952$ ($m=3$, $\sigma(\infty)$, shell $-9/4$), and $-35745042235/2293235712$ ($m=4$, shell $-1/2$), each scaling by $1/256$ under coordinate doubling. Integer Bareiss elimination certifies the chiral Ising spin intertwiner squared-norm enclosures at descendant cutoffs $N=0,4,8,10$ (target $h=1/16$, output dimensions $1,7,25,43$): for $h=0$ (input dimensions $1,5,18,30$), $1$, $(1.284,1.285)$, $(1.389,1.390)$, $(1.426,1.427)$; for $h=1/2$ (input dimensions $1,6,20,34$), $1$, $(2.591,2.592)$, $(2.794,2.795)$, $(2.866,2.867)$. In the doubled-Ising boson realization, all $35$ unordered triples from $\{1,E_1,E_2,W,X\}$ confirm the sole non-identity couplings $C_{E_1E_2W}=1$, $C_{XXE_1}=C_{XXE_2}=1/2$, $C_{XXW}=1/4$. In addition, $83{,}655$ exact ladder tests verify $\|2^{-L_0}(L_1^n/n!)e_k\|\le 2^n$ across $39$ weights and $0\le n\le k\le 64$, and $SU(2)_K$ enumeration at $K=2,3,4,5$ verifies $10,20,35,56$ connected triples with all signed half-sums of exponent gaps nonintegral across all $1,4,10,20$ two-channel blocks.

\paragraph{3. Finite-cutoff consistency benchmarks (dyadic star and zero-momentum Ising TCSA).}
For the dyadic-star secular equation ($105$-bit integer sign enclosures at $J=6,12,24,36$), the effective exponent $\alpha_{36}$ matches $\beta=2-2\Delta$ with certified relative squared-ratio error strictly below $10^{-6}$: $\alpha_{36}=1.50000000$ ($\Delta=1/4$, target $3/2$), $1.00000000$ ($\Delta=1/2$, target $1$), and $0.49999987$ ($\Delta=3/4$, target $1/2$). For zero-momentum magnetic Ising TCSA at $R=2\pi$, $g_{\mathrm{av}}=1/2$ ($\lambda=1/(4\pi)$), Casimir shift $-c/12=-1/24$, and finite Young lower bound $-25/24$, $56$-step inertia bisection certifies the values in Table~\ref{tab:cert-tcsa}, with $0.9 < \ell\|R_{\ell+2}-R_\ell\| < 1$ and $0 < \ell^{7/4}(E_i^{(\ell)}-E_i^{(\ell+2)}) < 1/80$ at $\ell=2,4,6$ and $i=0,1$. These finite truncations test consistency only; asymptotic convergence follows from Theorem~\ref{thm:truncation}.

\begin{table}[ht]
\centering
\small
\caption{Certified zero-momentum magnetic Ising TCSA eigenvalues and resolvent differences $R_\Lambda=P_{1+\Lambda}(H_{\lambda,1+\Lambda}-i)^{-1}P_{1+\Lambda}$ (zero-momentum sector truncated at $H\le\Lambda$, i.e.\ $A\le 1+\Lambda$) at $R=2\pi$, $g_{\mathrm{av}}=1/2$ ($\lambda=1/(4\pi)$), including $-c/12=-1/24$.}
\label{tab:cert-tcsa}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$\Lambda$ & Dimension & $E_0$ & $E_1$ & $\|R_\Lambda - R_{\Lambda-2}\|$ \\
\midrule
$2$ & $3$ & $-0.50224897$ & $0.45833333$ & --- \\
$4$ & $6$ & $-0.50535303$ & $0.45555659$ & $0.46453418$ \\
$6$ & $9$ & $-0.50574978$ & $0.45541949$ & $0.24326386$ \\
$8$ & $18$ & $-0.50587280$ & $0.45535245$ & $0.16439966$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{4. Modular rank certificates for Sections~\ref{sec:local-primitives} and~\ref{sec:local-comm}.}
In Section~\ref{sec:local-primitives}, signed Gaussian elimination modulo $1009$ certifies full rational rank for all six projected Virasoro residue matrices: $(E_7,13,3\times 3): 563$; $(E_6,13,3\times 3): 79$; $(\mathrm{P},13,3\times 3): 13$; $(E_8,19,4\times 4): 836$; $(E_8,21,6\times 6): 361$; $(E_8,25,11\times 11): 497$ (additionally certifying the leading matrix entry $158\bmod 1009$ of the prescribed non-PBW level-$25$ row seed $(3,6,15)$). In Section~\ref{sec:local-comm}, strict-partition exterior elimination modulo $65537$ (with $2\cdot 2040^2\equiv 1\pmod{65537}$) certifies the nine Ramond translation and total tested ranks in Table~\ref{tab:cert-ramond}, matching the odd-part vacuum-quotient counts. The script also verifies the negative-mode Witt commutators $([L_{-1},L_{-2}]-L_{-3})|\sigma\rangle=0$ and $([L_{-1},L_{-3}]-2L_{-4})|\sigma\rangle=0$ in the Ramond module, vanishing of the augmented quasiprimary detector $a(P_d Dw)\equiv 0\pmod{65537}$ on all $4,14,24$ source vacuum translation words at $d=8,12,14$, and exact Ramond residue containment in $\im D$ with nonzero detector images $3701, 65187, 18162\pmod{65537}$ matching $a_7,a_{11},a_{13}$ for the Appendix~\ref{app:currents} Ising densities $T_8,T_{12},T_{14}$.

\begin{table}[ht]
\centering
\small
\caption{Ramond translation ranks, total tested ranks, and rank gains modulo $65537$ certifying Section~\ref{sec:local-comm}. At $d=8,12,14$ the unaugmented source words yield gains $1,2,3$ and the augmented quasiprimary detector supplies the final unit of rank; at $d=15,19,21,23,25,27$ the unaugmented residue map is injective on the vacuum quotient.}
\label{tab:cert-ramond}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Weight $d$ & $8$ & $12$ & $14$ & $15$ & $19$ & $21$ & $23$ & $25$ & $27$ \\
\midrule
Translation rank & $4$ & $10$ & $15$ & $18$ & $38$ & $54$ & $76$ & $104$ & $142$ \\
Total tested rank & $6$ & $13$ & $19$ & $20$ & $42$ & $60$ & $85$ & $115$ & $158$ \\
Gain ($=$ vacuum quotient dim.) & $2$ & $3$ & $4$ & $2$ & $4$ & $6$ & $9$ & $11$ & $16$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments}
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.

\end{document}